%% file: manuscript.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[width=6.25in,height=8.75in,headheight=15pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,fancyhdr}
\usepackage{tikz}
\definecolor{ink}{HTML}{1C486B}
\definecolor{note}{HTML}{455C6B}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Detection and Recovery in Spiked Wigner Matrices with Inhomogeneous Noise},pdfauthor={Debsurya De},pdfsubject={Research manuscript generated primarily by AI}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Pp}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\op}{\mathrm{op}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\KL}{KL}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\begin{document}
\input{front}
\input{opening}

\input{highlights}

\input{setup}
\input{body}

\clearpage
\begingroup\small\linespread{1.00}\selectfont\input{disclosure}\par\endgroup
\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\small\raggedright\input{references}
\end{document}

%% file: front.tex
\thispagestyle{plain}
\begin{center}
\vspace*{.55em}
{\LARGE\bfseries Detection and Recovery in Spiked Wigner\\[4pt] Matrices with Inhomogeneous Noise\par}
\vspace{1.1em}
{\large Debsurya De\par}
\vspace{.35em}
December 30, 2026
\end{center}
\vspace{.9em}
\begin{abstract}\normalsize
\input{abstract}
\end{abstract}

\vfill
{\small\noindent\textit{Note on authorship.}
This manuscript was generated primarily by AI under the direction of
Debsurya De. It extends work of De and Kunisky~\cite{DK}. Appendix~\ref{sec:disclosure} describes the
human guidance, previous drafts, AI contributions and scope of the
Lean checks.\par}
\clearpage
\begingroup
\small
\setlength{\parskip}{0pt}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\fontsize{10.5}{15}\selectfont\tableofcontents
\endgroup
\vspace{1.1em}
\noindent\textbf{Three ways into the paper}
\medskip

\noindent\textit{The two transitions.}
Section~\ref{sec:C10} gives a phase diagram in a single experiment.
For the proof of the boundary values, the most direct route is through
the single-block case of Section~\ref{sec:C04} and then
Section~\ref{sec:C06}. Section~\ref{sec:C13} shows how accurately
we need to locate the center of the transition.

\medskip
\noindent\textit{The role of degree.}
Sections~\ref{sec:C02} and~\ref{sec:C03} use cycles and walks,
respectively. The same measurement may occur several times in a
walk. Figure~\ref{fig:wick-chains} illustrates how we account for this.
Sections~\ref{sec:C01} and~\ref{sec:C11} give bounds for more general
distributions of the rows.

\medskip
\noindent\textit{The role of the noise profile.}
For two experiments with identical spectral data, start with
Section~\ref{sec:C07}. Section~\ref{sec:C12} gives the statistical
criterion used in that construction. Read Sections~\ref{sec:C14}
and~\ref{sec:C15} together for the conditional gap on rounded data.
\clearpage

%% file: abstract.tex
We observe a low-rank matrix in independent Gaussian noise of known,
possibly different variances. For a rank-one spike with i.i.d.\ entries
from a fixed bounded law of mean zero and variance one, we give a
variational threshold for strong detection and weak recovery, with
fixed slack on either side. We allow arbitrary bounded precision
profiles. Below the threshold by a fixed margin, the observation law
is asymptotically indistinguishable in total variation from that for
a uniform sign spike.

For every $M\ge1$ we choose a fixed sparse prior and two profiles with the
same spectrum, leading eigenvector, row sums and list of entries for
which the statistical thresholds differ by a factor of at least $M$.
On a common interval even polynomials of small linear degree fail to
strongly separate or weakly recover. For a range of sparsities decreasing
with dimension, we prove a conditional lower bound for randomized
polynomial time under a planted clique conjecture, on the same rounded
data on which exhaustive search succeeds.

For independent uniform signs, write $W$ for the precision matrix
multiplied by the squared signal strength and divided by $n$, with
zero diagonal. For $0\le W_{ij}\le C/n$ we determine the order of the
optimal mean squared error improvement at every degree. When the largest
eigenvalue of $W$ equals one, the unrestricted improvement, normalized
by the number of entries, is of order $n^{-2/3}$. A deterministic
polynomial-time algorithm attains this order using nonbacktracking
walks of length $O(n^{1/3})$. We also compute the leading gain below
the transition for heterogeneous rows with dependence within bounded
groups.

Finally, we give a prior on signs for which we can follow both the
statistical and polynomial thresholds as the signal strength varies.
At one boundary an optimal estimator explains half the signal energy,
although no test has vanishing error. At another, efficient detection
coexists with vanishing gain even at small linear degree.

%% file: opening.tex
\section{Introduction}

Suppose that on each pair of vertices $i,j\in[n]$ we are given a
measurement
\[
       \sqrt{t/n}\,x_i x_j+\sigma_{ij}Z_{ij},
\]
where the $Z_{ij}$ are independent standard Gaussians, one for each
unordered pair. We know all of the $\sigma_{ij}$, and we know the
distribution of $x$. We would like to tell whether the signal is
present, and to estimate the matrix $xx^\top$ if it is. How should we
summarize the array of noise levels in order to predict our chances
of success?

For example, let the $x_i$ be independent uniform signs. If we have
noise of variance one on the first $m$ vertices and no measurements
elsewhere, we have an ordinary spiked Wigner problem of size $m$ with
signal strength $tm/n$. Replacing the variance by $1/v$ increases this
strength to $tvm/n$. Both changes are accounted for by multiplying $t$
by the top eigenvalue of the matrix of \emph{precisions}
$\Phi_{ij}=1/\sigma_{ij}^2$, divided by $n$. Here we have included the
diagonal and set the precision of a missing observation to zero.

There is a good reason for expecting the same prescription to work for
more general noise profiles. Multiplying the observations along a path
from $i$ to $j$ eliminates all the intermediate signs. After a suitable
weighting, adding the contributions of paths of length $\ell$ suggests
looking at the $ij$ entry of $(t\Phi/n)^\ell$. This is also a way of
seeing why the spectrum should have something to do with
\emph{computation}. If our procedure uses polynomials of degree at most
$D$, we have only $D$ steps in which to get from $i$ to $j$.

\paragraph{Two ways to use accurate measurements.}
Consider instead the prior in which each $x_i$ is zero with probability
$1-p$ and otherwise a uniform sign divided by $\sqrt p$. An alternative
to combining many short paths is to pick a set $S$ and search over
the likely values of $x$ on $S$. When $p$ is small the logarithm of
the size of the search is about $|S|p\log(1/p)$. The expected log
likelihood ratio for the true assignment against pure noise, ignoring
diagonal terms, is about $t\sum_{i,j\in S}\Phi_{ij}/(4n)$. Each
off-diagonal measurement occurs twice in this sum and contributes half
its squared standardized mean to the expectation. Thus we are led to
compare two quantities,
\[
 b_n=\frac{\lambda_{\max}(\Phi)}{n},
 \qquad
 d(\Phi)=\max_{\varnothing\ne S\subseteq[n]}
             \frac{\1_S^\top\Phi\1_S}{n|S|}.
\]
For the single block above these coincide. In general even knowing
all the eigenvalues, the top eigenvector and the list of entries can
leave the second quantity undetermined by an arbitrarily large factor.
Theorem~\ref{thm:C07} gives such a pair of profiles for which this
ambiguity persists in the statistical thresholds themselves.

%% file: highlights.tex
For a fixed bounded, centered, variance-one prior with independent
identically distributed entries we will obtain a single variational
problem interpolating between the two calculations. We may pay for
partial information at each vertex, at a cost determined by estimating
one random variable in Gaussian noise. Infinitesimal amounts of
information give the spectral criterion. Paying the full entropy at
some vertices and nothing elsewhere gives the search criterion.
Section~\ref{sec:C12} shows that the infimum over all intermediate
choices gives the statistical threshold, with fixed slack. One
difficulty is that a formula for the relative entropy per vertex,
even an exact limit of zero, still allows a test with vanishing error.
We will need control of the likelihood ratio on a much finer scale.

The search calculation becomes sharp to first order for sparse spikes.
For fixed block profiles we compute a correction to the leading
threshold by sending $n$ to infinity and then $p$ to zero.
For positive block profiles and $np$ of order $n^a$, with rational
$0<a<1$, we determine the leading threshold in a simultaneous limit.
In this second case we can also compare with randomized polynomial time
for $a<2/3$ under a planted clique hypothesis, for the rational
parameters and i.i.d.\ support of Section~\ref{sec:C15}. We specify the same
finite precision observations on both sides of that comparison.

\paragraph{At the transition.}
De and Kunisky~\cite{DK} identified the role of $b_n$ for low-degree
detection. We study strong separation, estimation and the relation
between the resulting thresholds and those for unrestricted procedures.
Even for independent signs the distinction between testing and
estimation matters. At the spectral transition one can add the evidence
from cycles of many lengths to test consistently. To estimate a typical
entry one must join two prescribed endpoints. At $t b_n=1$, for
bounded profiles and fixed $t$, we find that the optimal fraction of
squared error saved is of order $n^{-2/3}$, even with unlimited
computation. Degrees of order $n^{1/3}$ already suffice.
Enumerating paths up to this length would be expensive. We give a
polynomial-time algorithm by allowing a walk to revisit vertices and
keeping track of the extra terms this introduces in its second moment.

We begin with an example in which the entries of $x$ are signs,
independent on every sufficiently small fraction of the vertices,
but subject to global linear constraints over the binary field.
There we can choose the prior and profile once and follow both tasks
as we increase $t$, including at the two thresholds. This example
will also make precise which kinds of computational conclusions can
be drawn from bounds on polynomials.

%% file: setup.tex
\subsection{The model and the two questions}

We use the following normalization of the inhomogeneous spiked Wigner
model of De and Kunisky~\cite{DK}. Let $X$ be an $n\times r$ random
matrix with rows $x_i^\top$, and write $G=XX^\top$. Thus $r$ is
an upper bound on the rank. In the rank-one case we write $X=x$ and
take the $x_i$ to be scalars. Let $\Delta_{ij}$ be the variance of
the noise in entry $ij$ before rescaling, and let
$\Phi_{ij}=1/\Delta_{ij}$. We allow $\Delta_{ij}=+\infty$, meaning
that the entry is unobserved. The symmetric matrix $\Phi$ is known.
We call it the precision profile, emphasizing that we take reciprocals
\emph{entry by entry}.

On dividing each noisy entry by its noise standard deviation we are
led to the following experiment. Put $t=\beta^2$ in the notation
of~\cite{DK}, let $W=t\Phi/n$ have entries $w_{ij}$, and observe
\begin{equation}\label{eq:model}
 Y_{ij}=Z_{ij}+\sqrt{w_{ij}}\,G_{ij},\qquad 1\le i\le j\le n,
\end{equation}
where the $Z_{ij}$ are independent standard normals, independent of
$X$. Set $Y_{ji}=Y_{ij}$. At zero precision we have inserted a pure
noise coordinate, which one can always generate independently. Unless
specified otherwise we include the diagonal, with one observation per
entry just as above the diagonal. We write $P$ for the planted law
of $Y$ and $Q$ for its law when $Y=Z$. Expectations under planting
can also involve the unobserved $X$. A prior and a profile may depend
on $n$, and all parameters specifying them are available to the
statistician. All logarithms are natural unless indicated otherwise.

\paragraph{Detection.}
We say that a sequence of tests
$\varphi=\varphi_n$ achieves \emph{strong detection} if
\[
       Q(\varphi=1)+P(\varphi=0)\longrightarrow0.
\]
The smallest possible sum of errors is
$\int\min\{1,dP/dQ\}\,dQ$ by the likelihood ratio test. Thus impossibility of strong detection
does allow a test to have some advantage over guessing.

For a statistic $f=f_n$ with finite second moments, we say that $f$
\emph{strongly separates} if eventually the two means differ and
\[
 \sqrt{\Var_P f}+\sqrt{\Var_Q f}
       =o\big(|\E_P f-\E_Q f|\big).
\]
By Chebyshev's inequality, comparing $f$ with the midpoint between
its means then gives strong detection. A statistic can be very useful
after thresholding even if its standard deviation is large. This is
why we specify the implication we use.

We say that $P$ is \emph{contiguous} to $Q$ when every sequence of
events of probability tending to zero under $Q$ also has probability
tending to zero under $P$. Taking the event that the test declares a
signal shows why contiguity rules out strong detection.

\paragraph{Recovery.}
In discussing squared error we assume $\E\|G\|_F^2<\infty$.
For an integer $D\ge0$,
write
\begin{equation}\label{eq:risk}
 R_D=\frac1{n^2}\left(\E\|G\|_F^2
       -\inf_{\deg F\le D}\E\|G-F(Y)\|_F^2\right).
\end{equation}
Here $\langle A,B\rangle_F=\sum_{i,j}A_{ij}B_{ij}$,
$\|A\|_F^2=\langle A,A\rangle_F$, and the degree bound applies to
the total degree of each entry of $F$. Both expectations are under
planting. At $D=\infty$ we take the infimum over all measurable
estimators. When the second moment is finite, conditioning on $Y$
and expanding the square gives
\[
 R_\infty=\frac1{n^2}\E\|\E[G\mid Y]\|_F^2.
\]
The analogous projection formula holds for square integrable polynomials
of degree at most $D$.

We call recovery \emph{weak} if the gain over the zero matrix stays
bounded away from zero, that is, $\liminf R_D>0$ in the class at
issue. In the sign model $n^{-2}\|G\|_F^2=1$, and one already gains
$1/n$ by writing ones on the diagonal. For the sparse prior studied
below, $n^{-2}\E\|G\|_F^2\to1$. We will explicitly say when a stronger
conclusion, such as recovering every sign on a given set, is possible.
The distinction matters even for a rank-one matrix, since changing
the sign of $x$ changes nothing about $xx^\top$.

\paragraph{What kind of computational lower bound?}
We ask whether a polynomial of degree at most $D$ strongly separates
and whether $R_D$ stays bounded away from zero. Its coefficients can
depend arbitrarily on the profile and the prior. We impose no limit on
their number or on the work done to choose them. Conversely, our
lower bounds on polynomial degree do not preclude arbitrary nonlinear processing of
polynomial estimates, successful threshold tests with poorly behaved
moments, or general polynomial-time algorithms. Except in the bit model of Section~\ref{sec:C15}, when giving running
times we count real arithmetic operations and comparisons, with the
weights and their square roots available.

\subsection{Gaussian likelihoods}

Let $\mu=(\sqrt{w_{ij}}G_{ij})_{i\le j}$, counting each
off-diagonal entry once. We use the identities
of~\cite[Propositions~2.4--2.5]{KWB} for a Gaussian shift,
\[
 L_\mu(y)=e^{\langle y,\mu\rangle-\|\mu\|^2/2},\qquad
 L(y)=\frac{dP}{dQ}(y)=\E_\mu L_\mu(y),\qquad
 \E_Q L^2=\E_{\mu,\nu}e^{\langle\mu,\nu\rangle},
\]
where $\nu$ is an independent copy of $\mu$. The last formula
explains a recurrent difficulty in detection. Two unusually similar
spikes may be very unlikely, but their overlap is exponentiated.
Sections~\ref{sec:C12} and~\ref{sec:C04} give two ways of restricting
this calculation to likely events.

Write $\KL(P\|Q)=\E_P\log L$. For a hidden variable $U$, the
mutual information $I(U;Y)$ satisfies~\cite[Theorem~4.1, (4.2)]{PWbook}
\[
 \E_U\KL(P_{Y\mid U}\|Q)=I(U;Y)+\KL(P_Y\|Q).
\]
For $U=X$ the left side equals $\E\|\mu\|^2/2$. In the permutation
example it will be important to let $U$ specify only some of the signs.

For a standard Gaussian vector $Z$ we use the Gaussian Poincar\'e
inequality $\Var f(Z)\le\E\|\nabla f(Z)\|^2$~\cite[(1)]{Chatt}.
For a mixture of bounded shifts the log likelihood is smooth, with
gradient equal to the posterior mean of the shift~\cite[Lemma~2, (68)]{GSV}.
In particular the gradient is bounded at each fixed $n$, also after
translating the argument by a fixed vector.

%% file: body.tex
\input{C10.tex}
\input{related.tex}
\input{C02.tex}
\input{C08.tex}
\input{C03.tex}
\input{C17.tex}
\input{C09.tex}
\input{C01.tex}
\input{C11.tex}
\input{C12.tex}
\input{C18.tex}
\input{C16.tex}
\input{C07.tex}
\input{C14.tex}
\input{C15.tex}
\input{C04.tex}
\input{C05.tex}
\input{C06.tex}
\input{C13.tex}
\input{conclusion.tex}

%% file: C10.tex
\section{Two thresholds for a fixed prior and a fixed profile}\label{sec:C10}

Here is a family of examples in which we can locate both the statistical
and the low-degree thresholds. We choose a list of possible sign vectors,
give the statistician the list, and plant a uniformly chosen member of
it. There will be two ways to detect the signal. We can look for evidence
of a spike without using the list at all, or we can check whether the
observations agree unusually well with some member of the list. Once we
have chosen the list and the noise profile, we will vary only $t=\beta^2$
in~\eqref{eq:model}.

Let $\Phi$ be symmetric, with zero diagonal, and suppose that
\[
 0\le \Phi_{ij}\le C,\qquad \|\Phi/n\|_{\op}=1,\qquad
 a_n:=\frac1{n^2}\sum_{i,j}\Phi_{ij}\longrightarrow a>0.
\]
Thus $W=t\Phi/n$ has largest eigenvalue $t$. In particular, $t=1$
is the transition suggested by the low-degree bounds of~\cite{DK}.
To specify the list we take a binary matrix $U$ of size $n\times k$
and a binary vector $v$ of length $n$. For a uniform message
$m\in\mathbb F_2^k$, put
\[
 x=(-1)^{Um+v},\qquad G=xx^\top,
\]
where the exponent is computed modulo two, coordinate by coordinate.
We call the map from $m$ to $x$ the public code.

Suppose $k/n\to\rho\in(0,1)$. For any given sign vector the expected
log likelihood ratio of its observation law against pure noise, under
that law, is
\[
 \frac12\sum_{i<j}w_{ij}=\frac{nt a_n}{4}.
\]
Equating this with the logarithm of the length of our list gives a
second candidate for a transition,
\[
 \tau_n=\frac{4k\log 2}{n a_n}\longrightarrow
 t_0:=\frac{4\rho\log 2}{a}.
\]
Throughout the theorem we assume $\tau_n=t_0+o(n^{-1/2})$ to specify
what happens at equality. For any profile as above we can ensure this
by taking $k=\lfloor n a_n t_0/(4\log 2)\rfloor$.

\begin{theorem}\label{thm:C10}
Under these assumptions there is a deterministic sequence of public
codes, independent of $t$, and constants $c,\eta>0$ with the following
properties. Every collection of at most $\lfloor\eta n\rfloor$ signs
consists of independent uniform signs. For every fixed $t\ge0$,
\begin{enumerate}
\item Strong separation by polynomials of degree at most $cn$ is possible
exactly when $t\ge1$. In this case every diverging degree budget suffices.
Weak recovery by polynomials of degree at most $cn$ is possible exactly
when $t>1$, in which case degree $O_t(\log n)$ suffices.
The positive results in this part admit deterministic polynomial-time
algorithms in the real arithmetic model.
\item Unrestricted strong detection is possible exactly when
$t\ge1$ or $t>t_0$. Unrestricted weak recovery is possible exactly
when $t>1$ or $t\ge t_0$.
\item If $t_0\le1$, let $H_n(t)$ denote any of $R_\infty$, the optimal
probability of recovering the message, and the optimal probability of
recovering $G$ exactly. Then, writing $\Phi_{\mathrm G}$ for the
standard normal distribution function,
\begin{equation}\label{C10:uniform}
 \sup_{t\ge0}\left|H_n(t)-\Phi_{\mathrm G}\left(
     (t-t_0)\sqrt{\frac{n a}{8t_0}}\right)\right|\longrightarrow0 .
\end{equation}
If $t_0>1$, all three quantities tend to zero at $t=1$.
\end{enumerate}
\end{theorem}
\input{fixed-t.tex}

All three relative positions of the thresholds occur even with the same
inhomogeneous profile. For instance, divide an even number of vertices
into two equal groups, assign off-diagonal precisions $3$ within groups
and $1$ across groups, and multiply these precisions by $n/(2n-3)$.
Every row sums to $n$, so $a_n=1$ and $\|\Phi/n\|_{\op}=1$.
Taking $k=\lfloor\rho n\rfloor$ puts $t_0$ below, at or above one
according as $\rho$ is below, at or above $1/(4\log 2)$.

If $t_0<1$ we have gaps for both tasks throughout
$(t_0,1)$. At the left endpoint the best estimate explains half the
squared norm of the signal, yet no test has vanishing error. At the
right endpoint we can already strongly separate, yet no polynomial
estimator of degree at most $cn$ achieves weak recovery. These are
restrictions on the means and variances of polynomial statistics and on
the squared errors of polynomial estimators. The cost of searching the
list can be exponential, and we do not rule out a faster way to exploit
it.

When $t_0=1$, the two transitions occur together. At this common
point the unrestricted gain tends to $1/2$, while the gain at degree
$\lfloor cn\rfloor$ has order $n^{-2/3}$. When $t_0>1$, the spectral
transition comes first. In this case we make no assertion that $t_0$
locates the transition for exact recovery above one.
\input{one-block.tex}

\paragraph{Moments of the public code.}\label{par:code}
Draw the entries of $U,v$ independently and uniformly. Fix
$0<\kappa<\rho$ and choose $0<\eta<1/2$ with binary entropy
$H_2(\eta)<\kappa$ in bits. The dual of the image of $U$ is
$\ker U^\top$. The random parity check bound
\cite[Lemma~3.1.14 and (4.4)]{GRS} gives
\[
 \Pr\{\exists z\in\ker U^\top,\ 1\le\mathrm{wt}(z)\le\eta n\}
 \le 2^{nH_2(\eta)-k}=o(1).
\]
Here $\mathrm{wt}$ denotes Hamming weight. The same bound applies to
a matrix with fewer rows, by padding the vector with zeros. A uniform message gives a uniform word on the
image even if $U$ has a kernel. By~\cite[Proposition~9]{HW}, outside
the exceptional event any $\lfloor\eta n\rfloor$ coordinates are
independent and uniform. Translation by $v$ and conversion to signs
preserve this property.

Holmgren and Wein~\cite[Section~5.2]{HW} use this property for a
binary word observed after resampling some of its coordinates.
Here we observe noisy products of pairs of signs. Upon substituting
\eqref{eq:model}, the first two moments of a polynomial of degree
$D\le cn$, $c=\eta/5$, and its correlation with $x_ix_j$ involve
at most $\max(4D,2D+2)\le\eta n$ signs per monomial for large $n$.
Thus these moments and all polynomial risks agree with those for
independent signs, simultaneously for all strengths and coefficients,
even coefficients chosen after seeing the code.

\begin{proof}[Proof of Theorem~\ref{thm:C10}]
We use the independent-sign bounds and the decoding theorem proved below. There is a small issue with the order of
quantifiers. The decoding theorem gives estimates for a typical code at
a specified strength. We want to choose one code before we decide how
strong to make the signal.

Below one, the independent-sign likelihood has bounded second moment
by~\cite[Proposition~3.1]{BM}, ruling out strong separation by
Cauchy--Schwarz after centering under $Q$. At and above one we use
Theorem~\ref{thm:C02}, since deleting a bounded number of vertices
changes $W$ by $O_t(n^{-1/2})$ in Frobenius norm after padding with
zeros. The polynomial recovery assertions, including the order at one,
follow from Theorem~\ref{thm:C03}.

Suppose now that $t_0\le1$. For fixed $z\in\R$ put
\[
 t_n(z)=t_0+z\sqrt{\frac{8t_0}{n a}},\qquad
 s=\sum_{i<j}w_{ij}=\frac{n a_n t_n(z)}{2}.
\]
At this strength $s\asymp n$ and $\|W\|_{\op}\le1+O_z(n^{-1/2})$.
By Theorem~\ref{thm:C06}, including its bound on the centering error,
each $H_n(t_n(z))$ differs by $o(1)$ in probability over the code from
\[
 \Phi_{\mathrm G}\left(\frac{s/2-k\log 2}{\sqrt s}\right)
 =\Phi_{\mathrm G}\left((t_n(z)-\tau_n)
             \sqrt{\frac{n a_n}{8t_n(z)}}\right)
 \longrightarrow \Phi_{\mathrm G}(z).
\]
This is where the accuracy of the centering matters.

For each code the three functions $H_n$ are nondecreasing and the
optimal sum of testing errors is nonincreasing. Indeed, from $Y$ at
$t'>t\ge0$ we obtain an observation at $t$ by forming
$\sqrt{t/t'}\,Y+\sqrt{1-t/t'}\,Z'$ with fresh independent standard
Gaussian noise. This simulation also preserves $Q$.

Choose a finite grid of $z$'s such that the normal mass of each
intervening interval and both tails is at most $\epsilon$. With
probability tending to one, the three approximations at all grid
points hold within $\epsilon$. Monotonicity and $0\le H_n\le1$ then
give error at most $2\epsilon$ everywhere, including the tails. Thus
the supremum in~\eqref{C10:uniform} tends to zero in probability.

If $t_0<1$, we also need to decide the testing question at $t=t_0$.
Theorem~\ref{thm:C06} gives the empty-set probability in
Corollary~\ref{C04:gap} as $1/2+o(1)$ there. The corollary bounds the
optimal sum of errors away from zero with probability tending to one.
This settles impossibility for all $t\le t_0$ by monotonicity.
At any fixed $t>t_0$, choose $u$ strictly between $t_0$ and
$\min(t,1)$. At $u$ the empty-set probability tends to zero, so the
same corollary gives strong detection for typical codes.

For $t_0\ge1$, at each fixed $0<u<1$ the empty-set probability tends
to one, since $s/2-k\log 2$ at $u$ is bounded above by a negative constant times $n$.
The corollary again bounds the testing errors away from zero.
For $t_0>1$ the same comparison at one in
Theorem~\ref{thm:C06} gives $H_n(1)\to0$ in probability.
Above one weak recovery already follows from the polynomial result.

It remains to fix the codes. Impose the testing comparisons at rational
$u$ in the indicated open intervals, the endpoint conditions, the
independence property and, when applicable, \eqref{C10:uniform}.
Enumerate these requirements. For every $j$, all sufficiently large
$n$ admit a code meeting the first $j$ requirements with tolerance
$1/j$ in the convergences and half the positive lower bounds for
impossibility. This follows by the finite union bound. Choosing $j$
to grow sufficiently slowly and using monotonicity gives a single
sequence of codes working at every fixed strength.
\end{proof}

%% file: fixed-t.tex
\begin{figure}[!htb]
\centering
\begingroup
\definecolor{fixedInk}{HTML}{1C486B}
\definecolor{fixedRust}{HTML}{93421D}
\definecolor{fixedGuide}{HTML}{AAB6BE}
\begin{tikzpicture}[
  x=1pt,y=1pt,
  every node/.style={inner sep=0pt,outer sep=0pt,font=\small},
  supporting/.style={draw=fixedGuide,line width=.4pt},
  guide/.style={supporting,dash pattern=on 1.4pt off 1.7pt},
  active/.style={line width=1.7pt},
  rowname/.style={anchor=west}
]
  \path[use as bounding box] (0,0) rectangle (6.25in,179);
  \node[rowname,fixedInk] at (1,135) {Strong detection};
  \node[rowname,fixedRust] at (1,112) {Strong separation, $D\le cn$};
  \node[rowname,fixedInk] at (1,84) {Weak recovery};
  \node[rowname,fixedRust] at (1,61) {Weak recovery, $D\le cn$};
  \draw[supporting] (1,34) -- (449,34);
  \node[rowname] at (1,19) {$\lim R_\infty$ at $t=1$};
  \node[rowname] at (1,4) {$\lim R_{\lfloor cn\rfloor}$ at $t=1$};
  \foreach \offset/\titlemath/\gain in
      {131/{t_0<1}/1,239/{t_0=1}/{1/2},347/{t_0>1}/0}{
    \begin{scope}[shift={(\offset,0)}]
      \node at (46,170) {$\titlemath$};
      \node at (46,19) {$\gain$};
      \node at (46,4) {$0$};
      \draw[guide] (62,52) -- (62,145);
      \node at (62,43) {$1$};
      \node at (0,43) {$0$};
      \draw[supporting,->] (83,43) -- (92,43);
      \node at (98,43) {$t$};
      \foreach \y in {135,112,84,61}
        \draw[supporting] (0,\y) -- (92,\y);
      \draw[active,fixedRust] (62,112) -- (92,112);
      \fill[fixedRust] (62,112) circle[radius=3pt];
      \draw[active,fixedRust] (62,61) -- (92,61);
      \draw[fixedRust,fill=white,line width=1.1pt] (62,61) circle[radius=3pt];
      \ifnum\offset=131\relax
        \draw[guide] (32,52) -- (32,145);
        \node at (32,43) {$t_0$};
        \draw[active,fixedInk] (32,135) -- (92,135);
        \draw[fixedInk,fill=white,line width=1.1pt] (32,135) circle[radius=3pt];
        \draw[active,fixedInk] (32,84) -- (92,84);
        \fill[fixedInk] (32,84) circle[radius=3pt];
      \else
        \draw[active,fixedInk] (62,135) -- (92,135);
        \fill[fixedInk] (62,135) circle[radius=3pt];
        \draw[active,fixedInk] (62,84) -- (92,84);
        \ifnum\offset=239\relax
          \fill[fixedInk] (62,84) circle[radius=3pt];
        \else
          \draw[fixedInk,fill=white,line width=1.1pt] (62,84) circle[radius=3pt];
        \fi
      \fi
    \end{scope}
  }
\end{tikzpicture}
\endgroup
\caption{\textbf{Detection and recovery with one fixed public code.}
For each profile we keep the public code fixed and take $W=t\Phi/n$.
A heavy line extends to the right over all fixed $t$ for which the
task is possible. A filled dot includes the endpoint and an open dot
excludes it. The first and third rows allow arbitrary procedures.
The other two ask for strong separation and weak recovery by polynomials
of degree at most $cn$, for a sufficiently small constant $c>0$.
Here $t_0=4\rho\log 2/a$ and $\tau_n=t_0+o(n^{-1/2})$ as in Theorem~\ref{thm:C10}.
At $t=t_0<1$ the unrestricted Gram gain tends to $1/2$,
although strong detection is impossible. At $t=1$ we can always
strongly separate. The last two rows give the limiting Gram gains
at that point.}
\label{fig:fixed-t}
\end{figure}

%% file: one-block.tex
\paragraph{A convention for the proof.}
Section~\ref{sec:C04} allows the decoder to recover some subset of
several messages. Here there is only one message. The \emph{empty-set
probability} used below is the probability, under planting with
independent uniform signs, that
\[
 \log \E_{x'}L_{\mu(x')}(Y)>
     \log L_{\mu(x)}(Y)- k\log 2+n^{1/4},
\]
where $x$ is the true sign vector and $x'$ is an independent copy.
We compare the score for averaging over all signs with that for
specifying the true signs at a cost of $k\log 2$ nats. The empty
set wins if the former score exceeds the latter by more than $n^{1/4}$.

%% file: related.tex
\section{Related work}\label{sec:related}

\paragraph{The role of the groups.}
One way to introduce inhomogeneity into the spiked Wigner model is to
partition the vertices into a fixed number of groups and specify a
noise variance for each pair of groups. Pak, Ko and Krzakala~\cite[(2.5)--(2.6) and Conjecture~2.6]{PKK}
proposed a spectral algorithm and conjectured a transition in its
performance. For a fixed number of groups see Mergny, Ko and
Krzakala~\cite[Theorem~2.1]{MKK}. For signs, the quantitative bound
on the largest eigenvalue of Bandeira, Cipolloni, Schr\"oder and van
Handel~\cite[Theorem~3.10]{BCSvH} also allows the number of groups
to grow under additional regularity assumptions. A useful feature of
\cite[Proposition~1.9]{DK} is that the groups disappear from the
expression for the threshold. It suffices to know the largest
eigenvalue of the matrix of reciprocal variances.

The low-degree lower bound of De and Kunisky~\cite[Theorem~1.10]{DK}
for block profiles already allows bounded, centered i.i.d.\ rows of
any fixed dimension with covariance of operator norm at most one.
It is in passing to a general profile in Theorem~1.11 there that
symmetry and rank one are assumed. For independent uniform signs
with the diagonal omitted, the second moment of the likelihood ratio
has a particularly simple interpretation. The coordinatewise product
of two independent spikes is again a vector of independent signs,
so we obtain the partition function of an Ising model. In this
case Bhowal and Mukherjee~\cite[Proposition~3.1]{BM} give an expansion
even beyond the determinant term of Section~\ref{sec:C01}. Indeed
for $w_{ij}\le L/n$ with $L>0$ and a fixed gap below one take
$M=nW/L$ and $\beta=L$ in their notation.

One can also have groups on the \emph{signal} side. For instance, given
two spiked matrices with independent noises, group together the two
copies of each vertex and leave all observations between the matrices
missing. If the corresponding entries $(x,y)$ have mean zero, variance
one and correlation $u$, then for an independent copy $(x',y')$,
$\E[(xx')(yy')]=u^2$. This explains the squared correlation in the
two-view threshold of Li~\cite{Li} and the entrywise square of the
matrix of limiting inner products in the spectral results of Yang,
Sen and Lu~\cite{YSL}. Li uses cycles and paths decorated according to
the view furnishing each edge to obtain separation and recovery above
the transition. For another approach to polynomial separation given
suitable control of a spectral outlier, see Buckser and Wein~\cite{BW}.

\paragraph{The homogeneous critical point.}
It is instructive to see how much one can deduce from earlier results
for independent uniform signs and $w_{ij}=1/n$ off the diagonal.
First, strong detection follows from the subcritical testing errors
computed by El Alaoui, Krzakala and Jordan~\cite[Corollary~5]{EKJDet}.
Indeed, by adding noise we can decrease every weight to $t/n$ for
any fixed $t<1$, and the limiting sum of optimal errors in this
less informative experiment tends to zero as $t$ increases to one.
For strong separation one can instead use the cycle moment estimates
of Banerjee and Belius~\cite[Propositions~2.1 and~3.3]{BBel},
first at fixed lengths and then letting the cutoff grow slowly.
We spell out the normalization in Section~\ref{sec:C02}.

Second, the information percolation bound of Abbe and Boix~\cite[Theorem~3.6]{AB}
bounds the squared $L^2$ norm of the posterior mean of a sign product
by a connection probability. See also Polyanskiy and Wu~\cite{PW} for
the impossibility of weak recovery at criticality. Here the retention
probability of each edge is $\E\tanh^2(1/n+Z/\sqrt n)=1/n+O(n^{-2})$
for standard normal $Z$. The expected size of the component of a
given vertex in the resulting Erd\H{o}s--R\'enyi graph is of order
$n^{1/3}$~\cite[Theorem~1.3]{JW}. Choosing a second vertex uniformly thus gives
$R_\infty=O(n^{-2/3})$.

Even the matching lower bound can be read off from a spectral result.
Divide the observations by $\sqrt n$ and supply independent diagonal
entries with law $\mathcal N(1/n,2/n)$. Conditional on $u=x/\sqrt n$,
we obtain a Gaussian orthogonal ensemble matrix plus $uu^\top$.
For a leading unit eigenvector $v$, Bao, Wang and
Zhu~\cite[Theorem~1.8]{BWZ} give convergence in distribution of
$n^{1/3}|\langle u,v\rangle|^2$ to a positive random variable.
Consequently $\E|\langle u,v\rangle|^2\ge c n^{-1/3}$ for some $c>0$ by truncating the rescaled overlap at one.
The estimator $a n^{2/3}vv^\top$ then gives gain at least
$(2ac-a^2)n^{-2/3}$, positive for small fixed $a$. Averaging out the
supplied diagonal can only improve the estimate.

\paragraph{Degree and estimation error.}
The spectral argument leaves open the dependence on degree and on
the profile. Sohn and Wein~\cite[Theorem~2.6]{SW} obtain a geometric
sum in the degree-dependent correlation bound for homogeneous noise,
allowing quite general priors and even growing rank. For related
calculations of posterior overlaps at fixed signal strength see
\cite[Proposition~9]{EKJDet} and \cite[Appendix~B]{JCL} for the
model without diagonal observations. Fu, Jones, Sohn and
Wein~\cite{FJSW} compare polynomial estimation error with that of
approximate message passing in the homogeneous rank-one problem.
An additive $o(1)$ comparison alone cannot resolve the gains of order
$1/n$ or $n^{-2/3}$ of interest here. We use the dual approach
to estimation under the planted law in~\cite{SW,FJSW}.

For estimation by self-avoiding walks see Ding, Hopkins and
Steurer~\cite[Definition~1.5 and Appendix~A.5]{DHS},
including their nonbacktracking estimator. The nonbacktracking walks of Section~\ref{sec:C03}
are easier to evaluate for lengths of order $n^{1/3}$, at the cost
of having to account for repeated visits. Related counting arguments
appear in Sodin~\cite{Sodin} and Liu and Zou~\cite{LZ} in the study of
eigenvalues near the spectral edge. Here we need a second moment for
walks between two specified vertices in the presence of the signal.

\paragraph{Statistical thresholds.}
For finitely many groups the variational formula we use at fixed
sparsity comes from Behne and Reeves~\cite{BR}. For continuum limits see Guionnet, Ko, Krzakala and
Zdeborov\'a~\cite[Hypothesis~2.11 and Theorem~2.13]{GKKZ} for a
positive semidefinite limiting kernel and Rossetti and
Reeves~\cite[Condition~3 and Theorem~3]{RR} for convergence of
bounded amplitudes in $L^1$. We allow the profile to vary with $n$ without
assuming convergence. Even after establishing the formula in this
generality, there is a difficulty with using it for testing. Relative
entropy sublinear in $n$ can still be large enough for strong detection.
We adapt a device of Mossel, Sly and Sohn~\cite[Section~3.1.2, (37)--(39)]{MSS}
for planted factor graphs. We use the overlap of two posterior samples
to decide which contributions to a second moment to keep. In the
Gaussian problem we can bound the retained contribution by a low-degree
likelihood norm using~\cite[Theorem~2.5]{BAH}. This also lets us compare the output laws for different
priors directly in total variation.

\paragraph{Random codes.}
Holmgren and Wein~\cite[Proposition~9 and Section~5.2]{HW}
use dual distance to hide a code from low-degree polynomials.
Here a monomial observes pairs of coordinates through the Gaussian
channel. We use the resulting moment agreement for estimation as
well as testing.
For estimation transitions of random codebooks in Gaussian noise
see Merhav, Guo and Shamai~\cite{MSG}. The choice of which messages
to decode has counterparts in multiple-access channels and
interference networks~\cite{MK,BEK}. Simulating an output law by
averaging over a random list of inputs is known as channel
resolvability~\cite{Oohama}. To assess the Gram loss we must also
keep track of the hidden signs, including the information conveyed
by which messages we chose to decode. For a single codebook we
discuss the relation with the all-or-nothing criterion of Niles-Weed
and Zadik~\cite{NWZ} in Section~\ref{sec:C06}. The use of fluctuations
of information density to determine decoding probabilities is
classical~\cite{Hayashi}. For finitely many weight classes the
limiting variational formula underlying the cubic correction can
also be obtained from Alberici et al.~\cite{ACCM}. Here the precision
needed to locate the decoding window concerns the error in the
\emph{total} mutual information on the scale $\sqrt n$.

\paragraph{Sparse signals and computational assumptions.}
The sparse example in \cite[Section~1.4.2]{DK} builds on the
homogeneous testing bounds of Banks et al.~\cite[Theorem~1, (5)]{BMV}. Our
conditional polynomial-time bounds concern sparsity tending to zero
with dimension. Brennan, Bresler and Huleihel~\cite{BBH18}
give a planted clique reduction for sparse spiked Wigner detection
with a composite alternative. Their work on submatrix
detection~\cite[Appendices~C and~D]{BBH} already treats varying entry laws and provides
the diagonal construction and multivariate sampling method we use.
For the idea of checking an estimate on another observation of
the same hidden signal see Brennan and Bresler~\cite[Section~9]{BB}.
Here a reduction from ordinary planted clique must reproduce the
specified i.i.d.\ prior and the joint law needed to check an estimate,
with the same rounding convention as in the statistical bounds.

%% file: C02.tex
\section{Strong separation at the critical point}\label{sec:C02}

The divergence calculations of
\cite[Theorems 1.12 and 1.13]{DK} concern a polynomial whose change in
expectation is large compared with its standard deviation under $Q$.
The same polynomial might fluctuate a great deal more under $P$.
Our first task, then, is to find a collection of monomials for which
we can understand both variances. We will see that simple cycles do
particularly well in this respect. At the critical point we will need
to add up cycles of many different lengths.

There is a second difficulty specific to inhomogeneous noise. Suppose
that one row of the matrix is observed much more accurately than all
of the others. A large eigenvalue of the precision matrix might be due
entirely to this one row. If the corresponding $x_i$ has an atom at
zero, then with positive probability we see no signal at all in this
row. We therefore ask that the eigenvalue survive the deletion of
any bounded number of vertices.

\begin{theorem}\label{thm:C02}
Let $r$ be fixed. Suppose that every collection of at most $h_n$ rows
of $X$ is independent, where $h_n\to\infty$, and that
\[
 \E x_i x_i^\top=\Sigma,\qquad
 \|\Sigma\|_{\op}=1,\qquad
 L:=\max\{1,\sup_{n,i}\E\|x_i\|^4\}<\infty .
\]
The common second moment matrix may depend on $n$. We allow arbitrary
nonnegative symmetric weights $W$, including zeros. Suppose that,
for every fixed integer $h\ge 0$,
\begin{equation}\label{C02:deletion}
 \liminf_{n\to\infty}\ \min_{\substack{S\subseteq[n]\\ |S|\le h}}
       \|W_{S^c,S^c}\|_{\op}\ \ge 1 .
\end{equation}
For every $D=D_n\to\infty$ there are polynomials of degree at most $D$
achieving strong separation. Given $W$, its entrywise square roots,
$D$ and $h_n$, one can construct and evaluate such a statistic and
a threshold for strong detection deterministically in $n^{3+o(1)}$
arithmetic operations and comparisons.
\end{theorem}

Let us check how the theorem applies to \cite{DK}. Since $W$
is symmetric and entrywise nonnegative, its largest eigenvalue equals
$\lambda=\|W\|_{\op}$. If $\max_{ij}w_{ij}=O(1/n)$, setting the rows
and columns in $S$ to zero changes $W$ by $O(\sqrt{h/n})$ in Frobenius
norm. Thus $\liminf\lambda\ge 1$ suffices. This covers the
block-structured model of \cite[Theorem 1.12]{DK}, by the eigenvalue
formula in \cite[Proposition 1.9]{DK}.

For general weights suppose that a top unit eigenvector $v$ satisfies
$\|v\|_\infty=o(1)$. We may take $v$ nonnegative, since replacing its
entries by their absolute values can only increase the Rayleigh
quotient. The terms in $v^\top Wv$ lost upon deleting $S$ have sum at most
\[
 2\sum_{i\in S} v_i(Wv)_i
   =2\lambda\sum_{i\in S} v_i^2
   \le 2\lambda h\|v\|_\infty^2.
\]
The remaining vector has norm at most one. Again $\liminf\lambda\ge 1$
suffices, even with no upper bound on the entries of $W$. This covers
\cite[Theorem 1.13]{DK} under its eigenvector hypothesis alone, without
its additional positive semidefinite or bounded rank hypothesis.
In both cases, writing $W=\beta^2\Phi/n$, we obtain strong separation
also at $\beta=\beta_*$ whenever the critical value of \cite{DK} is finite.

\subsection{Limiting the contribution of one vertex}

\begin{proof}[Proof of Theorem~\ref{thm:C02}]
We will use individual entries as well as cycles. For example, a term
$\sqrt{w_{ii}}Y_{ii}$ contributes $w_{ii}\|x_i\|^2$ to the conditional
mean. Even if $w_{ii}$ is very large, a single such term need not
concentrate. Several terms involving the same row can give us the
same problem. We therefore put a limit on how much we will take
from all the entries incident to each vertex.

Regard the diagonal entries as loops. Assign nonnegative numbers
$g_e$ to the edges, subject to
\[
 g_{ij}\le\min\{w_{ij}^2,1\}\quad(i<j),\qquad
 g_{ii}\le\min\{w_{ii},1\},\qquad
 \ell_i:=\sum_{e\ni i}g_e\le1 .
\]
Count a loop once in $\ell_i$. Visit the entries of the upper triangle
in a fixed order and at each step take the largest $g_e$ allowed by
these inequalities. Write $A=\sum_e g_e$. Capping the sum at each
vertex limits the fluctuations due to any one random row.

To see this, consider the degree-two polynomial
\[
 V=\sum_{i<j}g_{ij}\frac{Y_{ij}^2-1}{w_{ij}}
       +\sum_i g_{ii}\frac{Y_{ii}}{\sqrt{w_{ii}}},
\]
omitting terms with zero denominator. Under $Q$, its mean is zero
and its variance is at most $2A$ by the bounds on $g_e$. Under $P$,
\[
 \E[V\mid X]=\sum_{i<j}g_{ij}G_{ij}^2+\sum_i g_{ii}\|x_i\|^2.
\]
Its expectation is at least $A$, since the two types of terms involve
$\tr(\Sigma^2)$ and $\tr(\Sigma)$, respectively. The conditional
variance, averaged over $X$, equals
\[
 \sum_{i<j}g_{ij}^2
     \left(\frac{2}{w_{ij}^2}+\frac{4\tr(\Sigma^2)}{w_{ij}}\right)
       +\sum_i\frac{g_{ii}^2}{w_{ii}}
 \ \le\ (2+4r)A .
\]
For this bound use $g_{ij}\le w_{ij}$ as well as
$g_{ij}\le w_{ij}^2$ off the diagonal. In the conditional mean,
the unweighted summands have second moments at most $L^2$ and
summands with disjoint vertex sets are independent for $h_n\ge4$.
Its variance is therefore at most
$L^2\sum_i\ell_i^2\le 2L^2 A$.

Call a vertex saturated if $\ell_i=1$. Form $B$ by zeroing the
saturated rows and columns of $W$ and setting the diagonal to zero.
At most $2A$ vertices are saturated. Each entry with both endpoints
unsaturated received its full individual allowance, which must be
less than one. Consequently
\[
 F^2:=\|B\|_F^2\le 2A,\qquad
 \sum_{i:\,\ell_i<1} w_{ii}\le A .
\]

\paragraph{Using cycles without knowing $\Sigma$.}
Choose
$K=\min\{D,\lfloor h_n/2\rfloor,n,\lceil\log_2\lceil\log_2 n\rceil\rceil\}$
for $n\ge 4$, using a constant statistic at the finitely many sizes
where $n<4$ or $K<4$. For each $k\ge4$ put
\[
 I_k=\{i:\|B_{i,*}\|_2\le 2^{-k^2}\},\qquad B_k=B[I_k,I_k].
\]
The more vertices a cycle has, the more ways it can intersect another
cycle. The rapidly decreasing cutoff will compensate for this in the
variance. For even $4\le k\le K$ with $k\ge F^2$, take the simple
undirected cycles $C$ of length $k$ on $I_k$. Counting each cycle
once up to cyclic shifts and reversal, put
\[
 U_C=\prod_{e\in C}(\sqrt{B_e}\,Y_e),\qquad
 p_C=\prod_{e\in C} B_e,\qquad
 T=\sum_C c_C U_C,\qquad m=\sum_C c_C p_C .
\]
Here $e=\{i,j\}$ indexes the corresponding matrix entry. We allow
any deterministic $c_C\in[1/2,1]$ so that we can choose them later
to make these sums easy to compute.

For comparison, suppose the $x_i$ are independent uniform signs
and $w_{ij}=1/n$ off the diagonal, with zero diagonal.
If we use all cycles with
$c_C=1$, the sum at length $k$ is
$C_{n,k}/(2k)$ in Banerjee and Belius~\cite[(7), Propositions~2.1
and~3.3]{BBel}, accounting for starting points and directions.
For fixed $K$, their estimates, including the second moment bound
following their (53), give the same limit for the difference of means
and for both variances, namely $\sum_{4\le k\le K,\ k\ {\rm even}}1/(2k)$. Thus strong
separation in this example follows already by letting $K$ grow
sufficiently slowly.

Any two cycles use at most $2K\le h_n$ vertices, so we have
independence of all the rows in each first or second moment term.
Under $Q$ distinct cycles are orthogonal since some edge occurs just
once. Thus $\E_Q T=0$ and $\Var_Q T=\sum_C c_C^2p_C\le m$.
Under $P$, averaging over the noise on a cycle of length $k$ leaves
$p_C$ times the product of the inner products around the cycle.
The latter is the trace of the product of the $x_ix_i^\top$ in
cyclic order. Hence $\E_P U_C=p_C\tr(\Sigma^k)\ge p_C$ and
$\E_P T\ge m$.

\paragraph{The variance under planting.}
Fix a cycle $C$ of length $k$. We claim that the sum of the absolute
covariances of $c_C U_C$ with $c_{C'}U_{C'}$ over all cycles $C'$
of length $\ell\ge k$ is $O(c_Cp_C)$. This will give $\Var_P T=O(m)$
by summing over $C$ and allowing both orders. We need consider only
cycles with a vertex in common.

Expand each factor $\sqrt{B_e}Y_e=\sqrt{B_e}Z_e+B_eG_e$.
The noise terms must be chosen on the same set of edges
$J\subseteq C\cap C'$ in both cycles to survive expectation.
The choice $J=C=C'$ gives $c_C^2p_C$. Each remaining choice
contributes in absolute value at most
\[
 2 L^{k+\ell}c_C p_C\prod_{e\in C'\setminus J} B_e .
\]
Indeed, each edge in $J$ contributes $B_e$, and each remaining
occurrence of an edge contributes $B_eG_e$. Each vertex contributes
at most four factors of $\|x_i\|$ on bounding the inner products.
The factor two allows the subtraction of the product of means when
$J=\varnothing$. Compare the expansions for bipartite cycles in
Banerjee and Ma~\cite[(32)--(37)]{BMa} and for decorated cycles in
Li~\cite[Proposition~2.3 and Lemmas~3.3--3.4, Appendix~B]{Li}.
Here the lengths can differ and the weights depend on the vertex labels.

For each position in a traversal of $C'$, record which vertex of
$C$ it visits, if any, and whether the outgoing edge belongs to $J$.
This gives at most $[2(k+1)]^\ell$ patterns. Cut $C'$ at its visits
to $C$, obtaining paths with both endpoints fixed. A single visit
gives a path returning to the same vertex. Discard the length-one
paths in $J$. At least one path remains, since the only simple cycle
contained in $C$ is $C$ itself.

Allowing each interior vertex to range freely over $I_\ell$ gives
an upper bound in which the sums over paths factor.
For a path of length $a$ from $i$ to $j$
the weight sum is then
\[
 (B_\ell^a)_{ij}\le 2^{-\ell^2}(\sqrt\ell)^{a-1},
\]
by the row bound on $I_\ell$ and $\|B_\ell\|_{\op}\le F\le\sqrt\ell$.
Even using the small factor only once, the total bound for the
remaining choices is at most
\[
 2c_Cp_C\sum_{\ell\ge k}2^{-\ell^2}
       \big[2(\ell+1)L^2\sqrt\ell\big]^\ell=O(c_Cp_C),
\]
as claimed.

\paragraph{Why the combined mean must grow.}
Suppose $A+m$ stays bounded along a subsequence. Then $F$ is bounded.
For each fixed even $k\ge4$, restricting to $I_k$ removes at most
$2^{2k^2}F^2$ vertices. Besides these and the saturated vertices,
delete the unsaturated vertices with $w_{ii}>\epsilon$, at most
$A/\epsilon$ more. By~\eqref{C02:deletion} the remaining submatrix
of $W$ has norm at least $1-o(1)$. Zeroing its diagonal costs at most
$\epsilon$ in operator norm. Letting $\epsilon$ decrease to zero gives
$\liminf\|B_k\|_{\op}\ge1$.

Fix $M\ge1$ bounding $F$ along the subsequence. Since $k$ is even,
$\tr(B_k^k)\ge\|B_k\|_{\op}^k$. How much of this trace comes from
walks with a repeated vertex? Two prescribed visits to the same
vertex split a closed walk into two of lengths $s$ and $k-s$, both
at least two for a nonzero contribution. Their weight sum is
\[
 \sum_i(B_k^s)_{ii}(B_k^{k-s})_{ii}
 \le 2^{-2k^2}M^{s-2}\tr(B_k^{k-s})\le 2^{-2k^2}M^{k-2}.
\]
For the first bound put $B_k^{s-2}$ between two copies of row $i$,
and for the second use the Frobenius bound on the eigenvalues.
There are at most $k^2$ choices of positions. Each simple cycle
occurs $2k$ times, and $c_C\ge1/2$. Thus for every fixed even
$k\ge\max\{4,M^2\}$, eventually among the lengths used,
\[
 \liminf\sum_{|C|=k}c_Cp_C\ge
     \frac{1-k^2 2^{-2k^2}M^{k-2}}{4k}.
\]
Summing over arbitrarily many fixed lengths contradicts boundedness of
$m$, since the right hand side is asymptotic to $1/(4k)$.

Thus $A+m\to\infty$. The degree of $V+T$ is at most $K$. Its mean
is zero under $Q$ and at least $A+m$ under $P$, and its variance
under either law is $O(A+m)$ by Cauchy--Schwarz. Hence it strongly
separates and we may use the threshold $(A+m)/2$.

\paragraph{Evaluating the statistic.}
Use the colorings in the proof of Alon and Gutner~\cite[Theorem~5]{AG}
with $q$ the least power of two at least $2K^2$ and
$\delta=1+2K^2/q$. In time $K^{O(1)}n\log n$ we obtain
$K^{O(1)}\log n$ colorings with $q$ colors such that every
$K$-set has distinct colors in at least half the colorings.
By extension to a $K$-set this holds for smaller sets too.
Take $c_C$ to be the fraction with distinct colors on $C$.
This lets us evaluate a signed sum exactly, where a relative
approximation to an unsigned count would be of little use.

Use color coding~\cite{AYZ} as in \cite[Theorems~8 and~9]{AG}.
For each coloring, length $k$ and starting vertex in $I_k$, sum the
products along paths in $I_k$ by endpoint and set of colors used.
Start with the trivial path of weight one. Extend to any vertex of a
new color, multiplying by $\sqrt{B_e}Y_e$ for $T$ or $B_e$ for $m$.
With $k$ colors present, close by an edge to the start. Summing over
starts and dividing by $2k$ counts each retained cycle once. Averaging
over colorings gives the required coefficients. There are at most
$(q+1)^K=n^{o(1)}$ color sets and $O(n^3)$ choices of start,
endpoint and next vertex. Including all lengths and colorings gives
the stated bound.
\end{proof}

%% file: C08.tex
\subsection{The fourth moment and the meaning of separation}

Is the fourth moment assumption merely a convenience in bounding
the variance? Already for a single column we have the following
obstruction.
\begin{proposition}\label{C02:infinite}
Suppose the $x_i$ are i.i.d.\ centered scalars of variance one with
$\E x_i^4=\infty$. For every $n$, every $W$, and every polynomial $f$
such that $\E_P f(Y)^2<\infty$, we have $\E_P f(Y)=\E_Q f(Y)$.
\end{proposition}

\begin{proof}
For fixed noise $Z$ write
\[
 g_Z(x)= f\big((Z_{ij}+\sqrt{w_{ij}}x_i x_j)_{i\le j}\big).
\]
Kunisky~\cite[Appendix~B.4, proof of Theorem~19]{K21} uses square
integrability to bound the degree in each observation under a
heavy-tailed null law. Here we apply the same argument to $x_i$
under planting. For almost every choice of the noise and the other
coordinates, $g_Z$ is square integrable in $x_i$, hence affine in
$x_i$ since $\E x_i^4=\infty$. By independence and centering, averaging
over $x_i$ amounts to setting it to zero. The resulting polynomial
is again square integrable by Jensen's inequality. Repeating for all coordinates
gives $g_Z(0)=f(Z)$, and averaging over $Z$ proves the assertion.
\end{proof}

Thus the moment condition is sharp for a general assertion about
strong separation by polynomials. This argument says nothing about
the error of a test obtained by thresholding a polynomial of infinite
planted variance.

%% file: C03.tex
\section{Recovery at a given degree}
\label{sec:C03}

Let \(x_1,\ldots,x_n\) be independent uniform signs. In the cycle
calculation of Section~\ref{sec:C02}, every sign appears twice and
disappears from the conditional mean. If we stop one step short of
closing the cycle, we are left with a measurement of the product of
the signs at the two ends of a path. For estimation there is a price
to pay for having to join two \emph{specified} vertices.

In this section \(G=xx^\top\),
\(Y_{ij}=\sqrt{w_{ij}}x_i x_j+Z_{ij}\) for \(i<j\), and the \(Z_{ij}\)
are independent standard Gaussians, independent of \(x\). We put \(w_{ii}=0\)
before computing \(\lambda=\|W\|_{\op}\). Indeed, a diagonal observation
is independent of everything we want to estimate, and averaging over it
can only help. We assume \(0\le w_{ij}\le C/n\), with \(C\ge1\) fixed.
Write
\[
 S_D=\sum_{k=0}^D\lambda^k,\qquad
 \delta=(\lambda-1)_+,\qquad B_n=n^{1/3}+n\delta^2.
\]
We allow \(D=\infty\), with the usual convention for a divergent series.
Recall that \(R_D\) is the reduction in mean squared error, divided by
\(n^2\), obtained by the best degree-\(D\) estimator of \(G\) compared
with the zero estimator. For \(D=\infty\) we allow all measurable
estimators. In particular the known diagonal contributes \(1/n\).

\begin{theorem}\label{thm:C03}
Uniformly over the above profiles and \(D\in\{0,1,\ldots\}\cup\{\infty\}\),
\begin{equation}\label{C03:rate}
 R_D\asymp_C \frac{1}{n}\min\{S_D,B_n\}.
\end{equation}
Moreover, if \(S_D=o(B_n)\), then
\begin{equation}\label{C03:equiv}
 R_D=(1+o(1))\frac{1}{n^2}\sum_{k=0}^D\1^\top W^k\1 ,
\end{equation}
where \(\1\) is the vector of ones.
A single deterministic algorithm attains the order in
\eqref{C03:rate} and the equivalent in \eqref{C03:equiv} whenever
the latter applies. It computes a polynomial estimator of degree at most
\(L\le D\) with \(L=O_C(n^{1/3})\), using
\(O_C(n^{10/3})\) real
arithmetic operations and comparisons.
\end{theorem}

For example, when \(n^{1/3}(1-\lambda)\to\infty\), the best unrestricted
gain is asymptotic to \(n^{-2}\1^\top(I-W)^{-1}\1\), since
\(S_\infty=(1-\lambda)^{-1}=o(n^{1/3})\) in~\eqref{C03:equiv}.
On the other side, if \(\lambda\ge1+\epsilon\) for fixed \(\epsilon>0\),
a positive fraction of the signal can be recovered by degree \(D\)
if and only if \(\lambda^D=\Omega(n)\). More
generally, when \(n\delta^3\to\infty\), reaching the order of the
unrestricted gain is equivalent to
\(\lambda^{D+1}=\Omega(n\delta^3)\), by summing the geometric series.
These statements concern squared error for polynomial estimators.
They give no lower bound for arbitrary functions of the output of such
an estimator.

At \(\lambda=1\) even the optimal estimator explains only a fraction of order
\(n^{-2/3}\). Indeed,
\(R_D\asymp_C\min\{(D+1)/n,n^{-2/3}\}\).
For the particularly simple example \(w_{ij}=1/(n-1)\) off the diagonal,
\eqref{C03:equiv} gives \(R_D\sim(D+1)/n\) for \(D=o(n^{1/3})\).
Thus the degree needed to attain the order of the optimal gain at the
transition is of order \(n^{1/3}\).
\input{degree-curve.tex}

For homogeneous noise Sohn and Wein~\cite[Theorem~2.6(a)]{SW}
obtain a geometric sum in an upper bound on the gain. Their
Theorem~2.6(b) states a logarithmic-degree recovery bound at a fixed
distance above the transition. Here we would like to understand how
much we can gain by continuing to much higher degrees,
including in the inhomogeneous setting of~\cite{DK}. For an upper
bound we will use information percolation~\cite{AB,PW}. Merely bounding the probability
of connection between two vertices forgets the degree constraint.
We will see how to retain the \emph{length} of the connecting path.
For a lower bound we will have to find a way to sum over very long
paths efficiently without paying too much for using an observation
several times.

\subsection{Replacing an observation by a revealed sign product}

Applying the scalar identity of Schramm and Wein~\cite[Fact~1.1]{SchW}
entrywise gives
\begin{equation}\label{C03:projection}
 R_D=\frac{1}{n^2}\sum_{i,j}\sup_f
 \frac{(\E[x_i x_j f(Y)])^2}{\E[f(Y)^2]},
\end{equation}
where \(f\) has degree at most \(D\) and \(0<\E f^2<\infty\), with
the degree condition dropped at infinity. All expectations here are
under the planted law.

\begin{lemma}\label{C03:erase}
Form a random graph by opening each edge \(ij\) independently with
probability \(1-e^{-w_{ij}}\). The supremum in \eqref{C03:projection}
is at most the probability that there is an open path of length at most
\(D\) joining \(i\) and \(j\). At infinity we require an open connection.
\end{lemma}

\begin{proof}
Consider one observation of a sign \(s\) with conditional laws
\(P_\pm=\mathcal N(\pm\sqrt w,1)\). Write
\[
 \mu=\tfrac12(P_++P_-),\qquad
 dP_s=(1+sh)\,d\mu,\qquad p=\int h^2\,d\mu.
\]
The single-edge posterior mean under a uniform input is \(h\).
Reflection interchanges \(P_+\) and \(P_-\), so \(\mu\) is symmetric
and \(h\) odd. By the affinity bound at the end of the proof
of~\cite[Theorem~21, p.~28]{PW16} with equal prior weights,
\[
 1-p=\int(1-h^2)\,d\mu\ge\left(\int_{\R}
 \sqrt{\frac{dP_+}{dy}\frac{dP_-}{dy}}\,dy\right)^2=e^{-w}.
\]
It therefore suffices to open each edge with its own probability \(p\).
For \(D=\infty\) this is precisely the bound of Abbe and
Boix~\cite[Proposition~3.2 and Theorem~3.6]{AB} for symmetric channels,
since the supremum is the expected square of the posterior mean of
\(x_i x_j\). For \(i=j\) we always use the empty path.

Now suppose \(D<\infty\). The same \(p\) occurs in the erasure
comparison of Polyanskiy and Wu~\cite[Theorem~3, Remark~3 and~(53)]{PW}.
We will need to track which observations each monomial uses.
To this end replace the observation of \(s\) by \(U=\xi s\), with
\(\xi\) an independent Bernoulli variable of mean \(p\).
We want to transfer a polynomial \(f\) to a function \(Tf\) of this
new observation, preserving its mean and never increasing its second
moment for \emph{each} value of \(s\).

Decompose \(f=u+v\) into its even and odd parts. The useful identity is
\[
 \int f^2\,dP_s
 =\int\big\{(1-h^2)u^2+(hu+sv)^2\big\}\,d\mu.
\]
The first term no longer depends on the sign, so we can use it to
bound the contribution when the sign is erased. Specifically, let
\[
 (Tf)(0)=\frac{\int(1-h^2)u\,d\mu}{1-p},\qquad
 (Tf)(s)=\frac{\int h(hu+sv)\,d\mu}{p}.
\]
When \(p=0\) only the first formula is needed. The mean at input \(s\)
equals \(\int(u+shv)\,d\mu=\int f\,dP_s\). Applying Cauchy--Schwarz
separately to the two numerators gives
\[
 (1-p)(Tf)(0)^2+p(Tf)(s)^2\le\int f^2\,dP_s.
\]
In particular \(T\) preserves constants.

Now replace one edge at a time, fixing the other observations while
applying \(T\). Conditional on \(x\), all the channels are independent.
Consequently the resulting \(F(U)\) preserves the conditional mean of
\(f(Y)\) given \(x\) and has no larger conditional second moment.

Fix the erasure indicators. An even power of an observation becomes a
constant depending on the indicators, and an odd power becomes zero
or a constant times a revealed sign product. Thus each monomial of
degree at most \(D\) becomes a multiple of a product of at most \(D\)
revealed edge signs. For \(i\ne j\), its correlation with \(x_i x_j\)
vanishes unless the vertices of odd degree in these edges are exactly
\(i,j\). These two vertices must then lie in the same component,
since every component has an even number of odd-degree vertices.
In particular they are joined by a path of length at most \(D\).

Writing \(A\) for the indicated path event with openings \(\xi\), we
have therefore shown
\[
 (\E[x_i x_j f(Y)])^2
 =(\E[{\bf 1}_A x_i x_j F(U)])^2
 \le \Pp(A)\E[f(Y)^2].
\]
\end{proof}

Taking a union bound over simple paths and then allowing all walks,
using \(1-e^{-w}\le w\), gives our first upper bound
\begin{equation}\label{C03:walkupper}
 R_D\le n^{-2}\sum_{k=0}^D \1^\top W^k\1\le S_D/n .
\end{equation}
For \(w_{ij}=t/n\) off the diagonal, Sohn and
Wein~\cite[Theorem~2.6(a)]{SW} obtain the geometric bound up to
constants for \(D\) below a small power of \(n\). Their parameter
is \(t\), while \(\lambda=(1-1/n)t\). The surviving terms of zero
excess in their cumulant bound are paths between the specified
vertices~\cite[Definition~5.1, Lemma~5.5 and p.~33]{SW}.

At \(\lambda=1\) the sum over all lengths in~\eqref{C03:walkupper}
is infinite. We have counted many paths witnessing the same connection.
We can get the other upper bound in~\eqref{C03:rate} by combining
two estimates for component sizes. Let \(S\) be the size of the open
component of an independent uniform vertex in Lemma~\ref{C03:erase}.
Then \(n R_D\le nR_\infty\le\E S\), including the diagonal.

The hazard matrix of this graph is exactly \(W\), since an edge is
closed with probability \(e^{-w_{ij}}\). Thus Lemonnier, Scaman and
Vayatis~\cite[(4), (14)]{LSV} give, for \(m\ge1\),
\[
 (1-e^{-1})\Pp(S\ge m)\le\E[1-e^{-S/m}]\le y,
 \qquad -\log(1-y)=\lambda y+1/m.
\]
Here sampling a uniform vertex weights each component by its size.
Since \(y^2/2\le\delta y+1/m\), we have
\(\Pp(S\ge m)\lesssim\delta+m^{-1/2}\).
The probability that \emph{some} component has size at least \(m\)
is at most \(n\Pp(S\ge m)/m\), by counting vertices in such components.
Hence the first integer \(M\) for which this probability is at most
\(e^{-1}\) satisfies \(M\lesssim n\delta+n^{2/3}\).

Beyond this scale use Hutchcroft~\cite[Theorem~2.2, (2.7)]{Hutch}
with \(\Lambda=[n]\), edge weights \(w_{ij}\) and \(\beta=1\),
omitting edges of weight zero. Averaging his bound over the starting
vertex gives
\[
 \Pp(S\ge uM)\le e^{1-u/9}\Pp(S\ge M)\qquad(u\ge1).
\]
Summing the two tail bounds up to and beyond \(M\), respectively,
gives \(\E S\lesssim\delta M+\sqrt M\lesssim B_n\), splitting at \(\delta=n^{-1/3}\) in the last inequality.

\subsection{An estimator which remembers just the last step}

A natural estimate of \(x_i x_j\) is a weighted sum of products of
observations along simple paths from \(i\) to \(j\). For \(w_{ij}=b^2/n\)
off the diagonal and fixed \(b>1\), optimizing the scale in Ding,
Hopkins and Steurer~\cite[Definition~1.5 and Lemma~2.1]{DHS} already
gives constant gain at logarithmic degree.

There is a computational difficulty at the transition.
To extend a simple path by one step we
need to know \emph{all} the vertices it has already visited, and here
we would like to take of order \(n^{1/3}\) steps. If we drop this
restriction altogether, we can just take powers of a matrix. But then
we can take any step \(u\to v\) and immediately retrace it. This puts
a square of the same observation in the product. For instance, at a
vertex with \(\sum_v w_{uv}=1\), the two-step returns alone contribute
\(\sum_v w_{uv}\E Y_{uv}^2\ge1\) to the expected diagonal of the
squared matrix of weighted observations.

It will suffice to forbid just these immediate reversals.
Write \(U_{uv}=\sqrt{w_{uv}}Y_{uv}\) for
\(u\ne v\) and \(U_{uu}=0\). For a length cutoff \(L\le D\), put
\begin{equation}\label{C03:estimator}
 F_{ii}=1,\qquad
 F_{ij}=\sum_{k=1}^L V_k(U)_{ij}\qquad(i\ne j),
\end{equation}
where \(V_k\) is the \(k\)-th nonbacktracking power
of~\cite[Section~5.2]{EKband} and~\cite[Definition~5.2(i), (5.3)]{LZ}.
Thus we sum \(\prod_{a=1}^k U_{v_{a-1}v_a}\) over walks from \(v_0=i\)
to \(v_k=j\) with \(v_a\ne v_{a+2}\) whenever defined. Even a single
walk may use the same edge many times, always with the same observation.
Ding, Hopkins and Steurer~\cite[Appendix~A.5, (4)]{DHS} also considered
nonbacktracking walks, at a single length with a coloring probability
multiplying each walk product. Their Theorem~A.5 assumes the correlation
needed for recovery.

For a fixed start \(i\) let \(T_k(u,v)\) be the sum for length-\(k\) walks ending
in the step \(u\to v\), including walks back to \(i\). Iterating the
weighted nonbacktracking matrix~\cite[Definition~2.1, (2.1)]{BBK} gives
\[
 T_1(u,v)={\bf1}_{u=i}U_{uv},\qquad
 T_{k+1}(u,v)=U_{uv}\left(\sum_z T_k(z,u)-T_k(v,u)\right).
\]
Reusing the column sums gives \(O((L+1)n^3)\) operations over
all starts, with \(O(n^2)\) working space.

\paragraph{The amount we would like to gain.}
Write \(A_L=\sum_{k=0}^L\1^\top W^k\1\), the total weight of all
walks, giving each step \(u\to v\) weight \(w_{uv}\).
This is just the upper bound in~\eqref{C03:walkupper} at degree \(L\),
before dividing by \(n^2\). We have
\begin{equation}\label{C03:mass}
 \frac{n S_L}{4C^2}\le A_L\le n S_L.
\end{equation}
For \(\lambda<1/2\) the empty walks suffice for the lower bound.
Otherwise a nonnegative unit Perron vector \(u\) satisfies
\(u_i=(Wu)_i/\lambda\le C/(\lambda\sqrt n)\). Comparing \(\1\) to
\((\lambda\sqrt n/C)u\) on both sides of \(W^k\) gives the result.

We will show that \(\E\langle G,F\rangle_F\) is at least about
\(A_L\), and \(\E\|F\|_F^2\) at most about \(A_L\). The gain before
normalization is twice the first quantity minus the second. Thus we
will be able to use~\eqref{C03:estimator} as it stands.

Multiply \(U_{uv}\) by \(x_u x_v\). This multiplies \(F_{ij}\) by
\(x_i x_j\), as the signs telescope even when vertices repeat. Given
the signs, the new off-diagonal variables are independent above the
diagonal, with laws \(\mathcal N(w_{uv},w_{uv})\). In particular the
risk of this estimator is the same under \emph{any} law of the signs independent of the noise.
Every product of the new variables has nonnegative expectation, by
expansion in the means and centered Gaussian variables. Keeping just
simple paths and the diagonal gives
\begin{equation}\label{C03:first}
 \E\langle G,F\rangle_F\ge A_L-C^2(L+1)^2 S_L .
\end{equation}
Indeed, if a walk of length \(k\) visits \(i\) at two specified
positions a distance \(s\ge2\) apart, cut out the closed walk between
these visits. At fixed \(i\) the removed part has total weight
\[
 (W^s)_{ii}\le\|W e_i\|_2^2\lambda^{s-2}
 \le C^2\lambda^{s-2}/n .
\]
The two remaining pieces join at \(i\) into a walk of length \(k-s\).
Summing over \(i\) and both endpoints gives these walks total weight
\(\1^\top W^{k-s}\1\le n\lambda^{k-s}\). Thus each pair of positions
costs at most \(C^2\lambda^{k-2}\), with adjacent repeats of weight
zero. Sum over at most \((L+1)^2\) pairs and \(2\le k\le L\).

\subsection{Counting pairs of nonbacktracking walks}

Write
\[
 r=\max(1,\lambda),\qquad
 H_L=\sum_{k=0}^L r^k,\qquad J_L=\sum_{k=0}^L r^{-k}.
\]
At the transition both sums are \(L+1\). Above it we will see one
factor of \(J_L\) each time a stretch traversed twice takes away
length that could have been spent on new steps.

\begin{lemma}\label{C03:moments}
Put \(H=H_L\), \(J=J_L\) and \(\eta=HJ^2/n\). If \(\eta\) is at
most a sufficiently small constant depending only on \(C\), then
\begin{equation}\label{C03:second}
 \E\|F\|_F^2\le A_L+O_C(n S_L)
 \begin{cases}
   \eta,&\lambda\ge1,\\
   S_L(L+1)^2/n,&\lambda<1 .
 \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
We can take \(L\ge1\). As in Erd\H{o}s and
Knowles~\cite[Section~6, Figure~6.1]{EKband}, concatenate a walk \(p\)
from \(i\) to \(j\) with the reverse of another such walk \(q\),
where \(i\ne j\). The resulting closed walk is allowed to reverse
immediately only at two marked positions, the start and the point
where we switch walks. We use the sign change above throughout.

\paragraph{Pairing steps before assigning vertices.}
The same observation may occur, say, four times. Even if we use just
its centered part in all four places, there are three contributions
to the fourth moment. We would like to keep track of the three
pairings separately. For this purpose it is particularly useful to
distinguish two occurrences of a vertex until a pairing requires
that they be the same.

Use the real Gaussian expansion of Geng, Liu and
Zou~\cite[proof of Proposition~2.5, (2.5), (2.7)--(2.8)]{GLZ}
on one polygon, with \(A_{uv}=\sigma_{uv}^2=w_{uv}\). The Wick
identity there holds for each labeling before summation, so we can
impose both walk restrictions and distinct marks. This step needs
no normalization of the row sums or rank assumption on \(W\).

In detail, sum over partial matchings of the steps of the polygon,
allowing pairs within either walk. An unmatched step contributes its
mean \(w_{uv}\). A pair contributes covariance \(w_{uv}\) if the steps use
the same undirected edge \(uv\), and zero otherwise. Identify the endpoints
of each pair in one of the two possible orientations. Exactly one
orientation agrees with any given labeling of a matched edge since
loops have zero weight. Keep only the vertex identifications forced
by these choices and discard pairings and orientations admitting no
legal labeling. Each pair now forms one edge, as does each unmatched
step. We call the resulting connected multigraph the \emph{diagram}.
Distinct vertices of the diagram can still receive the same label in
\([n]\). This accounts for arbitrarily high multiplicities of an
observation without any bound on high Gaussian moments.

\paragraph{Suppressing vertices of degree two.}
Write \(h\) for the number of edges of the diagram minus the number
of vertices plus one, its \emph{excess}. When \(h=0\) we have a tree.
A nonbacktracking walk in a tree is simple, so both walks from \(i\)
to \(j\) follow the unique path, and the pairing between them is
forced. Dropping all restrictions on the vertex labels of this
path gives \(\1^\top W^k\1\) for each length \(k\). Thus the trees
together with the diagonal entries of \(F\) cost at most \(A_L\).

For \(h\ge1\), retain the two marks and every vertex of degree other
than two. Each leaf must be marked, since visiting an unmarked leaf
would require an immediate reversal. The edges now split into chains
between retained vertices with unmarked degree-two vertices in their
interiors. A chain can start and end at the same retained vertex.
At each of its interior vertices a walk entering along one edge must
leave along the other. Thus a chain is traversed in full once or twice.
This is the step where forbidding immediate reversals pays off.

With \(b\) retained vertices and \(g\) chains we have
\begin{equation}\label{C03:excess}
 h=g-b+1,\qquad 2g\ge3(b-2)+2,\qquad g\le3h+1.
\end{equation}
Indeed, suppressing each interior vertex removes one edge and one
vertex, and every retained vertex other than the marks has degree at
least three. A chain from a vertex to itself counts twice at that vertex.
For fully paired walks the same inequality appears in the form of the
\(2/3\) rule of Erd\H{o}s and Knowles~\cite[Lemma~7.7 and
Section~9]{EKband}. In our notation their bound on the number of
free labels reads \(b-1\le(2g+1)/3\). Here the degree count allows
chains used only once as well.

For instance, suppose the two walks have the form
\[
 i,a,u,s,v,j \qquad\text{and}\qquad i,a,u,t,v,j
\]
with their first two steps and their last step paired between walks.
The four chains join \(i\) to \(u\), \(u\) to \(v\) twice, and \(v\)
to \(j\). We have \(h=1\), and the two routes from \(u\) to \(v\)
will be summed separately. This sum will include terms where \(s,t\)
receive the same label. Pairing the corresponding steps on those routes as well
would give a different diagram, in this case a tree.
\input{wick.tex}

\paragraph{The weight of a diagram.}
Fix the \(b\) vertex labels for a moment. Dropping restrictions
on interior labels gives one factor \((W^\ell)_{uv}\) for a chain
of length \(\ell\) joining labels \(u,v\), even for a doubled chain.
Compare the two matrix powers in~\cite[(2.10)]{GLZ}, which here
coincide since means and variances agree. Distinct chains have
disjoint interiors, so the sums factor. As in~\eqref{C03:first}
and using the entry bound when \(\ell=1\),
\[
 (W^\ell)_{uv}\le\frac{C^2}{n}z_\ell,\qquad
 z_\ell=
 \begin{cases}
  r^\ell,&\lambda\ge1,\\
  \lambda^{\max(0,\ell-2)},&\lambda<1 ,
 \end{cases}
\]
where \(0^0=1\). In the example, summing over \(a,s,t\)
gives \((W^2)_{iu}((W^2)_{uv})^2 w_{vj}\).
Allowing \(n^b\) choices for the retained labels,
we get the bound
\begin{equation}\label{C03:weight}
 n^{1-h} C^{2g}\prod_{a=1}^g z_{\ell_a}
\end{equation}
for the contribution of a diagram with chain lengths
\(\ell_1,\ldots,\ell_g\).

\paragraph{Counting diagrams.}
Read off the list of chain traversals starting at the first mark,
recording the position of the second mark. Pair the two occurrences
of each twice traversed chain, indicating whether their directions
agree. We claim that this record and the chain lengths in order of
first appearance determine the original oriented pairing of steps.
Indeed, expand each chain to its specified number of steps. A single
occurrence gives unmatched steps throughout. In two occurrences the
steps must be paired in order or in reverse order according to the
indicated direction. Even for a chain returning to its starting point,
the retained vertex specifies where to begin. This recovers the
oriented pairing and hence the diagram, since no other identifications
were made.

For fully paired chains we have the pairing bound
of~\cite[Section~7.6]{EKband} with two orientations per pair.
To allow singly traversed chains, delete the first chain from the
list and its partner if present. To put it back, specify that it occurs once, or give one of
at most \(2g-1\) partner positions and one of two directions. This
gives at most \(4g\) choices. Iterating gives \(4^g g!\) records
before choosing one of at most \(2g\le2^g\) positions for the
second mark, hence at most \(8^g g!\) records in total. On the other hand,
\[
 \#\{(\ell_1,\ldots,\ell_g)\in\N_{>0}^g:
                 \ell_1+\cdots+\ell_g\le 2L\}
       =\binom{2L}{g}\le\frac{(2L)^g}{g!},
\]
by choosing the partial sums. The factorials cancel.

This already explains the answer at \(\lambda=1\). For each
\(h\ge1\), summing~\eqref{C03:weight} over \(g\le3h+1\), records
and lengths gives at most
\[
 n^{1-h}\big(c(L+1)\big)^{3h+1}
\]
for a constant \(c=c(C)\). Compared with \(n(L+1)\), one additional
unit of excess costs a factor of order at most \((L+1)^3/n\).
This allows lengths up to a sufficiently small multiple of \(n^{1/3}\).
The same cubic dependence on length occurs in the count of closed
walks by diagrams in Sodin~\cite[proof of Proposition~2.6,
pp.~21--22]{Sodin}.

\paragraph{Above the transition.}
Put \(N=L+1\) and \(\rho=r^L\), so \(H=\rho J\). For each integer
\(d\ge1\), keeping the terms in \(J\) up to \(\lfloor L/d\rfloor\)
gives
\begin{equation}\label{C03:discount}
 N^d\le d^d \rho J^d.
\end{equation}
In particular \(N^3/n\le27\eta\). For excess \(h\ge2\) use
\(\prod_a z_{\ell_a}\le\rho^2\) and sum as at the transition.
The result is bounded by
\[
 \rho^2\sum_{h\ge2}n^{1-h}(cN)^{3h+1}
   = O_C\left(\frac{\rho^2 N^7}{n}\right)
   = O_C(nH\eta^2).
\]
Here we used smallness of \(\eta\) to sum the geometric series, then
\eqref{C03:discount} with \(d=7\).

At excess one the same estimate would give \(O_C(\rho^2 N^4)\).
We need \(O_C(H^2J^2)=O_C(\rho^2 J^4)\), and \(N/J\) can be large.
The difficulty is that taking the largest possible weight leaves us
too much freedom in choosing the chain lengths.

The diagram now has a unique cycle, possibly made up of two parallel
edges. The subgraph of edges traversed once has even degree at each vertex,
since the full walk is closed. It is therefore empty or consists of
precisely this cycle. In the latter case each of the two
walks uses at most one singly traversed chain. To see this, project
each mark onto the cycle along its attached tree, leaving marks on
the cycle fixed. Only these two projections can be retained vertices
on the cycle, since any other attached tree would have an unmarked
leaf. If the projections agree there is only one chain on the cycle.
If they differ, each walk must use at least one of its two chains.

Fix the lengths of the doubly traversed chains, and let \(d_p,d_q\)
count the steps spent on them by the two walks, with repetitions.
The possible singly traversed chain on \(p\) now costs
\[
 \sum_{\ell=1}^{L-d_p}r^\ell\le \rho J r^{-d_p}.
\]
If there is none we use \(1\le\rho r^{-d_p}\) for feasible lengths.
Do the same for \(q\). Multiplying by the weight
\(r^{(d_p+d_q)/2}\) of the doubled chains leaves a factor
\(r^{-\ell}\) for each such chain. Thus each chain gives at most one
factor \(J\) on summing lengths, with the two factors \(\rho\) kept
outside. As \(g\le4\), the total over lengths and the bounded number
of records is \(O_C(\rho^2 J^4)\), as desired.

\paragraph{Below the transition.}
Again write \(N=L+1\). Here \(H=J=N\), which can greatly exceed \(S_L\). To keep the
leading term accurate, sum the weights on two chains separately.
For \(g\ge2\), each of the first two lengths contributes a sum at
most \(\sum_{\ell=1}^L z_\ell\le2S_L\). Each chain fits in a single
walk. Ignore the weights on the other \(g-2\) chains and count their
lengths by \((2L)^{g-2}/(g-2)!\). This leaves just a factor
\(g(g-1)\) from the factorials, absorbed into a constant to the power
\(h\). At excess \(h\ge1\) we obtain at most
\[
 n^{1-h}c_1^h S_L^2 N^{3h-1}
\]
for some \(c_1=c_1(C)\), by \(g\le3h+1\). Summing gives
\(O_C(S_L^2N^2)\) since \(N^3/n=\eta\) is small. This proves the
lemma, as \(g=h+b-1\ge2\) for \(h\ge1\).
\end{proof}

\subsection{Choosing the length of the walk}

We finish the proof of Theorem~\ref{thm:C03}. Fix a sufficiently small
constant \(a>0\) depending only on \(C\). We want to take the largest
\(K\) such that
\begin{equation}\label{C03:cutoff}
                         H_KJ_K^2\le a n
\end{equation}
and use \(L=\min(D,K)\). For bounded \(n\) with
\(a n<1\), the diagonal suffices after changing constants. Since extending either sum by one
term increases it by a factor at most \(1+C\), we have
\[
 H_KJ_K^2\asymp_C a n,\qquad K+1=O_C(n^{1/3})
\]
by~\eqref{C03:discount}. The latter inequality also holds for \(r=1\).

When \(\lambda\ge1\), using \(J_K\le H_K\) and, for \(\delta>0\),
\(J_K\le r/\delta\), gives
\[
 S_K=H_K\ \gtrsim_C\ \max\{(an)^{1/3},an\delta^2\}.
\]
When \(\lambda<1\) we have \(K+1\asymp (an)^{1/3}\) and
\[
 S_K=\frac{1-\lambda^{K+1}}{1-\lambda}
 \ \gtrsim\ \min\{K+1,(1-\lambda)^{-1}\},
\]
using \(1-e^{-x}\ge(1-e^{-1})\min(x,1)\) for \(x\ge0\).
Thus in both cases \(S_L\gtrsim_C\min(S_D,B_n)\) once \(a\) is fixed.

By~\eqref{C03:first} and Lemma~\ref{C03:moments},
\begin{equation}\label{C03:gain}
 2\E\langle G,F\rangle_F-\E\|F\|_F^2
 \ge A_L-O_C(nS_L)
 \begin{cases}
    H_LJ_L^2/n,&\lambda\ge1,\\
    S_L(L+1)^2/n,&\lambda<1 .
 \end{cases}
\end{equation}
Indeed \((L+1)^2\le H_LJ_L\) by Cauchy--Schwarz.
In either case the factor following \(O_C(nS_L)\) is at most \(a\).
Using~\eqref{C03:mass} and taking \(a\) sufficiently small gives the
lower bound in~\eqref{C03:rate}.

Suppose now that \(S_D=o(B_n)\). For \(\lambda\ge1\) we must have
\(D\le K\) eventually. Then \(H_D=S_D\) and \(H_DJ_D^2/n=o(1)\).
Indeed, use \(J_D\le H_D\) when \(\delta\le n^{-1/3}\), and
\(J_D\le r/\delta\) otherwise. For \(\lambda<1\) we have
\(S_L(L+1)^2/n=o(1)\) since \(S_D=o(n^{1/3})\). If \(L<D\), then
\(L=K\) and \(\lambda^{L+1}\le S_D/(L+1)=o(1)\), whence
\[
 A_D-A_L\le n\lambda^{L+1}S_D=o(A_D).
\]
This holds also for \(D=\infty\). In every case~\eqref{C03:gain}
is at least \((1-o(1))A_D\), proving~\eqref{C03:equiv} in view of
\eqref{C03:walkupper}.

Finally we can make the cutoff choice without knowing \(\lambda\)
exactly. Use the smallest multiple \(\widehat r\) of \(1/n\) at least
\(\max\{1,(\tr W^{2n})^{1/(2n)}\}\), found by integer power comparisons.
Since \(\lambda^{2n}\le\tr W^{2n}\le n\lambda^{2n}\), we have
\[
 r\le\widehat r\le r\big(1+O(\log n/n)\big).
\]
Computing the matrix power by repeated squaring and finding the
multiple by binary search costs \(O_C(n^3\log n)\) operations and
comparisons. Apply~\eqref{C03:cutoff} with \(\widehat r\) in place of
\(r\). By~\eqref{C03:discount} the resulting \(K\) is still
\(O_C(n^{1/3})\). Up to this length, all powers used in either sum
change by a factor \(1+o(1)\), uniformly. Hence the actual
\(H_KJ_K^2\) is still comparable to \(an\) and at most \(2an\)
for large \(n\). Take \(a\) sufficiently small to allow this slack
and use the diagonal for any remaining bounded sizes. The recursion for~\eqref{C03:estimator}
now gives the asserted running time.

%% file: degree-curve.tex
\begin{figure}[tbp]
\centering
\definecolor{dgblue}{HTML}{174F80}
\definecolor{dgteal}{HTML}{00665E}
\definecolor{dgochre}{HTML}{A4430C}
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,
  every node/.style={inner sep=0pt,outer sep=0pt},
  ax/.style={draw=black!68,line width=.45pt},
  guide/.style={draw=black!17,line width=.35pt},
  belowedge/.style={draw=dgteal,line width=1.1pt,dash pattern=on 4pt off 2pt},
  atedge/.style={draw=dgblue,line width=1.35pt},
  aboveedge/.style={draw=dgochre,line width=1.15pt,dash pattern=on 7pt off 1.7pt on 1pt off 1.7pt},
  tick/.style={font=\footnotesize},
  lab/.style={anchor=west,font=\small},
  line join=round]
\begin{scope}
\node[anchor=west] at (0,122) {$n g_D$};
\node[anchor=east,font=\footnotesize] at (140,122) {Fixed $\lambda$};
\foreach \v in {1,2,3,4}{
  \draw[guide] (0,{26*\v}) -- (140,{26*\v});
  \node[tick,anchor=east] at (-5,{26*\v}) {$10^{\v}$};
}
\node[tick,anchor=east] at (-5,0) {$1$};
\foreach \v in {0,50,100,150,200}{
  \draw[ax] ({.7*\v},0) -- ++(0,-2.8);
  \node[tick,anchor=north] at ({.7*\v},-6) {$\v$};
}
\draw[ax] (0,109) -- (0,0) -- (140,0);
\node at (70,-27) {$D+1$};
\draw[ax,densely dotted] (70,0) -- (70,52);
\draw[belowedge] plot coordinates {
  (0.7000,0.0000) (1.4000,7.2476) (2.1000,11.2572) (2.8000,13.9472)
  (3.5000,15.9189) (4.2000,17.4399) (4.9000,18.6530) (5.6000,19.6435)
  (6.3000,20.4662) (7.0000,21.1587) (7.7000,21.7475) (8.4000,22.2525)
  (9.1000,22.6884) (9.8000,23.0668) (10.5000,23.3969) (11.2000,23.6859)
  (11.9000,23.9399) (12.6000,24.1636) (13.3000,24.3613) (14.0000,24.5363)
  (15.4000,24.8294) (16.8000,25.0613) (17.5000,25.1588) (18.9000,25.3235)
  (20.3000,25.4552) (22.4000,25.6055) (24.5000,25.7138) (27.3000,25.8130)
  (30.8000,25.8900) (34.3000,25.9352) (41.3000,25.9774) (52.5000,25.9958)
  (140.0000,26.0000)
};
\draw[aboveedge] plot coordinates {
  (0.7000,0.0000) (1.4000,8.3777) (2.1000,13.5155) (2.8000,17.3319)
  (3.5000,20.4280) (4.2000,23.0716) (4.9000,25.4056) (5.6000,27.5150)
  (6.3000,29.4550) (7.0000,31.2629) (7.7000,32.9655) (8.4000,34.5825)
  (9.1000,36.1288) (9.8000,37.6160) (10.5000,39.0533) (11.2000,40.4481)
  (11.9000,41.8063) (12.6000,43.1329) (13.3000,44.4320) (14.0000,45.7071)
  (14.7000,46.9611) (15.4000,48.1966) (16.8000,50.6202) (17.5000,51.8118)
  (18.9000,54.1617) (21.0000,57.6199) (23.1000,61.0180) (25.2000,64.3722)
  (27.3000,67.6944) (30.1000,72.0880) (32.9000,76.4531) (36.4000,81.8831)
  (39.9000,87.2945) (50.4000,103.4753) (51.1000,104.1124) (140.0000,104.1124)
};
\draw[atedge] plot coordinates {
  (0.7000,0.0000) (1.4000,7.8268) (2.1000,12.4052) (2.8000,15.6536)
  (3.5000,18.1732) (4.2000,20.2319) (4.9000,21.9725) (5.6000,23.4803)
  (6.3000,24.8103) (7.0000,26.0000) (7.7000,27.0762) (8.4000,28.0587)
  (9.1000,28.9625) (9.8000,29.7993) (10.5000,30.5784) (11.2000,31.3071)
  (11.9000,31.9917) (12.6000,32.6371) (13.3000,33.2476) (14.0000,33.8268)
  (14.7000,34.3777) (15.4000,34.9030) (16.1000,35.4049) (16.8000,35.8855)
  (17.5000,36.3464) (18.9000,37.2155) (20.3000,38.0223) (21.0000,38.4052)
  (22.4000,39.1339) (23.8000,39.8185) (24.5000,40.1458) (25.9000,40.7732)
  (28.0000,41.6536) (30.1000,42.4702) (32.2000,43.2317) (34.3000,43.9451)
  (36.4000,44.6161) (38.5000,45.2494) (40.6000,45.8491) (42.7000,46.4186)
  (44.8000,46.9607) (47.6000,47.6452) (49.7000,48.1327) (52.5000,48.7516)
  (55.3000,49.3383) (58.1000,49.8960) (60.9000,50.4275) (63.7000,50.9351)
  (66.5000,51.4208) (70.0000,52.0000) (140.0000,52.0000)
};
\fill[dgblue] (70,52) circle[radius=2pt];
\node[lab,text=dgochre] at (146,104) {$\lambda=1.1$};
\node[lab,text=dgblue] at (146,52) {$\lambda=1$};
\node[lab,text=dgteal] at (146,26) {$\lambda=0.9$};
\end{scope}
\begin{scope}[xshift=221pt]
\node[anchor=west] at (0,122) {$n^{2/3}g_D$};
\node[anchor=east,font=\footnotesize] at (140,122) {$\lambda=1+a n^{-1/3}$};
\foreach \y/\v in {26/0.5,52/1,78/1.5,104/2}{
  \draw[guide] (0,\y) -- (140,\y);
  \node[tick,anchor=east] at (-5,\y) {$\v$};
}
\node[tick,anchor=east] at (-5,0) {$0$};
\foreach \v in {0,1,2,3}{
  \draw[ax] ({140*\v/3},0) -- ++(0,-2.8);
  \node[tick,anchor=north] at ({140*\v/3},-6) {$\v$};
}
\draw[ax] (0,109) -- (0,0) -- (140,0);
\node at (70,-27) {$(D+1)/n^{1/3}$};
\draw[ax,densely dotted] ({140/3},0) -- ({140/3},52);
\draw[belowedge] plot coordinates {
  (0.4667,0.5200) (1.4000,1.5290) (2.3333,2.4981) (3.2667,3.4287)
  (4.6667,4.7561) (5.6000,5.5974) (6.5333,6.4053) (7.4667,7.1813)
  (8.8667,8.2880) (9.8000,8.9893) (11.2000,9.9897) (12.1333,10.6237)
  (13.5333,11.5280) (14.4667,12.1011) (15.8667,12.9184) (16.8000,13.4365)
  (18.2000,14.1753) (19.1333,14.6436) (20.5333,15.3114) (21.9333,15.9400)
  (23.3333,16.5316) (24.7333,17.0884) (26.1333,17.6125) (27.5333,18.1057)
  (28.9333,18.5700) (30.3333,19.0069) (31.7333,19.4182) (33.1333,19.8052)
  (35.0000,20.2861) (36.4000,20.6222) (38.2667,21.0397) (40.1333,21.4247)
  (42.0000,21.7799) (43.4000,22.0281) (45.2667,22.3364) (47.1333,22.6209)
  (49.0000,22.8832) (50.8667,23.1251) (52.7333,23.3483) (54.6000,23.5542)
  (56.9333,23.7892) (61.1333,24.1567) (65.8000,24.4939) (70.4667,24.7694)
  (75.6000,25.0146) (81.2000,25.2268) (87.2667,25.4054) (93.8000,25.5519)
  (100.8000,25.6690) (108.7333,25.7652) (117.6000,25.8401) (127.8667,25.8975)
  (140.0000,25.9394)
};
\draw[aboveedge] plot coordinates {
  (0.4667,0.5200) (1.4000,1.5757) (2.3333,2.6525) (3.2667,3.7510)
  (4.2000,4.8716) (5.1333,6.0148) (6.0667,7.1809) (7.0000,8.3704)
  (7.9333,9.5838) (8.8667,10.8217) (9.8000,12.0844) (10.7333,13.3725)
  (11.6667,14.6865) (12.6000,16.0269) (13.5333,17.3942) (14.9333,19.4969)
  (15.8667,20.9340) (16.8000,22.4000) (18.2000,24.6544) (19.1333,26.1951)
  (20.0667,27.7668) (21.4667,30.1839) (22.4000,31.8358) (23.3333,33.5209)
  (24.7333,36.1122) (25.6667,37.8833) (26.6000,39.6899) (27.5333,41.5329)
  (28.0000,42.4682) (28.9333,44.3670) (29.8667,46.3040) (30.8000,48.2799)
  (31.2667,49.2827) (32.2000,51.3185) (32.6667,52.3517) (33.6000,54.4492)
  (34.0667,55.5137) (35.0000,57.6747) (35.4667,58.7714) (36.4000,60.9979)
  (36.8667,62.1279) (37.8000,64.4219) (38.2667,65.5861) (39.2000,67.9496)
  (39.6667,69.1491) (40.6000,71.5842) (41.0667,72.8200) (42.0000,75.3289)
  (42.4667,76.6022) (43.4000,79.1871) (43.8667,80.4990) (44.8000,83.1622)
  (45.7333,85.8790) (46.6667,88.6503) (47.6000,91.4774) (48.0667,92.9122)
  (49.0000,95.8249) (49.9333,98.7962) (50.8667,101.8272) (51.3333,103.3655)
  (51.8000,104.0000) (140.0000,104.0000)
};
\draw[atedge] plot coordinates {
  (0.4667,0.5200) (46.6667,52.0000) (140.0000,52.0000)
};
\fill[dgblue] ({140/3},52) circle[radius=2pt];
\node[lab,text=dgochre] at (146,104) {$a=1$};
\node[lab,text=dgblue] at (146,52) {$a=0$};
\node[lab,text=dgteal] at (146,26) {$a=-2$};
\end{scope}
\end{tikzpicture}
\caption{\textbf{Recovery as a function of degree.} We plot
$g_D=n^{-1}\min\{S_D,B_n\}$ for $n=10^6$.
Theorem~\ref{thm:C03} bounds $R_D$ above and below by constant
multiples of $g_D$. The left panel uses a logarithmic vertical scale.
The right panel enlarges the range of signal strengths within order
$n^{-1/3}$ of the transition. The two dots mark the same point.
At $\lambda=1$ the sum $S_D=D+1$ first reaches $B_n$ at $D=99$.}
\label{fig:degree-curve}
\end{figure}

%% file: wick.tex
\begin{figure}[htbp]
\centering
\begingroup
\definecolor{wickblue}{HTML}{1C486B}
\definecolor{wickgray}{HTML}{455C6B}
\begin{tikzpicture}[
    x=1cm,y=1cm,font=\small,
    wcpaired/.style={draw=wickblue,line width=1.55pt},
    wcsingle/.style={draw=black,line width=.65pt},
    wclink/.style={draw=wickgray,densely dashed,line width=.6pt},
    wcmark/.style={rectangle,inner sep=0pt,minimum size=5.7pt,fill=wickblue},
    wccorner/.style={circle,inner sep=0pt,minimum size=4.4pt,fill=black},
    wchollow/.style={circle,inner sep=0pt,minimum size=5pt,draw=black,fill=white,line width=.65pt},
    wchead/.style={font=\small\bfseries,text=wickblue},
    wckey/.style={font=\footnotesize,text=wickgray}]
  \node[wchead] at (3.1,1.77) {One Wick pairing};
  \node[wchead] at (11.4,1.77) {The graph it forces};
  \coordinate (wi) at (0,0);
  \coordinate (wj) at (6.2,0);
  \foreach \row/\sgn in {P/1,Q/-1}{
    \foreach \letter/\x in {a/1.25,u/2.48,m/3.72,v/4.95}{
      \coordinate (\row\letter) at (\x,{.83*\sgn});
    }
    \draw[wcpaired] (wi)--(\row a)--(\row u);
    \draw[wcsingle] (\row u)--(\row m)--(\row v);
    \draw[wcpaired] (\row v)--(wj);
    \foreach \letter in {a,u,m,v}{
      \node[wccorner] at (\row\letter) {};
    }
  }
  \node[wcmark,label=left:{$i$}] at (wi) {};
  \node[wcmark,label=right:{$j$}] at (wj) {};
  \foreach \x/\y in {.625/.415,1.865/.83,5.575/.415}{
    \draw[wclink] (\x,-\y)--(\x,\y);
  }
  \node at (3.10,1.18) {$p\ \longrightarrow$};
  \node at (3.10,-1.18) {$\longleftarrow\ q\text{ reversed}$};
  \node at (7.25,0) {\large$\Longrightarrow$};
  \begin{scope}[xshift=8.30cm]
    \draw[wcpaired] (0,0)--(2.48,0);
    \draw[wcsingle] (2.48,0)--(3.72,.83)--(4.95,0)--(3.72,-.83)--cycle;
    \draw[wcpaired] (4.95,0)--(6.2,0);
    \node[wcmark,label=left:{$i$}] at (0,0) {};
    \node[wcmark,label=right:{$j$}] at (6.2,0) {};
    \node[wchollow,label=above:{$a$}] at (1.25,0) {};
    \node[wccorner,label=below:{$u$}] at (2.48,0) {};
    \node[wchollow,label=above:{$s$}] at (3.72,.83) {};
    \node[wchollow,label=below:{$t$}] at (3.72,-.83) {};
    \node[wccorner,label=below:{$v$}] at (4.95,0) {};
  \end{scope}
  \draw[wcpaired] (.35,-1.92)--(1.05,-1.92);
  \node[wckey,anchor=west] at (1.17,-1.92) {Paired occurrences};
  \draw[wcsingle] (5.14,-1.92)--(5.84,-1.92);
  \node[wckey,anchor=west] at (5.96,-1.92) {Single occurrences};
  \node[wchollow] at (10.41,-1.92) {};
  \node[wckey,anchor=west] at (10.62,-1.92) {Vertex to suppress};
\end{tikzpicture}
\endgroup
\caption{The dashed lines pair steps traversed in opposite directions.
Each pair gives one edge on the right, with one factor of its weight.
Suppressing $a,s,t$ leaves four chains of lengths $2,2,2,1$ and one
cycle. The pairing imposes no equality between $s$ and $t$. Even if
we later assign them the same label, we still count this diagram with
two separate routes from $u$ to $v$.}
\label{fig:wick-chains}
\end{figure}

%% file: C17.tex
\subsection{Several columns of signs and other scalar priors}\label{sec:C17}

Let us now use \(r\) for the rank parameter, keeping the definitions
of \(H_L,J_L\) in terms of \(\max(1,\lambda)\). For an \(n\times r\)
matrix \(X\) we estimate \(G=XX^\top\) from just one observation
per pair,
\[
 Y_{ij}=\sqrt{w_{ij}}\sum_{a=1}^r X_{ia}X_{ja}+Z_{ij}
 \qquad(i<j),
\]
with \(W,Z\) as in Theorem~\ref{thm:C03}.
How well does our nonbacktracking estimator do when all the
columns contribute to each observation?

\begin{corollary}\label{thm:C17}
\leavevmode
\begin{enumerate}
\item For fixed \(r\ge2\) and independent uniform signs \(X_{ia}\),
uniformly over the profiles and degrees of Theorem~\ref{thm:C03},
including \(D=\infty\),
\[
 R_D\asymp_{C,r}\frac1n\min\{S_D,B_n\},\qquad
 R_D=(1+o(1))\frac{r^2}{n^2}A_D\quad\text{if } S_D=o(B_n).
\]
Both conclusions are attained by \(rF\) from~\eqref{C03:estimator}
with the constant in~\eqref{C03:cutoff} sufficiently small depending
on \(C,r\), in \(O_{C,r}(n^{10/3})\) real arithmetic operations and
comparisons.
\item For \(r=1\) let the \(x_i\) be i.i.d., centered, of variance
one and bounded by \(B\) in absolute value. If
\(\lambda\ge1+\epsilon\) for fixed \(\epsilon>0\), the same algorithm
with cutoff constant depending on \(C,B\) achieves weak recovery in
degree \(O_{C,B,\epsilon}(\log n)\) and
\(O_{C,B,\epsilon}(n^3\log n)\) operations and comparisons.
\end{enumerate}
\end{corollary}

In the first part the known diagonal contributes \(r^2/n\), and the
normalized error of the zero estimator is \(r+(r^2-r)/n\).
In both parts we ignore any diagonal observations and set
\(w_{ii}=0\) when computing \(\lambda\). Under the entry bound this
changes the norm by at most \(C/n\).

\begin{proof}
Write \(G=\sum_a G^a\) for the sum of the column outer products.
For signs, the other columns add a noise vector independent of
\(G^a\) and its single-column observations. Thus Schramm and
Wein~\cite[Claim~A.2]{SchW}, applied entrywise, bound the squared
projection norm of \(G^a\) in~\eqref{C03:projection} by \(n^2\)
times the scalar sign gain. For \(D=\infty\) the same bound follows
by conditional Jensen. By linearity of projection and the triangle
inequality, \(R_D\) is at most \(r^2\) times the scalar sign gain.

For the lower bound, close each walk in \(F_{ij}\) by the target
entry \(G_{ij}\). Conditional on \(X\), expand in Gaussian pairs and
means as in Lemma~\ref{C03:moments}. Each pair on \(uv\) contributes
\(w_{uv}\), and each unpaired step contributes \(w_{uv}G_{uv}\).
For signs, color each unpaired step and the target by a column.
Averaging over \(X\), a coloring contributes its full weight if each
color occurs an even number of times at each vertex, and zero
otherwise. For the scalar prior only even moments appear, since
removing pairs from a closed walk leaves even degrees.
All contributions are thus nonnegative.

On a simple path the colors of the two edges at each internal
vertex must agree, forcing a single color throughout, including
the target. There are \(r\) choices. For the scalar prior each
vertex contributes just its second moment, one. Thus a simple path
\(p\) contributes \(r\prod_{e\in p}w_e\) in either case. For the
homogeneous calculation see Sohn and Wein~\cite[Section~7.3,
display after (34)]{SW}. Including the diagonal and using the
simple path weight estimate in the proof of
\eqref{C03:first} gives
\[
 \E\langle G,F\rangle_F\ge r\big(A_L-C^2(L+1)^2S_L\big).
\]

We claim that~\eqref{C03:second} still holds with new constants.
Tree diagrams have no unmatched steps and together with the diagonal
cost at most \(A_L\). In a diagram of excess \(h\ge1\) with \(g\)
chains, distinct vertices can receive the same label. A color can
then change in the middle of a chain.

Partition the vertices according to equality of labels. If this reduces
the vertex count by \(q\), the resulting connected multigraph, keeping
all edges, has excess \(h+q\). Take a spanning tree. For signs there
are at most \(r^{h+q}\) ways to color the unmatched edges outside the
tree. These choices determine all remaining colors if a valid coloring
exists. Indeed, successively remove leaves of the tree. At each leaf
all incidences except the remaining tree edge have been settled.
That edge is paired and uncolored or must supply the unique
color with odd count.

For the scalar prior, the unmatched edges have even degrees \(d_v\)
by the same parity argument. If there are \(e\) such edges incident
to \(s\) distinct vertices then
\[
 \prod_{v:d_v>0}\E x_v^{d_v}
 \le B^{\sum_{v:d_v>0}(d_v-2)}
 =B^{2(e-s)}\le B^{2(h+q)},
\]
since at most \(s\) of these edges belong to the spanning tree.

For given \(q\) there are at most \((2L)^{2q}/q!\) partitions.
In a fixed order on the at most \(2L\) vertices, choose the \(q\) vertices that are
not first in their class and specify the first member for each.
Retain also every vertex of a nonsingleton class, cutting the chains
there. Before imposing the equalities we now have \(g'\le g+2q\)
chains and \(g'+1-h\) retained vertices. Their labels admit at most
\(n^{g'+1-h-q}\) choices. Having bounded the color or moment factor
on the original labelings, we can sum the remaining interior labels
freely in bounding the weights.

Put \(\beta=\max(\lambda,1/2)\) and take \(b=r\) for signs,
\(b=B^2\) for the scalar prior. As in~\eqref{C03:weight},
\((W^\ell)_{uv}\le 4C^2\beta^\ell/n\) for \(\ell\ge1\).
Cutting chains preserves their total length \(m\). Thus summing over
partitions and labels, including the factor \(b^{h+q}\), costs at most
\[
 n^{1-h}(4C^2)^g\beta^m b^h
 \sum_{q\ge0}\frac1{q!}
 \left(\frac{(2L)^2(4C^2)^2b}{n}\right)^q .
\]
The series is bounded for \(L=O_{C,b}(n^{1/3})\). This gives the
same sums over records and lengths as in Lemma~\ref{C03:moments}
up to constants to the power \(h\), since \(g\le3h+1\).
Indeed for \(\lambda\ge1\) the length weight is unchanged, and for
\(\lambda<1\) we still have \(\sum_{\ell=1}^L\beta^\ell\le S_L\)
for each of the two lengths summed separately. Decreasing the
constant allowed for \(H_LJ_L^2/n\) proves the claim.

Consequently the gain of \(rF\) before normalization is bounded
below by \(r^2\) times the right side of~\eqref{C03:gain}, with
the new constants. The same choice of length and recursion as in
Theorem~\ref{thm:C03} finish the proof. In the second part take
\(L=K\). Since \(J_K\le (1+\epsilon)/\epsilon\), the cutoff gives
\(S_K=H_K\asymp_{C,B,\epsilon} n\). Also \(H_K\ge(1+\epsilon)^K\),
so \(K=O_{C,B,\epsilon}(\log n)\).
\end{proof}

%% file: C09.tex
\paragraph{Which moments determine the optimal risk?}
Return to a single column of signs. Comparing the risks of all
degree-\(D\) estimators term by term could involve \(4D\) signs.
For \(D\ge2\) we need fewer for the optimum.

\begin{lemma}\label{C03:transfer}
Fix finite \(D\). Suppose \(\E\prod_{a\in A}x_a=0\) for every nonempty
even set \(A\subseteq[n]\) of size at most \(2D+2\). Then \(R_D\)
is identical to its value for independent uniform signs at the same
profile.
\end{lemma}
\begin{proof}
Fix \(i\ne j\). For independent uniform signs the averaging
in Semerjian~\cite[Appendix~B.4, (B21)]{Sem24} allows us to keep
only monomials whose edge multigraph has odd-degree vertices
precisely \(i,j\).
Indeed simultaneous sign changes of rows and columns preserve
the experiment for every fixed \(W\).

The dependent prior need not have this symmetry. Condition on \(x\)
and write \(Y_{uv}=x_u x_v(\sqrt{w_{uv}}+\widetilde Z_{uv})\),
where the new noises are again independent standard normals.
A monomial with odd-degree set \(A\) thus carries the sign
\(\prod_{a\in A}x_a\). Every retained monomial carries \(x_ix_j\),
so every linear combination of them has the same risk under either prior.
In a product of a discarded monomial with the target or a retained
monomial the sign is indexed by the symmetric difference
\(A\mathbin{\triangle}\{i,j\}\). This is a nonempty even set of
size at most \(2D+2\), so the product has mean zero. Thus the
discarded terms can only increase the risk. The diagonal is known.
\end{proof}

%% file: C01.tex
\section{A lower bound without symmetry}\label{sec:C01}

For independent rows in the rank-one case, the proof of the polynomial lower
bound in~\cite[Section~5.2.1]{DK} uses symmetry to group occurrences
of each vertex into pairs. Centering alone leaves open the possibility
that a vertex occurs three times. At fixed degree these terms cost
us a free vertex label and are negligible. To use this observation
at growing degree we will first need to control the tail of a series
without expanding its terms. We will need the covariance in this comparison again when we
turn to recovery in Section~\ref{sec:C11}.

Partition the vertices into $m$ sets $C_1,\ldots,C_m$, each of size at most $s$. We assume the collections $(x_i)_{i\in C_k}$ are independent across $k$, allowing arbitrary dependence within each collection. Both $s$ and the dimension $r$ of a row are fixed. Assume for some fixed $a>0$ and $K<\infty$ that
\begin{equation}\label{C01:row}
 \E x_i=0,\qquad \E\exp(a\|x_i\|^2)\le K.
\end{equation}
In particular the rows need not be identically distributed. Take an independent copy $X'$ of the entire matrix $X$ and form
\[
 u_i=x_i\otimes x'_i\in\R^{r^2},\qquad
 v_k=(u_i)_{i\in C_k},\qquad v=(v_1,\ldots,v_m).
\]
Here $x\otimes y$ lists the products of an entry of $x$ and an entry of $y$. Its useful property is
$\langle u_i,u_j\rangle=G_{ij}G'_{ij}$, where $G'=X'(X')^\top$. Order all matrices acting on $v$ according to the same partition. Define $A$ and $\Sigma$ by their vertex blocks
\begin{equation}\label{C01:matrices}
 A_{ij}=(1+\mathbf{1}_{i=j})w_{ij}I_{r^2},\qquad
 \Sigma_{ij}=\E[x_i x_j^\top]\otimes \E[x_i x_j^\top].
\end{equation}
Thus $\Sigma=\Cov(v)$ is block diagonal across the sets $C_k$. The factor of two on the diagonal of $A$ ensures that
\begin{equation}\label{C01:overlap}
 H=\tfrac12 v^\top A v=\sum_{i\le j}w_{ij}G_{ij}G'_{ij}.
\end{equation}
Indeed the off-diagonal entries of a symmetric matrix are observed only once. Write $M=\Sigma^{1/2}A\Sigma^{1/2}$.

For clarity, let the degree-$D$ squared advantage be
\[
 \mathcal A_D=\sup_{\deg f\le D,\ \E_Q f^2>0}
       \frac{(\E_P f)^2}{\E_Q f^2}
       =1+\chi^2_{\le D}(P\mid Q).
\]
This definition makes sense even if the likelihood ratio has infinite second moment. Including the constants in this variational formula accounts for the $1$.

\begin{theorem}[Grouped comparison]\label{thm:C01}
Suppose \eqref{C01:row} holds with the independence across sets described above, and $0\le w_{ij}\le L/n$. Fix $\gamma>0$.
\begin{enumerate}
\item If $\|M\|_{\op}\le 1-\gamma$, there is a constant $c>0$ depending only on $a,K,r,s,L,\gamma$ such that $\mathcal A_D=O(1)$ for $D\le cn$. In particular polynomials of these degrees cannot strongly separate. Whenever also $D\to\infty$,
\begin{equation}\label{C01:det}
 \mathcal A_D=\det(I-M)^{-1/2}+o(1).
\end{equation}
\item Suppose there is a positive semidefinite block diagonal matrix $T=\diag(T_1,\ldots,T_m)$ of uniformly bounded operator norm such that
\begin{equation}\label{C01:proxy}
 \E e^{h^\top v_k}\le e^{h^\top T_k h/2}
 \quad\text{for every }k\text{ and every }h\in\R^{r^2|C_k|}.
\end{equation}
If $\|T^{1/2}AT^{1/2}\|_{\op}\le 1-\gamma$, then
\[
 1+\chi^2(P\mid Q)=\det(I-M)^{-1/2}+o(1)=O(1).
\]
In particular strong detection is impossible.
\end{enumerate}
\end{theorem}

There is a difference between the two moment assumptions. For
independent standard normal $x,x'$ the expectation of $e^{hxx'}$
is infinite for $|h|\ge1$. Thus even in this case we cannot appeal
to~\eqref{C01:proxy}. What we always have from~\eqref{C01:row} is
$\E e^{a\|v_k\|/s}\le K$, by H\"older's inequality and
\[
 \|v_k\|\le \tfrac12\sum_{i\in C_k}(\|x_i\|^2+\|x'_i\|^2).
\]

\paragraph{Comparison with Theorem~1.11 of~\cite{DK}.}
For independent rows with $\|\E x_i x_i^\top\|_{\op}\le1$ we have
$\|\Sigma\|_{\op}\le1$ and $\|M\|_{\op}\le\lambda+L/n$, where
$\lambda=t\lambda_{\max}(\Phi)/n$ for $t=\beta^2$.
Thus a fixed margin below the threshold there suffices. The degree
$cn$ is already implicit in~\cite[Section~5.2, p.~39]{DK} for their
symmetric scalar prior. Under their Assumption~A and bounded reciprocal
variances the extra factor in the base of their series is
$\exp(O(D/n))$, so the base stays uniformly below one for small
enough $c$.

The subgaussian assumption on $xx'$ there implies~\eqref{C01:row}
for their fixed prior, since
$\Pp(|x|>z)\Pp(|x'|\ge b)\le\Pp(|xx'|>bz)$ for any $b>0$.
Take $b$ with $\Pp(|x'|\ge b)>0$ unless $x$ is identically zero.
For the statistical assertion their even moment assumption and symmetry
imply~\eqref{C01:proxy} with $T=I$ by~\cite[Proposition~3.14(2)]{DK}.
When $\E x^2=1$, this proxy still imposes a restriction. Comparing
the cubic terms at zero for both signs of $h$ forces
$\E[(xx')^3]=(\E x^3)^2=0$. We give an asymmetric example below.
These bounds on the advantage alone imply neither a recovery lower
bound nor hardness for general polynomial-time algorithms.

\paragraph{The Gaussian observation identities.}
Write $\mu=(\sqrt{w_{ij}}G_{ij})_{i\le j}$,
$e_D(z)=\sum_{d=0}^D z^d/d!$, and
$\psi_\alpha(Y)=\prod_{i\le j}(\mathrm{He}_{\alpha_{ij}}(Y_{ij})/\sqrt{\alpha_{ij}!})$
for the normalized products of probabilists' Hermite polynomials.
We use the Gaussian identities of Kunisky, Wein and
Bandeira~\cite[Propositions~2.5 and~2.8 and Theorem~2.6]{KWB}
in the normalization of~\cite[Proposition~3.26 and Lemma~3.28]{DK}.
In particular $\E_P\psi_\alpha=\E\mu^\alpha/\sqrt{\alpha!}$, where
$\alpha!$ is the product of the coordinate factorials. We will also
use the mixed version of their multinomial identity, with independent
means $\mu,\mu'$ drawn under possibly different priors and corresponding
observation laws $P,P'$,
\begin{equation}\label{C01:exact}
 \sum_{|\alpha|=d}(\E_P\psi_\alpha)(\E_{P'}\psi_\alpha)
 =\frac{\E\langle\mu,\mu'\rangle^d}{d!}.
\end{equation}
For two copies of the same prior we have
\[
 \mathcal A_D=\E e_D(H),\qquad 1+\chi^2(P\mid Q)=\E e^H.
\]
The first formula uses only finite moments, by conditioning on the
mean in the coefficient identity. The second allows infinity by
Tonelli's theorem. Boundedness gives the two impossibility statements
by~\cite[Proposition~3.24]{DK}. Also $\mathcal A_D$ is unchanged
under matching joint moments of the rows through degree $2D$ since
$\mu$ is quadratic in the rows.

\begin{proof}[Proof of Theorem~\ref{thm:C01}]
In this proof we index blocks by the sets $C_k$. Thus a block of $A$
has norm at most $2sL/n$. Let $v^{\rm g}\sim N(0,\Sigma)$ and set
$H^{\rm g}=(v^{\rm g})^\top A v^{\rm g}/2$.

\paragraph{Fixed moments.}
For every fixed $d$,
\begin{equation}\label{C01:fixed}
 \E H^d-\E(H^{\rm g})^d=O_d(n^{-1}).
\end{equation}
In the expansion of either moment, a block occurring once gives
zero by independence and centering. If every block occurs twice,
the two expectations agree by matching covariances. Otherwise a
nonzero term has at most $d-1$ distinct block indices in $2d$
positions. There are $O_d(n^{d-1})$ choices, each contributing
$O_d(n^{-d})$ by the block and moment bounds. This argument applies
unchanged to two different priors with the same partition and row
bounds, using the covariance of their actual products.

The same count with at most $d$ indices bounds all fixed even moments
without a spectral assumption. Under the gap in part~1, we also have
for $\omega>1$ sufficiently close to one
\[
 \E e^{\pm\omega H^{\rm g}}=\det(I\mp\omega M)^{-1/2}=O(1).
\]
Indeed $|\tr M|+\|M\|_F=O(1)$ from the block bounds, and
$-\log(1-z)=z+O_\gamma(z^2)$ for the eigenvalues of $\pm\omega M$.

\paragraph{Controlling high degrees.}
We claim, for some $\omega>1$ and $c>0$, that
\begin{equation}\label{C01:local}
 \sup_{D\le cn}\E e_D(\omega|H|)=O(1).
\end{equation}
For homogeneous noise, Bandeira et al.~\cite[Lemmas~54 and~55]{BBKMW}
use a local subgaussian bound for a single sum of overlap matrices.
Here we will integrate out one block at a time. The coefficient of
the next block changes at each step. We have to know in advance
which coefficients must be small for the local bound to apply.

Put $S=\Sigma+\eta I$ and $U=S^{-1/2}v$. For $\omega>1$ close
enough to one and then $\eta>0$ small enough,
$B_0=\pm\omega S^{1/2}AS^{1/2}$ has norm at most $1-\gamma/2$
for either sign. Indeed $\|A\|_{\op}+\|\Sigma\|_{\op}=O(1)$ and
$\|S^{1/2}-\Sigma^{1/2}\|_{\op}\le\sqrt\eta$.
This leaves room in the covariance bound. Even for singular $\Sigma$
we have $\Cov(U_k)\preceq(1-\alpha)I$ for a fixed $\alpha>0$,
since its eigenvalues are $z/(z+\eta)$ for bounded $z\ge0$.
Also $\sup_k\E e^{b\|U_k\|}=O(1)$ for some $b>0$.

Fix a sign. Choose $C$ so that each block of $B_0$ has norm
at most $C/n$, and increase the diagonal blocks to $(C/n)I$,
obtaining $B$. This changes the matrix by $O(1/n)$ in operator norm,
so $I-B\succeq(\gamma/4)I$ for large $n$. For
$F=\{1,\ldots,k-1\}$ and $J=\{k,\ldots,m\}$ set
\[
 B^{(k)}=B_{JJ}+B_{JF}(I-B_{FF})^{-1}B_{FJ}.
\]
Then $B^{(1)}=B$ and $I-B^{(k)}\succeq(\gamma/4)I$ by minimizing the
quadratic form of $I-B$ over the first $k-1$ blocks. Each block of
$B^{(k)}$ has norm at most $C_1/n$, since a block row of $B_{JF}$
has norm at most $C\sqrt m/n$ and the inverse has norm at most
$4/\gamma$. With $J'=J\setminus\{k\}$ the quotient property of
Schur complements~\cite[Section~3]{CH} gives
\begin{align*}
 B^{(k+1)}
 &=B^{(k)}_{J'J'}+
 B^{(k)}_{J'k}(I-B^{(k)}_{kk})^{-1}B^{(k)}_{kJ'}\\
 &\succeq B^{(k)}_{J'J'}+B^{(k)}_{J'k} B^{(k)}_{kJ'} .
\end{align*}
The inequality uses $B^{(k)}_{kk}\succeq0$, the reason for
increasing the diagonal. The whole matrix need not be positive semidefinite.

\paragraph{The local comparison.}
For $\|h\|\le\delta$ with $\delta>0$ sufficiently small,
\[
 \E e^{h^\top U_k}\le 1+(1-\alpha)\|h\|^2/2+O(\|h\|^3)
 \le e^{\|h\|^2/2}
\]
by the uniform exponential moment. For $0\preceq V\preceq(C_1/n)I$
we consequently have
\[
 \E\big[\1_{\{\|U_k\|\le\delta n\}}
 e^{h^\top U_k+U_k^\top VU_k/2}\big]
 \le \exp(\|h\|^2/2+C_2/n).
\]
Indeed $e^x-1\le xe^x$ for $x\ge0$, so the extra term costs at most
$(C_1/2n)\E[\|U_k\|^2 e^{\delta(1+C_1/2)\|U_k\|}]=O(1/n)$
on choosing $\delta(1+C_1/2)<b$.

For every $k$ and both signs impose the restrictions
\[
 \|U_k\|\le\delta n,\qquad
 \|h_k\|\le\delta,\qquad h_k=B^{(k)}_{kJ'} U_{J'}.
\]
Their intersection $\mathcal E$ has failure probability at most
$e^{-\kappa n}$ for some $\kappa>0$. For the first restriction this
follows from the exponential moment. For each coordinate $h_{k,j}$,
the local linear bound and independence give
$\log\E e^{\pm\theta n h_{k,j}}\le \theta^2 C_1^2 n/2$
when $\theta C_1\le\delta$. Apply Markov's inequality at
$\delta/\sqrt{sr^2}$ with $\theta>0$ small enough and sum over
the $O(n)$ coordinates and restrictions.

We now bound $\E[\1_{\mathcal E}e^{\pm\omega H}]$ for each sign,
starting with the upper bound $U^\top BU/2$ on its exponent and
discarding the restrictions for the other sign. At step $k$ the
exponent is $U_J^\top B^{(k)}U_J/2$. All later restrictions
depend only on $U_{J'}$. Integrate over $U_k$ by the preceding bound
with $h=h_k$ and $V=B^{(k)}_{kk}$, then drop the restriction on $h_k$.
At the cost of a factor $e^{C_2/n}$, the remaining exponent is at most
\[
 \tfrac12 U_{J'}^\top B^{(k)}_{J'J'}U_{J'}+\tfrac12\|h_k\|^2
 \le \tfrac12 U_{J'}^\top B^{(k+1)}U_{J'}.
\]
Iteration gives $\E[\1_{\mathcal E}e^{\omega|H|}]\le2e^{C_2m/n}$.

\paragraph{The exceptional event.}
Compare the overlap cutoff in~\cite[proof of Theorem~2.4]{BAH}.
Here the signal can be unbounded and we have restricted all the
fields. On $\mathcal E^c$ the full exponential may have infinite
mean. This is where we use the degree cutoff.

Put $R=\sum_k\|v_k\|$. By independence $\E e^{aR/s}\le K^n$,
so $\Pp(R>(s/a)(n\log K+t))\le e^{-t}$ for $t\ge0$.
Integrating gives $\|R\|_{L^{4d}}=O(n+d)$. Since $|H|\le sLR^2/n$,
Cauchy--Schwarz gives for $D\le n$
\[
 \E[\1_{\mathcal E^c}e_D(\omega |H|)]
 \le e^{-\kappa n/2}\sum_{d=0}^D(C_3 n)^d/d!.
\]
Take $0<c<\min(1,C_3)$ with $c\log(eC_3/c)<\kappa/4$.
For $D\le cn$ the sum is at most $(n+1)e^{\kappa n/4}$ by
$d!\ge(d/e)^d$ and monotonicity of $z\log(eC_3/z)$ on $(0,C_3)$.
This proves~\eqref{C01:local}.

The contribution of degrees above $j$ through $D$ to $\E e_D(H)$
is therefore $O(\omega^{-j})$, as is the entire Gaussian tail above
$j$, reducing $\omega$ if necessary. Apply~\eqref{C01:fixed} through
$j$, let $n,D\to\infty$ and then $j\to\infty$. This proves
\eqref{C01:det}, since $\E e^{H^{\rm g}}=\det(I-M)^{-1/2}$.
The uniform bound follows directly from~\eqref{C01:local}.

\paragraph{The full second moment.}
For part~2 the issue is to control the degrees beyond the reach
of part~1. Differentiating~\eqref{C01:proxy} at zero gives
$\Sigma\preceq T$. Thus $T^{1/2}y\mapsto\Sigma^{1/2}y$ is a
contraction on the range of $T^{1/2}$. Extending it by zero gives
$\|M\|_{\op}\le\|T^{1/2}AT^{1/2}\|_{\op}$, so part~1 applies.

For Gaussian replacement in the scalar case with zero diagonal see
\cite[Lemma~3.2]{DGO} and~\cite[(6.1)]{DM}.
In either $\pm\omega A$, for $\omega>1$ close enough to one, increase
the diagonal cluster blocks to $J_0=(2\omega sL/n)I$ of the appropriate
sizes, obtaining $\widetilde A$. The perturbation has operator norm
$O(1/n)$, so $T^{1/2}\widetilde A T^{1/2}$ still has norm at most
$1-\gamma/2$ for large $n$. Conditional on the other clusters,
the factor depending on $v_k$ can be written using an independent
standard Gaussian $g$, as in~\cite[proof of Theorem~1, (5)]{HKZ},
\[
 e^{h^\top v_k+v_k^\top J_0 v_k/2}
 =\E_g e^{(h+J_0^{1/2}g)^\top v_k}.
\]
By~\eqref{C01:proxy} for each value of $g$, replacing $v_k$ by
an independent $N(0,T_k)$ can only increase the conditional integral.
Iteration is justified by nonnegativity and gives
\[
 \E e^{\pm\omega H}\le
 \det(I-T^{1/2}\widetilde A T^{1/2})^{-1/2}=O(1)
\]
by the same trace and Frobenius bounds. Hence $\E e^{\omega|H|}=O(1)$.
The tail after degree $D$ in the exponential series costs
$O(\omega^{-D})$ in expectation, also for $H^{\rm g}$ after decreasing
$\omega$ if necessary. Taking $D\to\infty$ within the range of part~1
proves part~2. In particular it is the true covariance $\Sigma$ that
enters the answer even when $T$ is larger.
\end{proof}

\paragraph{An asymmetric example with unit proxy.}
For the vanishing third moment and an asymmetric example for a single bounded variable, see Arbel, Marchal and Nguyen~\cite[Proposition~3.2 and Section~3.2.2]{AMN}. Here we need the bound for $xx'$.
To see how much freedom the vanishing third moment leaves, take $q$ uniformly distributed on $\{19,20,21\}$. Given $q$, choose a sign $\epsilon$ with
\[
 \E[\epsilon\mid q]=\frac{d_q}{8q},
 \qquad (d_{19},d_{20},d_{21})=(41,-80,39),
 \qquad x=\frac{\epsilon q}{\sqrt{\E q^2}}.
\]
The three conditional means lie in $[-1,1]$. The identities $\sum_q d_q=\sum_q q^2d_q=0$ give $\E x=\E x^3=0$, while $\E x^2=1$. The law is asymmetric since each magnitude has a biased sign. Put $u=xx'$ with an independent copy $x'$. Then $|u|\le 441/\E q^2\le b_0=9/8$. For $|h|\ge2b_0$ we have $hu\le h^2/2$. For $|h|\le2b_0$, $\E|u|^j\le b_0^{j-2}$ for $j\ge4$, and the linear and cubic terms vanish. Bounding the ratio of successive majorants in the tail by $2b_0^2/5$ gives
\[
 \E e^{hu}
 \le 1+\frac{h^2}{2}
     +\frac{b_0^2 h^4}{24(1-2b_0^2/5)}
 \le 1+\frac{h^2}{2}+\frac{h^4}{8}
 \le e^{h^2/2}.
\]
Thus even at unit variance the statistical statement applies to a prior excluded by symmetry.

%% file: C11.tex
\section{The gain from each additional degree}\label{sec:C11}

The bound on the advantage in Theorem~\ref{thm:C01} compares a planted
expectation with a second moment under pure noise. In estimating
$G_{ij}$, we have to compare $\E[G_{ij}f(Y)]$ with a second moment
\emph{under planting}. This distinction matters even if we only want
to rule out weak recovery. We will in fact calculate the gain in squared
error to precision finer than $1/n$.

Use the assumptions on the rows and the clusters of
Section~\ref{sec:C01}, including~\eqref{C01:row}, and take
$0\le w_{ij}\le L/n$. Write $\Gamma_{ij}=\E x_i x_j^\top$, so that
$\Sigma_{ij}=\Gamma_{ij}\otimes\Gamma_{ij}$. We keep $A$ and
$M=\Sigma^{1/2}A\Sigma^{1/2}$ as in~\eqref{C01:matrices}, including
the extra copy of the diagonal. Put
\begin{equation}\label{C11:walk}
 K_D=\Sigma^{1/2}\left(\sum_{d=0}^D M^d\right)\Sigma^{1/2},
 \qquad T_{ij}(D)=\tr\big((K_D)_{ij}\big),
\end{equation}
taking the trace of the $r^2$ by $r^2$ block for the individual rows
$i,j$. Below the transition we use $(I-M)^{-1}$ for the infinite sum.
Let $\widehat G_{D,ij}$ be the best degree-$D$ estimate in squared
error and put $g_{ij}(D)=\E\widehat G_{D,ij}^2$. At infinity we use
the conditional mean. Thus $R_D=n^{-2}\sum_{ij}g_{ij}(D)$.

\begin{theorem}\label{thm:C11}
Suppose $\|M\|_{\op}\le 1-\gamma$ for fixed $\gamma>0$.
There is a constant $c>0$ depending only on the fixed bounds in the
hypotheses such that, uniformly for $0\le D\le cn$,
\begin{equation}\label{C11:gain}
 \sum_{i,j}|g_{ij}(D)-T_{ij}(D)|=O(1),\qquad
 R_D=\frac1{n^2}\sum_{i,j} T_{ij}(D)+O(n^{-2}).
\end{equation}
Suppose in addition that either the hypotheses of part 2 of
Theorem~\ref{thm:C01} hold, or each stacked cluster vector
$X_a=(x_i)_{i\in C_a}$ satisfies
\begin{equation}\label{C11:sharp}
 \E e^{h^\top X_a}\le e^{\E[(h^\top X_a)^2]/2}
 \quad\text{for all }h.
\end{equation}
Then uniformly over \emph{all} $D$, including infinity, the sum of
absolute errors in~\eqref{C11:gain} is $o(n)$, giving error $o(1/n)$
in $R_D$.
\end{theorem}

For independent rows with $\E x_i x_i^\top=I_r$, the answer for
$D\le cn$ simplifies to
\[
 R_D=\frac{r^2}{n^2}\sum_{d=0}^D\1^\top W^d\1+O(n^{-2}).
\]
Indeed $\Sigma=I$, and removing the extra diagonal changes the matrix
power sum by $O(1/n)$ in operator norm by telescoping. Thus in the
rank-one model of \cite[Theorem~1.11]{DK}, any centered, variance-one
subgaussian prior gives the same leading gain up to a small linear
degree below the transition. This includes sparse priors at fixed
sparsity. The constant $c$ may depend on the sparsity. The unrestricted
assertion has a further hypothesis, and it is important that we keep it.

For bounded centered i.i.d.\ entries of variance one, $w_{ij}=t/n$
off the diagonal and no diagonal observations, the formula
$nR_\infty\to r^2/(1-t)$ already follows in rank one for fixed $t>0$ below the
reconstruction threshold from~\cite[Theorem~8]{EKJ}, and in fixed
rank for sufficiently small fixed $t>0$ from~\cite[(B.5)--(B.7)]{JCL}.
Indeed, if $X'$ is a posterior draw independent of $X$ given $Y$,
then $R_\infty=\E\|(X')^\top X/n\|_F^2$.

\subsection{Opening a cycle}

We will use a graph on the clusters. An observation $uv$ joins the
clusters of $u$ and $v$, with the labels $u,v$ retained at its two
ends. In particular an observation within a cluster is a loop, counted
twice in its degree. Adjoin a distinguished edge $ij$, called the mark,
to a multiset $\alpha$ of observations. The mark specifies the entry
we want to estimate and need not itself be observed. Write
$G^\alpha=\prod_eG_e^{\alpha_e}$, and similarly for other arrays.

Let $\mathcal P_{ij}$ consist of those $\alpha$ for which the resulting
graph is a single cycle, that is, it is connected and all its vertices
have degree two. We always ignore vertices without edges. Deleting
the mark leaves a simple path from the cluster of $i$ to the cluster
of $j$. This includes a single observation parallel to the mark.
If the two clusters coincide we have only the empty path. Set
\begin{align}
 F_{ij}(Y)&=\sum_{\alpha\in\mathcal P_{ij},\,|\alpha|\le D}
       \E[G_{ij}G^\alpha]\,w^{\alpha/2}Y^\alpha,\notag\\
 p_{ij}&=\E[G_{ij}F_{ij}(Y)]
 =\sum_{\alpha\in\mathcal P_{ij},\,|\alpha|\le D}
       w^\alpha\big(\E[G_{ij}G^\alpha]\big)^2 .                         \label{C11:path}
\end{align}
Since the observations on a path are distinct, their product has
conditional mean $w^{\alpha/2}G^\alpha$. This proves the identity
for $p_{ij}$. By orthogonality, $\E F_{ij}(Z)^2=p_{ij}$ as well.

These coefficients let us square a possibly signed trace. Indeed, around the cycle, if we enter a
cluster at row $u$ and leave at row $v$, integrating these vectors
gives $\Gamma_{uv}$. By independence across clusters,
$\E[G_{ij}G^\alpha]$ is the trace of the product of these matrices
in cyclic order. For scalar rows of variance one in singleton
clusters this is simply one. Squaring replaces each $\Gamma_{uv}$
by $\Sigma_{uv}$. Thus $p_{ij}$ is the part of~\eqref{C11:walk}
using distinct clusters.
At degree zero this gives $(\E G_{ij})^2$. The other terms describe
walks with repeated clusters, using a fresh copy of the cluster at
each visit. All terms are nonnegative.

For independent uniform signs in singleton clusters and
$w_{ij}=\beta^2/n$ off the diagonal, $\beta>0$, retaining all paths gives the
path matrix of Brennecke, Schertzer, Xu and Yau~\cite[Theorem~1.1]{BSXY}.
For $0<\beta<1$ they approximate the spin correlations in probability
under Gaussian disorder. We need the expected gain under planting
at each degree.

\subsection{Keeping the second moment under planting}

For an upper bound valid for \emph{every} polynomial estimate, we
use the dual approach of Sohn and Wein~\cite[Proposition~1.3]{SW}.
The idea is to replace $G_{ij}$ by a random variable of small second
moment having the same inner products with all polynomials of $Y$
of degree at most $D$. The Gaussian version of this bound allows
us to choose coefficients depending on the signal. We use this
freedom to make most of them vanish.

\begin{lemma}\label{C11:expansion}
There are functions $h_\alpha(X)$, depending also on $i,j$, such that
\begin{equation}\label{C11:subset}
 \E[G_{ij}G^E]=\sum_{F\subseteq E}\E[h_F(X)G^{E\setminus F}]
\end{equation}
for every multiset $E$ of observation edges, with the sum taking subsets
of distinguishable occurrences. A coefficient vanishes unless the graph
including the mark is connected with minimum degree at least two.
For $\alpha\in\mathcal P_{ij}$ it is the constant $\E[G_{ij}G^\alpha]$.
\end{lemma}

\begin{proof}
For independent scalars in singleton clusters and $i\ne j$ the
graph restriction is that of~\cite[Definition~5.1 and Lemma~5.2]{SW}.
Compare the exploration from the roots in~\cite[Proposition~3.8]{FJSW}.
Here we take differences of independent copies one cluster at a time.
Start on the left of~\eqref{C11:subset} with an independent
copy $X'$ in place of $X$. We would like to replace its vectors by
those of $X$, keeping track of where the difference is felt. A vector
in an inner product is attached to one end of an edge. If we use a
difference at one end, we must remember to integrate the vector at
the other end along with it.

Keep the two ends of the mark primed and declare their clusters
reached. Process one reached cluster at a time, choosing the least
index among those still to be processed. At this cluster keep any
ends already fixed to be primed. At each remaining end expand
\begin{equation}\label{C11:difference}
                       x'_u=x_u+(x'_u-x_u).
\end{equation}
Use multilinearity, expanding both ends of any loop at once.
In each term, put an edge into $F$ if a difference was taken at
either end. When we take a difference on an edge to a different,
unprocessed cluster, fix the opposite end to be primed and declare
that cluster reached. If the opposite cluster was already processed,
its end must have been assigned the first term $x_v$ in
\eqref{C11:difference}, since otherwise our end would already have
been fixed. In this case we leave $x_v$ as it is.

Stop when every reached cluster has been processed. At the unreached
clusters, replace all primed variables jointly by their unprimed
copies. This preserves the expectation by independence, since none of
their unprimed variables have yet been used. Now every edge outside
$F$ contributes its ordinary $G_e$. Given $F$, the choices at processed
ends of all these outside edges were forced to be the first term
in~\eqref{C11:difference}. They did not affect the processing order.

Consequently we can compute $h_F$ on the mark and $F$ alone. Retain
the terms of the expansion selecting every edge of $F$, sum the
corresponding products of inner products, and average over $X'$ with
$X$ fixed. This rule is invariant under renaming occurrences, proving
\eqref{C11:subset}. All selected edges are connected to the mark by
construction. At each reached cluster at least one end is fixed to be
primed. If every other end uses only an unprimed variable, the integral
is zero by centering. Thus the degree must be at least two. At degree
two, the two ends must both involve primed variables, giving precisely
$\Gamma_{uv}$ upon averaging, even if one was a difference. On a
cycle every observation must therefore be selected at the first
endpoint processed. This leaves exactly one contributing choice and
gives the claimed cycle coefficient.
\end{proof}

For instance, take two independent centered scalars of variance one
in singleton clusters and mark $ij$ with $i\ne j$. With two copies
of $ij$ as observations the rule gives
\[
                 h_{\{ij,ij\}}=\E x_i^3\,\E x_j^3-2x_i x_j.
\]
Indeed, processing $i$ first, taking both differences contributes
$(\E x_i^3-2x_i)\E x_j^3$. Taking just one forces the other difference
at $j$, contributing $x_i(\E x_j^3-x_j)$ in each of two ways.
The random term cancels precisely the two contributions of a single
selected edge in~\eqref{C11:subset} after taking expectations.

We now apply the general additive Gaussian case of the bound of
Fu, Jones, Sohn and Wein~\cite[(20) and Corollary~2.2]{FJSW}.
In their notation take
\[
 x=G_{ij},\qquad b_e=\sqrt{nw_e},\qquad S_e=b_eG_e,\qquad
 c_\alpha=b^\alpha\E[h_\alpha(X)\mid x,S].
\]
Then $Y=S/\sqrt n+Z$. Their constraint at $\alpha$ is precisely
\eqref{C11:subset} for $E=\alpha$ multiplied by $b^\alpha$,
since counting distinguishable occurrences supplies the binomial
coefficients. This works even at zero weights. The conditioning
makes the coefficients functions of $(x,S)$ and can only decrease
their second moments. Subtracting their error bound from $\E G_{ij}^2$
and using $b^{2\alpha}/n^{|\alpha|}=w^\alpha$ gives
\begin{equation}\label{C11:dual}
 g_{ij}(D)\le \sum_{|\alpha|\le D}\frac{w^\alpha}{\alpha!}\E h_\alpha^2 .
\end{equation}
The cycles contribute exactly $p_{ij}$.

\subsection{The cost of branching}

The same count will control the remaining terms
of~\eqref{C11:dual} and the error in replacing $\E F_{ij}(Y)^2$ by
$\E F_{ij}(Z)^2$. Put $\rho=\max(1/2,\|M\|_{\op})$. Constants denoted
by $C$ may increase from line to line.

\paragraph{A chain with prescribed ends.}
Consider $\ell\ge1$ consecutive edges with endpoint rows $u,v$.
Let $B$ be the ordered product of the $\ell-1$ intervening covariance
matrices $\Gamma_{ab}$, with the empty product equal to $I_r$.
If $z$ lists the entries of $I_r$, then
$z^\top(B\otimes B)z=\|B\|_F^2$. Hence
\begin{equation}\label{C11:chain}
 \sum_{\text{interiors}}\Big(\prod_{e}w_e\Big)\|B\|_F^2
 \le z^\top\big[A(\Sigma A)^{\ell-1}\big]_{uv}z
 \le C\rho^\ell/n .
\end{equation}
Indeed, expanding the block product sums over all walks, with the
diagonal weights doubled. For $\ell\ge2$ the matrix
in brackets is $A\Sigma^{1/2}M^{\ell-2}\Sigma^{1/2}A$. Each block
row of $A\Sigma^{1/2}$ has norm $O(n^{-1/2})$, and $\rho\ge1/2$
absorbs the two missing powers. At length one use $w_{uv}\le L/n$
and $\|I_r\|_F^2=r$. Specifying only the endpoint
clusters costs at most $s^2$. Keeping the full product $B$ matters
since taking norms of its individual factors could change the
exponential rate.

\paragraph{Which vertices to retain.}
Fix the pair $i,j$ and let $t\in\{1,2\}$ count its distinct clusters.
Consider a contributing noncycle in~\eqref{C11:dual} with $d=|\alpha|$
and $v$ vertices. Its excess $q=d+1-v$ is at least one. The sum of
$\deg(a)-2$ over all vertices $a$ is $2q$. Retain the $t$ endpoint clusters
and the $b$ other vertices of degree at least three, where $b\le2q$.
Remove the mark. Following each chain through the remaining degree-two
vertices leaves
\[
                  m=d-(v-b-t)=q+b+t-1\le 3q+1
\]
chains between retained vertices, possibly returning to their starting
points. Connectivity precludes a separate circuit of discarded vertices.
For related counts after contracting paths through degree-two vertices,
see~\cite[Lemma~5.5]{SW} and~\cite[Definition~3.13 and Lemmas~3.17--3.18]{FJSW}.

Write $d_a$ for the degree of a retained vertex including the mark.
Then
\begin{equation}\label{C11:moment}
 \E h_\alpha^2\le C^q\prod_{a\ \mathrm{retained}}d_a!
                         \prod_{\text{chains}}\|B\|_F^2 .
\end{equation}
Indeed, recording choices at the $2m+2$ retained ends determines every
contributing term in the construction of Lemma~\ref{C11:expansion}.
At a discarded vertex every end not already fixed must take a
difference. Thus there are at most $C^q$ choices. Integrating the
discarded vertices gives the chain matrices. Bound each resulting
bilinear form by the matrix norm times the two vector norms. At
cluster $a$ each of these vectors has norm at most
$U_a=\|X_a\|+\|X'_a\|$. By~\eqref{C01:row} and H\"older's inequality
within a cluster, $\E U_a^{2d_a}\le C^{d_a}d_a!$.
Jensen's inequality for the remaining average over $X'$ and independence
across clusters prove~\eqref{C11:moment}.

\paragraph{Two paths in the planted second moment.}
The empty path already has the correct second moment. For distinct
endpoint clusters expand a pair of paths in~\eqref{C11:path} using
$Y_e=Z_e+\sqrt{w_e}G_e$. The noise terms must occur on the same set
of observations in both paths. Merge each such pair into one edge,
leaving all other occurrences separate. Each edge now carries one
factor $w_e$. Write $d$ for the resulting number of edges, $v$ for
the number of clusters and again $q=d+1-v$. At $q=0$ we have a
tree, so both paths between the specified endpoints must coincide
and every edge must be paired. These terms give $p_{ij}$.

For $q\ge1$ adjoin the mark for counting degrees. We have the same
bounds on $b,m$ as above. Each chain is used throughout by the first
path alone, the second alone, or both on paired noise edges. Indeed,
at an internal vertex of degree two, either path visiting it uses both
edges. On an unpaired chain the covariance product occurs once in the
coefficient of the path and once when averaging the planted means.
In fact, conditioning on the retained clusters, the product of the
$G_e$ along this chain averages to $x_u^\top B x_v$ for its two
endpoint rows $u,v$. On a paired chain $B$ occurs once in each
path coefficient. Reversal only transposes the product. Thus, apart from the weights, the absolute
contribution is at most
\[
                         C^q\prod_{\text{chains}}\|B\|_F^2 .
\]
Here the retained clusters have bounded degree, and all their moments
used in the two coefficients and in the planted product are bounded.
We can record the paths by specifying for each chain which paths use
it and in which directions, at cost $C^q$. Each path is recovered by
following its directed chains from the prescribed start, as it visits
each retained vertex at most once.

\paragraph{Counting the chains.}
In either computation choose the $b$ extra retained clusters in at
most $n^b/b!$ ways. At each retained vertex $a$ denote the degree excluding
the mark by $u_a$. Since $\sum u_a=2m$, there are at most $C^q$
lists of degrees. Order and orient the chains.
Their lengths can be chosen in $\binom{d-1}{m-1}$ ways, and their
ordered ends assigned in $(2m)!/\prod u_a!$ ways. This absorbs the
factorials in~\eqref{C11:moment}, since
$\prod d_a!/u_a!\le(2m+2)^2$ by adding the two ends of the mark.

We may also divide by $m!$. For~\eqref{C11:dual}, orient the chains
arbitrarily and permute them. Identical records of length at least
two would share an interior vertex, which is impossible. Multiplicity
factorials of identical one-edge records divide $\alpha!$. We therefore
have at least $m!/\alpha!$ distinct lists representing the multiset.
For the path pair the records include which paths use each chain and
their directions. They are distinct, since a simple path cannot use
the same edge twice. This explains the division in both cases.

Now sum independently by~\eqref{C11:chain}, dropping distinctness
restrictions on the interiors. The bound at fixed $d,q,b$ is
\begin{equation}\label{C11:count}
 C^q \rho^d n^{1-t-q}
        \binom{d-1}{m-1}\frac{(2m)!}{m!\,b!}.
\end{equation}
The factorial quotient is at most $(2m)^m/b!\le C^q q^q$, since
$m=q+b+t-1$ and $q^b/b!\le e^q$. Also $m-1\le3q$, so the binomial
coefficient is at most $e^q(d/q)^{3q}$ by using the binomial expansion
at $q/d\le1$. Summing over $b$ costs at most another $C^q$. This
leaves
\[
 C n^{1-t}\rho^d\sum_{q\ge1}
              \left(\frac{C d^3}{n q^2}\right)^q
 \le C n^{-t}d^3\rho^d \exp(C d^{3/2}/\sqrt n),
\]
using $q!\le q^q$ and the square of the exponential series.
For $d\le2D\le 2cn$ the last exponential is at most
$\exp(C\sqrt{2c}\,d)$. Choosing $c$ small in terms of the spectral
margin makes the sum over $d$ of order $O(n^{-t})$.

We have proved $g_{ij}(D)\le p_{ij}+O(n^{-t})$ and
$\E F_{ij}(Y)^2=p_{ij}+O(n^{-t})$. The lower bound follows from
$g_{ij}(D)\ge 2\E[G_{ij}F_{ij}(Y)]-\E F_{ij}(Y)^2$.
Finally, for distinct endpoint clusters, choose two positions at which
a walk of length $d$ in~\eqref{C11:walk} repeats a cluster. Cutting
there gives three nonempty chains with one free common cluster label,
or two chains with no free label if a cut is at an endpoint. Bound
the contractions at the cuts and endpoints by a constant and apply
\eqref{C11:chain} on each piece. This costs $C(d+1)^2\rho^d/n^2$
including the choice of positions. For coincident endpoint clusters
all positive lengths together cost $O(1/n)$ by~\eqref{C11:chain}.
Thus $T_{ij}(D)=p_{ij}+O(n^{-t})$. Only $O(n)$ ordered pairs have
$t=1$, proving~\eqref{C11:gain}.

The same count gives a bound near the transition.
If $\|M\|_{\op}\le1+O(n^{-1/3})$ and $D=O(n^{1/3})$, both exponential
factors in the sum over $d\le 2D$ stay bounded. Summing the same
estimates gives error $O((D+1)^4/n^2)$ in the formula for $R_D$,
using $O(D/n)$ for the walks with coincident endpoints.

\subsection{Closing the paths again}

It remains to bound the gain of an arbitrary estimator under the
additional hypothesis in Theorem~\ref{thm:C11}. Here a useful way to
estimate the value of the information we already have is to give
ourselves a little more. For this argument we will need the relative
entropy of the observations to additive error $o(1)$. Put
\[
                       V=-\tfrac12\log\det(I-M).
\]
We will prove
\begin{equation}\label{C11:entropy}
                        \KL(P\|Q)=V/2+o(1).
\end{equation}
The log of the second moment in part 2 of Theorem~\ref{thm:C01}
would give only $V+o(1)$ as an upper bound. Moreover, under
\eqref{C11:sharp} the second moment can be infinite.
In the homogeneous rank-one example above without diagonal observations,
\cite[Corollary~3]{EKJ} and~\cite[Corollary~6]{EKJDet} give
\eqref{C11:entropy} below the reconstruction threshold. The latter
proof integrates an overlap estimate. We will use an entropy increment
to bound the overlap.

\paragraph{Restricting the prior.}
We find an event $\mathcal E$ on $X$ with $\Pp(\mathcal E^c)=O(n^{-3})$
such that the observation law $P_0$ conditional on it has likelihood
ratio $L_0=dP_0/dQ$ satisfying
\begin{equation}\label{C11:restricted}
                         \E_Q L_0^2=e^V+o(1).
\end{equation}
Under part~2 of Theorem~\ref{thm:C01} take the whole space. Under
\eqref{C11:sharp}, the Gaussian bound applies to each cluster of
rows, whereas the overlap involves products of two copies. So freeze
the first copy $X$. Writing $x'$ for the stack of rows of $X'$ and
$\Gamma=(\Gamma_{ij})_{i,j\le n}$ for its covariance, we have
\[
 H=\tfrac12(x')^\top A_X x',\quad
 (A_X)_{ij}=(1+\1_{i=j})w_{ij}G_{ij}I_r,\quad
 B_X=\Gamma^{1/2}A_X\Gamma^{1/2}.
\]
We claim that $B_X$ inherits a spectral gap with high probability.
For each fixed positive integer $k$,
\begin{equation}\label{C11:even}
 \E\tr B_X^{2k}=\tr M^{2k}+O_k(n^{-1}),\qquad
 \E\big|\tr B_X^{2k}-\E\tr B_X^{2k}\big|^6=O_k(n^{-3}).
\end{equation}
Expand $\tr (\Gamma A_X)^{2k}$ into closed walks on clusters.
For distinct clusters, averaging the $G_{ij}$ gives a second copy
of the covariance contraction around the walk, exactly as in
\eqref{C11:path}. This gives the corresponding term in $\tr M^{2k}$.
A repeat costs one cluster label, and each term is $O_k(n^{-2k})$
in every fixed moment norm by~\eqref{C01:row}. For the second estimate
center each walk summand. Among six walks any walk disjoint from the
others in clusters gives zero. Thus the intersection graph has at
most three components. Ordering the walks along a spanning tree in
each component costs at least three free labels in total.

Since $\|M\|_F=O(1)$, fix $k$ large enough that
$\tr M^{2k}\le\|M\|_F^2(1-\gamma)^{2k-2}
<\tfrac12(1-\gamma/2)^{2k}$. By~\eqref{C11:even} and
$\|B_X\|_{\op}^{2k}\le\tr B_X^{2k}$, except with probability
$O(n^{-3})$ we have $\|B_X\|_{\op}\le1-\gamma/2$. For $\mathcal E$
impose this bound together with $\sum_a\|X_a\|^2\le Cn$ and
$\max_a\|X_a\|^2\le\epsilon n$. These last two conditions fail with
exponentially small probability by independence across clusters
and~\eqref{C01:row}, for large $C$ and any fixed $\epsilon>0$.

Take $\omega>1$ close to one. In either $\pm\omega A_X$ increase the
diagonal cluster blocks to $(C_1/n)\|X_a\|^2I$. This is possible
since block $ab$ has norm at most $C_1\|X_a\|\|X_b\|/n$.
On $\mathcal E$, after multiplication on both sides by $\Gamma^{1/2}$,
the change has norm $O(\epsilon)$, so a fixed gap remains for
small $\epsilon$. The trace and Frobenius norm are bounded by the
same block estimates and the bound on $\sum_a\|X_a\|^2$.
As in part~2 of Theorem~\ref{thm:C01}, linearize each enlarged
diagonal block by an auxiliary Gaussian. Now~\eqref{C11:sharp}
allows us to replace the clusters of $X'$ successively by Gaussians
of matching covariance. The determinant bound for both signs gives
$\E[\1_{\mathcal E(X)}e^{\omega|H|}]=O(1)$.

By Gaussian integration $\E_Q L_0^2$ is the expectation of $e^H$
conditional on $\mathcal E(X),\mathcal E(X')$. The last bound makes
the tail of its exponential series after order $d$ uniformly
$O(\omega^{-d})$. Conditioning changes each fixed moment of $H$
by $o(1)$ by Cauchy--Schwarz and~\eqref{C01:fixed} at twice the
order. Thus~\eqref{C01:fixed} compares the sum to its Gaussian
counterpart $\det(I-M)^{-1/2}=e^V$ up to $o(1)$, since the Gaussian
series has the same tail bound for $\omega$ close enough to one.
This proves~\eqref{C11:restricted}.

\paragraph{Accounting for the second moment by short cycles.}
For $k\ge1$ let $\mathcal C_k$ consist of the observation multisets
forming a single cycle of length $k$ on clusters, now without a mark.
Put
\[
 S_k(Y)=\sum_{\alpha\in\mathcal C_k}
       \frac{w^{\alpha/2}\E G^\alpha}{\sqrt{\alpha!}}\psi_\alpha(Y),
 \qquad v_k=\E_Q S_k^2=\E_P S_k .
\]
The equality follows from Hermite translation and orthogonality.
For independent uniform signs in singleton clusters, $w_{ij}=t/n$
off the diagonal and $w_{ii}=t/(2n)$, $0<t<1$, $S_k$ is
$t^{k/2}/(2k)$ times the cycle count
of~\cite[Propositions~2.1 and~3.3]{BBel}.

In general the same contraction as in~\eqref{C11:path} gives
$v_k=\tr M^k/(2k)+O_k(n^{-1})$. Indeed a repeated cluster costs
one free label. On distinct clusters $2k$ counts starts and
orientations. At length two there are four traversals for distinct
observations and only two for a repeated observation, accounting
for $2!$ in the latter case. At length one internal observations
have two orientations or a doubled diagonal weight.

From any subsequence extract a further one on which $v_k\to u_k$
for every $k$. Then $V\to v=\sum_k u_k$ since
$|\tr M^k|\le\|M\|_F^2(1-\gamma)^{k-2}$ for $k\ge2$.
Under $Q$, for every fixed $K$ the first $K$ scores converge jointly
to independent centered normals of variances $u_k$. Indeed, in a product of total
length $h$ each term is $O_h(n^{-h/2})$ in expectation. Each
observation must occur in at least two factors by centering of its
Hermite polynomial. Thus each cluster appears on at least two cycles.
Only terms with $h/2$ distinct clusters can contribute in the limit.
At equality the two cycles meeting at any cluster must share all
incident observations, including multiplicities since each uses
two ends. Following the observations forces pairs of identical
cycles. Each pair sums to $v_k$ by orthogonality, and dropping
disjointness between pairs costs $O_h(1/n)$. This gives the Gaussian
moments, which determine the limit.

Under planting $S_k(Y)=S_k(Z)+v_k+o_{L^2}(1)$. Indeed, in the
Hermite shift formula the term without noise has mean $v_k$ and
variance $O_k(n^{-1})$ by independence for disjoint cycles and
the loss of a free label for intersecting cycles. A term retaining
$j$ noise occurrences, $0<j<k$, has coefficient of $L^2$ norm
$O_k(n^{-k+j/2})$ on each cycle. Orthogonality forces the retained
multisets to match in the second moment. Such a proper subset of a
cycle touches at least $j+1$ clusters, leaving at most $2k-j-1$
free labels in the pair. This gives another $O_k(n^{-1})$ bound.
Thus under $P$ the limiting normals have means $u_k$ and unchanged
variances. The same weak limits hold under $P_0$ since
$\TV(P_0,P)\le\Pp(\mathcal E^c)$.

Apply Banerjee and Ma~\cite[Proposition~1, (4)--(5)]{BMa} with null
$Q$ and alternative $P_0\ll Q$. Use $S_k$ for each $u_k>0$, taking
both shift and variance equal to $u_k$. At each zero variance use a
fresh independent standard normal under both laws, leaving $L_0$
unchanged. The sum of squared shifts divided by variances is
$\sum_{k:u_k>0}u_k=v<\infty$, accounting for the full second moment
$e^v+o(1)$ in~\eqref{C11:restricted}. Consequently
\[
                  L_0\ \Longrightarrow\ \exp N(-v/2,v)
                  \qquad\text{under }Q.
\]
Bounded second moments give uniform integrability of $L_0\log L_0$,
so $\KL(P_0\|Q)\to v/2$.

By the chain rule the average divergence conditional on
$\1_{\mathcal E}$ exceeds $\KL(P\|Q)$ by the mutual information of
$Y$ with this indicator, at most its entropy, which tends to zero.
By convexity and Cauchy--Schwarz the exceptional part contributes at most
$\tfrac12\E[\1_{\mathcal E^c}\|\mu\|^2]=O(n^{-1/2})$, since
$\mu_e=\sqrt{w_e}G_e$ and $\E\|\mu\|^4=O(n^2)$ by~\eqref{C01:row}
and $\sum_e w_e=O(n)$. This proves~\eqref{C11:entropy} by the
subsequence argument.

\paragraph{The value of one more observation per entry.}
Independently given $X$, observe each $G_{ij}$
for $i\le j$ with additional precision $t(2-\1_{i=j})/n$.
An orthogonal rotation of the two Gaussian observations along
their common signal direction adds the precisions and leaves an
independent pure noise coordinate. The increase in divergence against pure noise
is at least
\[
                         \frac{t}{2n}\sum_{ij}g_{ij}(\infty).
\]
Indeed by the chain rule it is the average divergence of the new
observations given $Y$. Apply~\cite[Theorem~5, (65)--(66)]{GSV}
conditionally, with input $B_{ij}=\sqrt{(2-\1_{i=j})/n}\,G_{ij}$
for $i\le j$. The conditional second moment is finite almost surely.
At strength $u>0$ with new observation $Y'_u=\sqrt u\, B+Z'$,
the derivative of the conditional divergence is
\[
 \tfrac12\E\big[\|\E[B\mid Y,Y'_u]\|^2\mid Y\big]
 \ge\tfrac12\|\E[B\mid Y]\|^2.
\]
The divergence is continuous and zero at $u=0$. Integrate to $t$
and average over $Y$, counting the off-diagonal entries twice.

On the other hand, putting $U=\Sigma^{1/2}(\1\otimes I_{r^2})$,
the new matrix is $M+(2t/n)UU^\top$. The change in operator norm
is $O(t)$, also with the proxy $T$ in place of $\Sigma$, so both
sets of sufficient hypotheses retain a fixed margin for small fixed
$t>0$.
By~\eqref{C11:entropy} the increase equals
\[
 \frac{t}{2n}\tr\big(U^\top(I-M)^{-1}U\big)+O(t^2)+o(1)
 =\frac{t}{2n}\sum_{ij} T_{ij}(\infty)+O(t^2)+o(1).
\]
The Taylor remainder is uniform because the perturbation divided
by $t$ has bounded rank and norm. Taking $n$ large first and then
$t$ small gives an upper bound on the summed gain with error $o(n)$.

Finally the summed tail in~\eqref{C11:walk} beyond $\lfloor cn\rfloor$
is $o(1)$ by the spectral gap and $\|U\|_F^2=O(n)$. The summands are
nonnegative. Thus~\eqref{C11:gain} and monotonicity of the entrywise
gains bound the sum of the negative parts of
$g_{ij}(\infty)-T_{ij}(\infty)$ by $O(1)$. The last upper bound
then controls the positive parts by $o(n)$. By monotonicity these bounds hold
uniformly between $\lfloor cn\rfloor$ and infinity, completing the
proof of Theorem~\ref{thm:C11}.

%% file: C12.tex
\section{The statistical threshold for a fixed prior}\label{sec:C12}

For the sparse spike of \cite[Section~1.4.2]{DK}, one way to test for
the signal is to choose a set of vertices and search for the spike on
this set. There is a disadvantage to deciding in advance which
vertices to keep. Even a vertex about which we learn very little may
provide some information about many of the other vertices. We will
allow a number between zero and one at each vertex in place of the
decision to include it or leave it out. The cost of doing so will be
specified by an estimation problem in one dimension.

Suppose $x_1,\ldots,x_n$ are independent copies of a bounded random
variable $X$ of mean zero and variance one. We keep its law fixed.
For example, the sparse Rademacher prior gives mass $1-p$ to zero
and $p/2$ to each of $\pm1/\sqrt p$, with any fixed $p\in(0,1]$.
As before, we observe
\[
 Y_{ij}=\sqrt{w_{ij}}x_i x_j+Z_{ij},\qquad
 W=(w_{ij})=t\Phi/n,\qquad i\le j,
\]
with independent standard Gaussian noises independent of $x$.
Take $0\le t\le T$ and $0\le\Phi_{ij}\le B$ with $T,B\ge1$ fixed
and $\Phi$ symmetric. Write $P$ for the law of $Y$ and $P_{\pm}$ for
the corresponding law with the $x_i$ replaced by independent uniform
signs. Both use the same $W$, including the diagonal.

For $Z$ an independent standard Gaussian, put
\begin{equation}\label{C12:scalar}
 \psi(s)=\KL\big(\mathcal L(\sqrt s X+Z)\,\|\,\mathcal L(Z)\big),
 \qquad J(u)=\sup_{s\ge0}\{su/2-\psi(s)\},\quad 0\le u\le1.
\end{equation}
For $q\in[0,1]^n$ define
\begin{equation}\label{C12:threshold}
 E_\Phi(q)=\frac{q^\top\Phi q}{n^2},\qquad
 C(q)=\frac4n\sum_i J(q_i),\qquad
 \tau_n=\inf_{q:\,E_\Phi(q)>0}\frac{C(q)}{E_\Phi(q)},
\end{equation}
where the infimum of the empty set is $+\infty$.

\begin{theorem}\label{thm:C12}
Uniformly over the above strengths and profiles,
\begin{equation}\label{C12:free}
 \frac1n\KL(P\|Q)
 =\frac14\max_{q\in[0,1]^n}\{tE_\Phi(q)-C(q)\}+o(1).
\end{equation}
For each fixed $\epsilon>0$, the following hold along any sequence
satisfying the indicated inequality for all sufficiently large $n$.
\begin{enumerate}
\item If $t\ge\tau_n+\epsilon$, then strong detection and weak
recovery are possible, and $\KL(P\|Q)=\Omega(n)$.
\item If $t\le\tau_n-\epsilon$, then $R_\infty=o(1)$ and $P$ is
contiguous to $Q$, so strong detection is impossible. Moreover,
$\TV(P,P_{\pm})=o(1)$.
\end{enumerate}
\end{theorem}

In particular, throughout the second regime even a statistician
who knows that the spike is present cannot reliably tell which of
the two priors was used. This concerns the distribution of the
observations. The two joint laws of spike and observations may be
quite different.

Two restrictions of the infimum in~\eqref{C12:threshold} are useful.
For a finite alphabet, since $\E X^2=1$, the Gaussian channel
identities of Guo, Shamai and Verd\'u~\cite[(65) and Lemma~6]{GSV}
give $J(1)=\sup_{s\ge0}I(X;\sqrt s X+Z)=H(X)$ in nats.
Thus indicator vectors give
\[
 \tau_n\le\frac{4H(X)}{d(\Phi)},\qquad
 d(\Phi)=\max_{\varnothing\ne S\subseteq[n]}
              \frac{\sum_{i,j\in S}\Phi_{ij}}{n|S|}.
\]
For the sparse prior, $H(X)=-(1-p)\log(1-p)-p\log(p/2)$, with
$0\log0=0$. On the other hand, taking arbitrarily small positive
multiples of a nonnegative top eigenvector gives
\begin{equation}\label{C12:spectral}
 \tau_n\le 1/\|\Phi/n\|_{\op},
\end{equation}
with the usual infinite value at zero, since $4J(u)\sim u^2$ at
zero as we show below. A strict inequality in~\eqref{C12:spectral}
leaves room for a gap. At a fixed distance above $\tau_n$ and with
$\|W\|_{\op}\le1-\gamma$ for fixed $\gamma>0$, unrestricted tests
succeed while Theorem~\ref{thm:C01} rules out strong separation at
degrees up to $cn$.

\subsection{Differentiating the relative entropy}

We will use the same derivative for both the one-dimensional and
the matrix estimation problems. For $Y_s=\sqrt s U+Z$ with bounded
input $U$ independent of the noise, the relative entropy form of
the I--MMSE identity~\cite[Theorem~5, (66) and (85)--(86)]{GSV} gives
\[
 \frac{d}{ds}\KL\big(\mathcal L(Y_s)\,\|\,\mathcal L(Z)\big)
 =\frac12\E\big[\E[U\mid Y_s]^2\big],
\]
with right derivative $(\E U)^2/2$ at zero. The derivative is
nondecreasing since an observation at lower strength can be
simulated by scaling the observation and adding noise.

Thus when the supremum defining $J(u)$ is attained at $s>0$,
$u=2\psi'(s)$ is exactly the gain in squared error from estimating
$X$ in this scalar channel, relative to estimating it by zero.
Since $X$ is bounded, centered and of variance one, the minimum
mean squared error is $1-s+O(s^2)$ as $s\downarrow0$
by~\cite[(61)]{GWSV}. Hence $2\psi'(s)=s+O(s^2)$ and
$\psi(s)=s^2/4+O(s^3)$. For each
$b>0$ the ratio $\psi(s)/s$ is bounded away from zero on $[b,\infty)$
by convexity. Thus only small $s$ matter in~\eqref{C12:scalar} for
small $u$. Bounding $\psi(s)$ between $(1\pm\eta)s^2/4$ there,
optimizing the two quadratics and letting $\eta\downarrow0$ gives
\begin{equation}\label{C12:cost}
 4J(u)\sim u^2\quad(u\downarrow0),\qquad
 4J(u)\ge c_0 u^2\quad(0\le u\le1)
\end{equation}
for some $c_0>0$, since $J$ is nondecreasing. Also $J(0)=0$ and
$J$ is convex and lower semicontinuous, allowing $J(1)=+\infty$.
In particular, the maximum in~\eqref{C12:free} is attained.

Write $F_n(W)=\KL(P\|Q)/n$ and $\widehat G=\E[xx^\top\mid Y]$.
By the chain rule for relative entropy we can vary $w_{ij}$ by
applying the scalar identity to $U=x_i x_j$ conditional on the
other observations, whose law stays fixed. Boundedness permits
averaging the derivative and gives continuity of the posterior
moments down to zero precision by the Gaussian mixture formula.
Along a segment of nonnegative precisions with symmetric direction
$V$, taking one-sided derivatives at the endpoints, we get
\begin{equation}\label{C12:derivative}
 \partial_V F_n(W)=\frac1{2n}\sum_{i\le j} V_{ij}\E\widehat G_{ij}^2
  =\frac1{4n}\E\left[v^\top Vv+\sum_i V_{ii}v_i^2\right],
 \qquad v_i=x_i x'_i,
\end{equation}
where $x,x'$ are conditionally independent posterior draws given
$Y\sim P$. Indeed $\E[v_i v_j\mid Y]=\widehat G_{ij}^2$.
The derivative is nondecreasing along a segment with $V_{ij}\ge0$,
again by adding noise. In arbitrary directions its absolute value
is at most $K\|V\|_{\op}$, since $v_i$ is bounded and
$|V_{ii}|\le\|V\|_{\op}$.

\subsection{Removing the groups from the formula}

For a fixed number of groups the limiting formula is due to
Behne and Reeves~\cite[Theorem~1]{BR}. We need a version uniform
in the sizes of the groups. Suppose $t\Phi_{ij}=A_{g_i g_j}$,
where $g_i\in[k]$ is the group of vertex $i$, and let $\alpha_a$
be the \emph{current} proportion in group $a$.

Apply Reeves~\cite[Theorem~1, (13), (41)--(42)]{Reeves}
with independent rows $x_i e_{g_i}\in\R^k$, no side information,
$R=0$ and $S$ diagonal with entries $A_{ab}/2$ indexed by ordered
pairs. Each ordered observation in the tensor model has just one
coordinate carrying signal. Combining the two orders of each
off-diagonal pair gives our observation and independent pure noise.
The diagonal has half our precision, a change of $O(1/n)$ in $F_n$
by~\eqref{C12:derivative}. The errors for normalized mutual
information and normalized relative entropy have opposite signs
and equal magnitudes. With $\rho=\max(1,\|X\|_\infty)$ the bound is
$O((k^2+k^4\rho^4 TB)n^{-1/5})$, independent of the proportions.
By~\cite[Appendix~A.2, (46)--(48)]{BR}, taking $N=n$ and using
$\alpha_a u_a$ for the overlap of group $a$, the approximant is
\begin{equation}\label{C12:block}
 \max_{u\in[0,1]^k}
 \left\{\frac14\sum_{a,b=1}^k \alpha_a\alpha_b A_{ab}u_a u_b
    -\sum_{a=1}^k \alpha_a J(u_a)\right\}.
\end{equation}
No positive semidefiniteness assumption on $(A_{ab})$ is needed.
This is also the right side of~\eqref{C12:free} before the error term,
since averaging $q$ within each group preserves the quadratic term
and can only reduce the cost.

Rossetti and Reeves~\cite[Condition~3 and Appendix~B.1]{RR}
average the squared amplitudes of a limiting kernel on successive
partitions. Here we need not have such a limit.
The important feature of~\eqref{C12:derivative} is that even for
a signed change of the profile, the operator norm controls the
error. The same holds for the maximum in~\eqref{C12:free}, since
$\|q\|^2\le n$. We explain how to approximate $W$ in this norm
while retaining nonnegative entries.

On the uniform probability space on $[n]$ the kernel $nW$ acts
by $W$. Keep the eigenvalues of absolute value greater than
$\delta>0$, at most $(TB/\delta)^2$ of them since $\|W\|_F\le TB$.
By Szegedy~\cite[Lemmas~1.4 and~1.12]{Sz}, the corresponding
normalized eigenfunctions are bounded by $TB/\delta$ and the
truncated kernel is within $\delta/2$ in supremum norm of a step
kernel $nS$ on a bounded number of classes depending only on
$T,B,\delta$. Here we apply the first lemma to $nW/(TB)$ and
take $S=0$ if no eigenvalue is retained. Thus
$\|W-S\|_{\op}\le3\delta/2$. The entries of $S$ may be negative,
so we average $W$ itself on the classes. If $\Pi$ averages
vectors within classes then $\Pi S\Pi=S$, whence
\[
 \|W-\Pi W\Pi\|_{\op}\le2\|W-S\|_{\op}\le3\delta,\qquad
 0\le(\Pi W\Pi)_{ij}\le TB/n.
\]

For each fixed $\delta$ the number of classes is bounded, so the
error on the block averages tends uniformly to zero. Thus the error in~\eqref{C12:free} for the original matrix is at
most $O(\delta)+o(1)$ for each fixed $\delta$, as required.

\subsection{When the maximum is positive}

Suppose $t\ge\tau_n+\epsilon$. The maximum in~\eqref{C12:free} is
positive, but to use the formula we have to bound it away from zero.
The difficulty is that in~\eqref{C12:threshold} we might approach the
infimum with vectors tending to zero. We will first optimize at a
slightly lower strength and then rescale the optimizer if necessary.

Put $s=t-\epsilon/2$ and maximize $sE_\Phi(q)-C(q)$. The value
is strictly positive by the definition of $\tau_n$. Write
$m=n^{-1}\sum_i q_i>0$ for the average of a maximizer. By
\eqref{C12:cost} and comparison to setting just $q_i$ to zero,
\[
 sE_\Phi(q)>C(q)\ge c_0m^2,\qquad
 c_0 q_i^2\le4J(q_i)\le2sB m q_i.
\]
Thus every $q_i$ is at most $Km$, where $K=2TB/c_0$. For a small
constant $\delta>0$ let $a=\max\{1,\delta/m\}$. If $a>1$, all
coordinates of both $q$ and $aq$ are at most $K\delta$. By choosing
$\delta$ sufficiently small in~\eqref{C12:cost} we can ensure that
$aq\in[0,1]^n$ and $C(aq)\le a^2(1+\epsilon/(4T))C(q)$. The same
inequality holds if $a=1$. Hence
\[
 tE_\Phi(aq)-C(aq)\ge \frac{\epsilon}{4}a^2 E_\Phi(q)
 \ge \frac{\epsilon c_0\delta^2}{4T}.
\]
This proves $F_n(W)\ge c$ for some constant $c>0$ and all large $n$.
By~\eqref{C12:derivative}, $F_n(W)$ is at most the derivative of
$F_n(uW)$ at $u=1$, which is at most $TB R_\infty/2$. This proves
weak recovery.

For testing let $L=dP/dQ$. Under $P$, $\log L(Y)$ has variance
$O(n)$. Indeed, given $x$, the gradient in the noises has entries
$\sqrt{w_{ij}}\widehat G_{ij}$ by~\cite[Lemma~2, (68)]{GSV},
applied to the entire upper triangle. Its norm is $O(\sqrt n)$, so
Gaussian Poincar\'e~\cite[(1)]{Chatt} bounds the conditional variance by $O(n)$.
Changing a single $x_i$ at fixed noise changes only incident
observations, by $O(n^{-1/2})$
apiece. Each corresponding derivative is also $O(n^{-1/2})$,
so the conditional mean changes by $O(1)$. Its variance is $O(n)$
by exposing the independent coordinates successively and summing
the variances of the bounded martingale differences. Thus
$\log L\ge cn/2$ with probability tending to one under $P$. The
same event has probability at most $e^{-cn/2}$ under $Q$.

\subsection{When the maximum is zero}

Suppose $t\le\tau_n-\epsilon$. Then
$t E_\Phi(q)\le T C(q)/(T+\epsilon)$ for every $q$. Adding
$h\1\1^\top/n$ to $W$ increases the energy term $tE_\Phi(q)$ by
\[
 h\left(\frac1n\sum_i q_i\right)^2\le h C(q)/c_0.
\]
Thus the maximum remains zero for some fixed $h>0$. By
\eqref{C12:free} and the nondecreasing derivative along this segment,
\[
 \frac14R_\infty\le \partial_{\1\1^\top/n}F_n(W)
 \le \frac{F_n(W+h\1\1^\top/n)}h=o(1).
\]
We used the uniform formula with a larger entry bound. The added
observations include all pairs, so this argument controls even
the entries of $G$ we never observe.

It remains to rule out strong detection. Neither a bound of $o(n)$
on relative entropy nor the impossibility of weak recovery would
by itself suffice. We will use the latter to decide which part
of a second moment calculation to keep. In planted factor graphs,
Mossel, Sly and Sohn~\cite[Section~3.1.2, (37)--(39)]{MSS}
discard graphs on which the posterior mean deviation of the
overlap is large. Here we will multiply the likelihood ratio by
the posterior probability of an event concerning two samples.

Let $\langle\cdot\rangle$ denote conditional expectation over two
independent posterior draws $x,x'$ given $Y$. Put
\[
 H=H(x,x')=\sum_{i\le j}w_{ij}v_i v_j,\qquad v_i=x_i x'_i.
\]
The expectation $\E_{\rm pr}$ below instead uses two independent
draws from the prior. For every nonnegative measurable $f$,
\begin{equation}\label{C12:change}
 \E_Q[L^2\langle f(H)\rangle]=\E_{\rm pr}[e^H f(H)].
\end{equation}
Indeed, the two factors of $L$ cancel the two posterior
normalizations. The remaining inner product of the conditional
likelihoods is $e^H$ by~\cite[Proposition~2.3]{BAH}.

Under planting, $\E_P\langle H\rangle=\sum_{i\le j}w_{ij}
\E\widehat G_{ij}^2\le TBn R_\infty=o(n)$. We cannot assume $H$
nonnegative. But for $z>0$, Cauchy--Schwarz and~\eqref{C12:change}
give
\[
 \E_P\langle\1_{\{H<-z\}}\rangle
 \le \big(\E_Q[L^2\langle\1_{\{H<-z\}}\rangle]\big)^{1/2}
 \le e^{-z/2}.
\]
Thus the negative part has bounded expectation and
$\E_P\langle H_+\rangle=o(n)$.

By~\eqref{C12:spectral}, $\|W\|_{\op}\le T/(T+\epsilon)$.
The extra copy of the diagonal in~\eqref{C01:matrices} changes
the norm by $O(1/n)$. Thus the gap from one persists on multiplying
$W$ by $z_0^2$ for some fixed $z_0>1$. Choose an even $D$ of order
$n$ within the degree bound of Theorem~\ref{thm:C01} for this
larger profile. Put
\[
 b(Y)=\langle\1_{\{H\le D/2\}}\rangle,\qquad \widetilde L=L b.
\]
By Markov's inequality, $\E_Q|L-\widetilde L|=\E_P(1-b)=o(1)$.

Write $A(z)=\E_{\rm pr}e_D(z^2H)$ for the squared degree-$D$
advantage at precision $z^2W$. By~\eqref{C01:exact} it is a
polynomial with nonnegative coefficients, so $A(z)\le A(z_0)=O(1)$
for $0\le z\le z_0$. We apply
Bandeira et al.~\cite[Remark~1.6, Theorem~2.5 and Corollary~2.6]{BAH}
at amplitude one with signal vector $(\sqrt{w_{ij}}x_i x_j)_{i\le j}$. It has all
moments and the inner product of two copies is $H$. For the exponential comparison see also
\cite[Lemma~5.7]{BAH}. Their prior cutoff $\delta_D$ satisfies $\Pp_{\rm pr}(|H|>\delta_D)\le e^{-D}$.
Thus for each fixed $1<z\le z_0$, using $b^2\le b$
and~\eqref{C12:change},
\[
 \E_Q\widetilde L^2
 \le \E_{\rm pr}[e^H\1_{\{H\le D/2\}}]
 \le \E_{\rm pr}[e^H\1_{\{|H|\le\delta_D\}}]+e^{-D/2}
 \le A(z)+o(1).
\]
To remove the increase in amplitude, use convexity to bound
$A(z)-A(1)\le(z-1)A(z_0)/(z_0-1)$. Taking the limit superior of
$\E_Q\widetilde L^2-A(1)$ and then letting $z\downarrow1$, we
obtain by~\eqref{C01:det} with $\Sigma=I$
\begin{equation}\label{C12:trunc}
 \E_Q\widetilde L^2\le A(1)+o(1)
 =\det(I-W-\diag(w_{11},\ldots,w_{nn}))^{-1/2}+o(1)=O(1).
\end{equation}
Consequently for every event $E$,
\[
 P(E)\le o(1)+O(1)\sqrt{Q(E)},
\]
which proves contiguity.

\subsection{Comparison with the uniform signs}

For constant off-diagonal precision and no diagonal observations,
El Alaoui, Krzakala and Jordan~\cite[Theorem~2 and Corollary~3]{EKJDet}
obtain mutual contiguity below the reconstruction threshold.
Identical limiting laws under $Q$ would still leave open how
close two likelihood ratios are on the same observation.

For constant precision on a complete bipartite graph, our total
variation conclusion follows when both priors satisfy the hypotheses
of Banerjee and Ma~\cite[Theorem~1, (10)]{BMa}. The same sum of
cycle statistics approximates both log likelihood ratios in
$Q$-probability, and contiguity gives uniform integrability of the
likelihood ratios.

For a general profile, let $L_{\pm}=dP_{\pm}/dQ$. We kept the
determinant in~\eqref{C12:trunc} because it equals $\E_Q L_{\pm}^2$
up to $o(1)$ by part~2 of Theorem~\ref{thm:C01}. Indeed, the
product of two independent uniform signs is a uniform sign, so
we can use the identity matrix in~\eqref{C01:proxy}. Thus
$\E_Q\widetilde L^2\le\E_Q L_{\pm}^2+o(1)$. To show that the
two functions are close, we will compare their inner products
with the first few terms of the Hermite expansion of $L_{\pm}$.

Write $S_d$ for the orthogonal projection of $L_{\pm}$ onto
polynomials of degree at most $d$ in $L^2(Q)$. For each fixed $d$,
\[
 \E_P S_d=\E_{x,\sigma} e_d(H(x,\sigma))=\E_Q S_d^2+o(1),
\]
where $x$ has the original prior and $\sigma$ consists of independent
uniform signs independent of $x$. The first equality follows from
\eqref{C01:exact} with one copy from each law, or directly from
\cite[Proposition~2.3]{BAH} by averaging the two shifts. For the second,
the products $x_i\sigma_i$ are independent, centered and have unit
variance, so the fixed moment calculation~\eqref{C01:fixed} gives
the same answer as with two sign vectors.

To replace $L$ by $\widetilde L$ in this inner product we need
to control $S_d$ on the part we discarded. We claim that
$\E_P S_d^2=O_d(1)$. Write $\mu(u)=(\sqrt{w_{ij}}u_i u_j)_{i\le j}$.
By the Hermite generating function $S_d$ is the sum of the
coefficients through degree $d$ in
\[
 \E_\sigma\exp\big(z\langle\mu(\sigma),Y\rangle
                       -z^2\|\mu(\sigma)\|^2/2\big).
\]
For the second copy use an independent sign vector $\sigma'$ and a
variable $z'$. Averaging the product under planting integrates out
the Gaussian noises and leaves
\[
 \E_{x,\sigma,\sigma'}\exp\big(zH(x,\sigma)+z'H(x,\sigma')
                                     +zz'H(\sigma,\sigma')\big).
\]
The sum of the coefficients through degree $d$ in each variable is
$\E_P S_d^2$. Each coefficient in this sum is bounded by
H\"older's inequality and the fixed even moment bounds
from~\eqref{C01:fixed}.

Hence $\E_Q[\widetilde L S_d]=\E_P S_d+o(1)$ by Cauchy--Schwarz
and $\E_P(1-b)=o(1)$. Expanding the square gives
\[
 \|\widetilde L-S_d\|_{L^2(Q)}^2
 \le \|L_{\pm}-S_d\|_{L^2(Q)}^2+o(1).
\]
The right-hand side tends to zero on taking first the limit superior
in $n$ and then $d\to\infty$. Indeed, by~\eqref{C01:exact},
increasing the precisions for the signs by the factor $z_0^2$
chosen above multiplies the squared norm at degree $j$ by $z_0^{2j}$.
The full second moment stays bounded by part~2 of
Theorem~\ref{thm:C01}, so the original squared norm above degree
$d$ is $O(z_0^{-2d})$. The triangle inequality in $L^1(Q)$,
including the $o(1)$ lost in replacing $L$ by $\widetilde L$, now
gives $\TV(P,P_{\pm})=o(1)$ and completes the proof.

%% file: C18.tex
\subsection{Separating the statistical and polynomial thresholds}\label{sec:C18}

In the bounded i.i.d.\ setting of Theorem~\ref{thm:C12}, suppose
$\tau_n\to\tau$ and $b_n=\lambda_{\max}(\Phi)/n\to b>0$. Write $t_{\rm sp}=1/b$.
Our statistical criterion requires a fixed margin. The test at the
spectral threshold requires none.

\begin{corollary}\label{thm:C18}
We have $0<\tau\le t_{\rm sp}$. For each fixed $t\ge0$ the following hold.
\begin{enumerate}
\item If $t<\tau$, strong detection is impossible and $R_\infty=o(1)$.
If $t>\tau$, both strong detection and weak recovery are possible.
\item If $t<t_{\rm sp}$, for some $c>0$ no polynomial of degree at
most $cn$ strongly separates, and $R_{\lfloor cn\rfloor}=O(1/n)$.
\item If $t\ge t_{\rm sp}$, strong separation is possible in polynomial
time within every diverging degree budget. If $t>t_{\rm sp}$, weak
recovery is also possible in polynomial time in degree $O(\log n)$.
\end{enumerate}
\end{corollary}

\begin{proof}
Since $E_\Phi(q)\le B\sum_i q_i^2/n$, \eqref{C12:cost} and
\eqref{C12:spectral} give $c_0/B\le\tau\le t_{\rm sp}$.
Part~1 follows from Theorem~\ref{thm:C12}.

Here $\|W\|_{\op}\to tb$, and doubling or removing the diagonal
costs $O(1/n)$ in operator norm. For $tb<1$, apply part~1 of
Theorem~\ref{thm:C01} and Theorem~\ref{thm:C11} with singleton
clusters. Indeed, $\Sigma=I$ and $\sum_{j\ge0}\|W\|_{\op}^j=O(1)$.
For $tb\ge1$, Theorem~\ref{thm:C02} applies since deleting boundedly
many vertices costs $O(n^{-1/2})$ in Frobenius norm.
For $tb>1$, Corollary~\ref{thm:C17} gives
an estimator using $O(n^3\log n)$ operations and comparisons.
\end{proof}

Thus throughout $\tau<t<t_{\rm sp}$ the two tasks are possible
but the polynomial bounds of part~2 apply. See Figure~\ref{fig:phase}.
At $t=\tau<t_{\rm sp}$ our statistical criterion is inconclusive.
At $t=t_{\rm sp}$ we leave polynomial recovery open in general.
For uniform signs even the unrestricted gain vanishes there by
Theorem~\ref{thm:C03}.
\input{phase.tex}

%% file: phase.tex
\begin{figure}[!htbp]
\centering
\begingroup
\definecolor{rust}{HTML}{93421D}
\definecolor{pine}{HTML}{1B645A}
\begin{tikzpicture}[x=1pt,y=1pt,every node/.style={align=center,font=\small,inner sep=1pt}]
\fill[note!9] (6,43) rectangle (128,126);
\fill[rust!10] (128,43) rectangle (315,126);
\fill[pine!10] (315,43) rectangle (438,126);
\draw[note,thick,->] (6,43)--(447,43)node[below]{$t$};
\draw[note,densely dashed,thick] (128,39)--(128,131);
\draw[ink,thick] (315,39)--(315,131);
\node[note] at (67,108) {\textbf{Impossible}};
\node[rust] at (221,108) {\textbf{Gap for polynomials}};
\node[pine] at (376,108) {\textbf{Efficient}};
\node at (67,74) {No strong detection\\$R_\infty\to0$};
\node at (221,74) {Both tasks possible\\No strong separation\\$R_{\lfloor cn\rfloor}=O(1/n)$};
\node at (376,74) {Both tasks in\\degree $O(\log n)$};
\node[below] at (6,35) {$0$};
\node[below] at (128,35) {$\tau$};
\node[below] at (315,35) {$t_{\rm sp}$};
\node[note] at (125,5) {Boundary unresolved};
\node[ink] at (326,5) {Efficient test, unrestricted recovery};
\end{tikzpicture}
\endgroup
\caption{\textbf{A fixed bounded i.i.d.\ prior with $\tau<t_{\rm sp}$.}
In Corollary~\ref{thm:C18}, the tasks are strong detection and weak
recovery. In the middle interval the lower bounds refer to polynomials
of degree at most $cn$ for sufficiently small $c>0$. At $t_{\rm sp}$
we leave polynomial recovery open. When $\tau=t_{\rm sp}$ the middle
interval disappears and we still obtain efficient strong detection at
the common boundary.}
\label{fig:phase}
\end{figure}

%% file: C16.tex
\subsection{When two densest sets tie}\label{sec:C16}

We return to the sparse Rademacher prior, with probabilities $1-p,p/2,p/2$
at $0,1/\sqrt p,-1/\sqrt p$. Recall that restricting
\eqref{C12:threshold} to indicators gives the bound $4H(X)/d(\Phi)$,
where
\begin{equation}\label{C07:density}
 d(\Phi)=\max_{\varnothing\ne S\subseteq[n]}
          \frac{\sum_{i,j\in S}\Phi_{ij}}{n|S|}.
\end{equation}
At small $p$ this restriction costs little to first order. To see
what it costs to the next order, we will have to distinguish between
different ways in which two sets can attain the maximum.

Suppose there are $k$ groups of limiting proportions $\alpha_a>0$,
with fixed precisions $K_{ab}\ge0$ between groups, $K=K^\top$.
Write $\overline{u}=\sum_a\alpha_a u_a$ and similarly for functions
applied coordinatewise. For $u\in[0,1]^k$ put
\[
 E(u)=\sum_{a,b}\alpha_a\alpha_b K_{ab}u_a u_b,\qquad
 d=\max_{\varnothing\ne S\subseteq[k]}\frac{E(\1_S)}{\overline{\1_S}},
 \qquad \tau_p=\inf_{E(u)>0}\frac{4\overline{J(u)}}{E(u)}.
\]
Assume $d>0$. Then $d(\Phi)\to d$ and $\tau_n\to\tau_p$ at fixed $p$.
Indeed, with the current proportions we can average within groups
in~\eqref{C12:threshold} by convexity of $J$. For the density, take
$u_a$ to be the fraction selected in group $a$. By~\eqref{C16:layer}
below, applied with the current proportions, a union of whole groups
attains the maximum. Finally, replacing the proportions by their
limits changes all nonnegative sums in the ratios by factors $1+o(1)$.

Let $\varphi,F$ be the standard normal density and distribution function,
and put $b(v)=\varphi(F^{-1}(v))$ for $0<v<1$, with $b(0)=b(1)=0$.

\begin{theorem}\label{thm:C16}
Let $\mathcal D=\{u\in[0,1]^k:E(u)=d\bar u>0\}$. As $p\downarrow0$,
with $\ell=\log(1/p)$,
\[
 \frac{\tau_p d}{4p\ell}
 =1-\sqrt{\frac{2}{\ell}}\max_{u\in\mathcal D}
       \frac{\overline{b(u)}}{\bar u}+o(\ell^{-1/2}).
\]
The maximum is positive exactly when there are two nonempty densest
sets of groups $S\subsetneq T$ with $K_{ab}=0$ for all $a,b\in T\setminus S$.
\end{theorem}

Here we first take the large dimension limit in
Theorem~\ref{thm:C12}. The same leading scale $4p\ell/d$ occurs in
the simultaneous limit of Section~\ref{sec:C14}.
The correction above concerns the
iterated limit only. In the homogeneous model with GOE noise and
exactly $pn$ active indices, the strong detection bounds of Perry, Wein and
Bandeira~\cite[Theorem~1.6]{PWB} already give $4p\ell+O(p)$ in
squared strength.

\begin{proof}
Use the level set argument of Charikar~\cite[proof of Lemma~2]{Charikar}
with vertex costs $\alpha_a$, edge weights $2\alpha_a\alpha_b K_{ab}$
for $a<b$, and loops of weight $\alpha_a^2 K_{aa}$ counted once.
For $S_z=\{a:u_a\ge z\}$, comparing products with minima gives
\begin{equation}\label{C16:layer}
 E(u)\le\sum_{a,b}\alpha_a\alpha_b K_{ab}\min(u_a,u_b)
 =\int_0^1 E(\1_{S_z})\,dz\le d\bar u.
\end{equation}
Each distinct nonempty level set for $z>0$ persists on an interval of
positive length, so equality in the last step requires each to be
densest. In the first step the only strict comparisons occur when
both coordinates lie in $(0,1)$ and their precision is positive,
including when $a=b$. Thus if $u\in\mathcal D$
has a fractional coordinate, the sets where $u_a=1$ and where $u_a>0$
give the asserted pair. The first is nonempty since otherwise $E(u)=0$.
Conversely, interpolating between the two indicators gives equality
throughout~\eqref{C16:layer}. This proves the criterion.

\paragraph{The cost of a fractional coordinate.}
We claim, uniformly for $0\le v\le1$, that
\begin{equation}\label{C16:scalar}
 J(v)/p=\ell v-\sqrt{2\ell}\,b(v)+O(1).
\end{equation}
For fixed $0<v<1$ the leading term follows from Luneau, Barbier
and Macris~\cite[Appendix~I, Lemmas~15 and~16]{LBM}. With
$\rho_n=p$, $\gamma=1$ and a single nonzero magnitude one with
equally likely signs, their supremum in (206) is $J(v)/(p\ell)$.
For standardized Bernoulli inputs, Reeves, Xu and
Zadik~\cite[Lemma~8, (37)]{RXZ} give a Gaussian approximation to the
scalar estimation error. Here we need an error of order $p$ in the
cost after taking the supremum, uniformly up to both endpoints.

Write $X=BS/\sqrt p$ with independent $B\sim\mathrm{Bernoulli}(p)$
and uniform sign $S$. At strength $2ph$ the scalar observation is
$Y=\sqrt{2h}BS+Z$. Revealing $S$ increases the divergence from
standard noise, averaged over $S$, by
$I(S;Y)\le I(S;Y,B)\le p\log 2$. Given $S$, multiplying $Y$ by $S$
gives the unsigned channel. We can therefore use the Bernoulli formula of Barbier, Macris and Rush~\cite[Appendix~F,
display preceding (53)]{BMR}, with $\rho=p$ and $\lambda q=2h$.
The contribution at $B=0$ is between $\log(1-p)$ and zero by
Jensen's inequality. Hence for $A=h-\ell+\sqrt{2h}Z$, uniformly in $h\ge0$,
\[
 \frac{\psi(2ph)}p
 =\E\log(1-p+e^A)+O(1)
 =\E A_++O(1),
\]
since $|\log(1-p+e^x)-x_+|\le\log 2$ for $p\le1/2$.

We can replace $\sqrt{2h}$ by $\sqrt{2\ell}$ here at bounded cost,
even far from $h=\ell$. Indeed the derivative of $\E(a+\sigma Z)_+$
in $\sigma>0$ is $\varphi(a/\sigma)$. With
$z=|h-\ell|/\sqrt{2\max(h,\ell)}$, the error is at most
$|\sqrt{2h}-\sqrt{2\ell}|\varphi(z)\le2z\varphi(z)$.
Thus up to $O(1)$ we maximize
$hv-\E(h-\ell+\sqrt{2\ell}Z)_+$ over $h\ge0$.
Allowing negative $h$ gains at most $\E(-\ell+\sqrt{2\ell}Z)_+=O(1)$
by comparison to $h=0$. The unrestricted maximum for $0<v<1$ occurs
at $h=\ell+\sqrt{2\ell}F^{-1}(v)$. Integration gives~\eqref{C16:scalar},
with the endpoint suprema obtained as $h\to\pm\infty$.

\paragraph{Keeping the denominator away from zero.}
The additive error in~\eqref{C16:scalar} could be large after division
by $E(u)$. To handle very small coordinates put $v_0=p^{1/4}$ and
$w=\min(1,v/v_0)$. At $s=p\ell w/2$ the scalar divergence is at most
the scalar $\chi^2$-divergence, which by Gaussian integration equals
$\E e^{sXX'}-1=p^2(\cosh(s/p)-1)$ for an independent copy $X'$.
The power series bounds this by $p^2w^2(\cosh(\ell/2)-1)\le p^{3/2}w^2$.
Testing this $s$ in~\eqref{C12:scalar} gives
$J(v)\ge p\ell wv/8$ for small $p$, since $v\ge v_0w$.

Write $a=\max_i u_i$, $\alpha_*=\min_i\alpha_i$ and $M=\max_{i,j}K_{ij}$.
The indicator trial gives $\tau_p\le4H(X)/d<8p\ell/d$ for small $p$.
Every competitor of ratio at most $8p\ell/d$ satisfies
\[
 \frac{\alpha_* a^2}{8\max(a,v_0)}
 \le\frac{\overline{J(u)}}{p\ell}
 \le\frac{2E(u)}{d}\le\frac{2Ma^2}{d}.
\]
Thus $a$, and then $E(u)$, are bounded away from zero. We can minimize
on a fixed compact set $E(u)\ge c>0$ containing $\mathcal D$, since
on $\mathcal D$ we have $d\bar u=E(u)\le M\bar u^2$.

On this set the objective for $\tau_p/(4p\ell)$ is uniformly
\[
 \frac{\bar u}{E(u)}
 -\sqrt{\frac{2}{\ell}}\,\frac{\overline{b(u)}}{E(u)}
 +O(\ell^{-1}).
\]
The first term has minimum $1/d$ exactly on $\mathcal D$, so every
limit point of minimizers belongs to $\mathcal D$. By continuity, the
coefficient subtracted is therefore at most its maximum on $\mathcal D$
plus $o(1)$. Testing a point attaining this maximum gives the reverse
bound.
\end{proof}

For example, take two equal groups and
$K=\left(\begin{smallmatrix}2&1\\1&0\end{smallmatrix}\right)$.
Then $E(u)=u_1\bar u$, $d=1$, and $\mathcal D=\{(1,v):0\le v\le1\}$.
The coefficient in the maximum of Theorem~\ref{thm:C16} is
$\max_v b(v)/(1+v)>0$. Giving every vertex in the second
group the same fractional value improves on both indicator trials
for small $p$.

We can even keep the spectrum and density fixed while changing this
correction. Take a second array with proportions $4/5,1/5$ and
\[
 K'=\begin{pmatrix}1/2&7/4\\7/4&3\end{pmatrix}.
\]
The two one-group densities are now $2/5$ and $3/5$, and the whole set
has density one. Thus $d=1$ again and the correction vanishes. On the
orthonormal group indicators, $\Phi/n$ acts in our two examples by
\[
 \begin{pmatrix}1&1/2\\1/2&0\end{pmatrix}
 \qquad\text{and}\qquad
 \begin{pmatrix}2/5&7/10\\7/10&3/5\end{pmatrix}.
\]
Both have trace one and determinant $-1/4$, and $\Phi$ vanishes on the
orthogonal complement. The statistical thresholds therefore differ
for every sufficiently small fixed $p$ despite identical spectra,
identical density and identical average precision.

%% file: C07.tex
\section{What the spectrum misses for an i.i.d.\ sparse spike}\label{sec:C07}

Suppose we know the eigenvalues of the precision profile, its leading
eigenvector, the total precision incident to each vertex, and even the
list of all precisions, though without knowing which pair of vertices
each belongs to. We will see that this information can leave the
statistical thresholds for detection and recovery undetermined by an
arbitrarily large factor. The statistician in either experiment is
given the entire profile. It is only in trying to predict the difficulty
of the problem that we imagine having access to less information.

We keep the prior the same in both experiments. As in
\cite[Section~1.4.2]{DK}, take $x_1,\ldots,x_n$ i.i.d.\ with law
\[
   (1-p)\delta_0+\frac p2\big(\delta_{-1/\sqrt p}+\delta_{1/\sqrt p}\big),
\]
where $p$ is small but constant as $n\to\infty$. We use the Gaussian
observations of~\eqref{eq:model}, with $W=t\Phi/n$.

\begin{theorem}\label{thm:C07}
For every $M\ge 1$ there are constants $p\in(0,1)$,
$t_0=64p\log(1/p)$ and $c>0$, and two sequences of positive
semidefinite block profiles $A,B$ on the same sequence of vertex sets,
with the following properties. Their entries are bounded above and
bounded away from zero uniformly in $n$.
\begin{enumerate}
\item The matrices $A/n$ and $B/n$ have the same spectrum, with simple
top eigenvalue $2$ and the same positive unit eigenvector. For every
integer $j\ge 1$, $A^j$ and $B^j$ have identical diagonals, identical
row sums at each vertex, and the same multiset of upper triangular
entries.
\item For $\Phi=A$ at $t=t_0$, strong detection and weak recovery are
possible. For $\Phi=B$ even at $t=Mt_0$, strong detection is impossible
and $R_\infty=o(1)$.
\item For either profile throughout $t_0\le t\le Mt_0$, polynomials of
degree $D\le cn$ cannot strongly separate, and $R_D=O(1/n)$.
\end{enumerate}
\end{theorem}

Thus in this whole interval there is a gap for $A$, both for strong
separation and for estimation in squared loss. For $B$ there is a
statistical impossibility result over that same interval. The factor
$M$ compares values of $t=\beta^2$. The polynomial lower bounds concern
the stated criteria and give no lower bound for arbitrary tests
obtained by thresholding polynomials.

\subsection{Two ways to group the same vertices}

For a positive semidefinite profile, $d(\Phi)$ in~\eqref{C07:density}
is the largest Rayleigh quotient of $\Phi/n$ over indicators.
Restricting to indicators can cost a great deal even in rank one.
In the example of Bilu and Linial~\cite[preprint, p.~12]{BL} and
Lev~\cite[Section~1.3]{Lev}, the matrix $hh^\top$ with $h_i=i^{-1/2}$
has norm of order $\log n$ and indicator quotients bounded by four.
Bollob\'as and Nikiforov~\cite[Section~2.2, proof of Theorem~5]{BN}
use the same rank-one block to compare discrepancy to the second
eigenvalue.

We will use a dyadic version of these weights. There is an immediate
obstacle to using just one rank-one matrix. Its leading eigenvalue and
eigenvector determine the whole matrix. Instead we will distribute
the same weights among several groups in two different ways. In one
grouping many of the largest weights will be together, while in the
other they will be spread out.

Fix an odd integer $s>160M$ and let $m=s^2+1$. We will use $m$
groups. Consider two lists $H,T$ of weights, allowing for the moment
rational multiplicities, to be made integral by a common scaling.
In $T$ put $4^\ell/s$ copies of $2^{-\ell}$ for each $1\le \ell\le s$.
The sum of the weights and the sum of their squares are respectively
\[
 b=\frac{2^{s+1}-2}{s},\qquad 1.
\]
For $H$ we want these same two sums, but much of the squared weight on
vertices with weight $1$. Take
\[
 \gamma=\frac{2^s-b}{2^s-1},\qquad
 H=\big\{\gamma\text{ copies of }1,\quad
          (1-\gamma)4^s\text{ copies of }2^{-s}\big\}.
\]
Indeed $\gamma+(1-\gamma)2^s=b$, the sum of the squares is $1$, and
$1/2<\gamma<1$. The lists need not have the same length.

For $1\le g\le m$, give group $g$ the list
$K(f_g H+(1-f_g)T)$, where addition and scaling act on multiplicities.
Here $K$ tends to infinity through multiples of a fixed integer clearing
all denominators. Our two choices are
\[
\begin{array}{ccl}
 A & \quad & f_1=1,\qquad f_2=\cdots=f_m=1/s,\\[2pt]
 B & & f_1=\cdots=f_{m/2}=2s/m,\qquad
      f_{m/2+1}=\cdots=f_m=2/m.
\end{array}
\]
The point of these particular numbers is that in both cases
\begin{equation}\label{C07:two-moments}
        \sum_g f_g=s+1,\qquad \sum_g f_g^2=2.
\end{equation}
By the first identity, the combined list of weights is the same.
Label the vertices so that a vertex $i$ has the same weight $h_i$
in either case. The total number of vertices $n$ is a fixed positive
multiple of $K$. Write $g(i)$ for the group containing $i$, which may
differ between the two cases. For definiteness, label by decreasing
weight, and assign the vertices of each weight to the groups in order
of their indices until the prescribed multiplicities are reached.

With $J_k$ the $k\times k$ all-ones matrix, set
\[
 U_{ig}=h_i\mathbf 1_{\{g(i)=g\}},\qquad
 C=I_m+J_m/m,\qquad
 \frac{\Phi}{n}=\frac{1}{K}UCU^\top .
\]
In other words, $\Phi_{ij}/n$ is $h_i h_j/K$ times
$\mathbf 1_{\{g(i)=g(j)\}}+1/m$. The second term makes every entry
positive. Since $2^{-s}\le h_i\le 1$ and $n/K$ is constant, this
gives the claimed bounds on the entries of $\Phi$. Each group has total
weight $Kb$ and squared weight $K$, so
\[
 U^\top U=K I_m,\qquad U^\top\mathbf 1_n=Kb\mathbf 1_m.
\]
Thus the nonzero eigenvalues of $\Phi/n$ are those of $C$, namely $2$
once and $1$ with multiplicity $m-1$. Its positive unit eigenvector is
$h/\sqrt{mK}$. Moreover
\[
  (\Phi/n)^j = \frac{1}{K}U
        \left(I_m+\frac{2^j-1}{m}J_m\right) U^\top .
\]
This gives identical diagonal entries and row sums at each vertex.
For the multiset assertion, fix a pair of weights $u,v$. The number
of ordered pairs of vertices with these weights and in the same group
is a sum over $g$ of the number of copies of $u$ times the number of
copies of $v$ in group $g$. Each factor is affine in $f_g$, so the
sum is the same by \eqref{C07:two-moments}. The number in different
groups therefore agrees as well. This proves equality of the multisets
for the entire matrix in the last display, and hence also for the upper
triangle by symmetry and equality of diagonals.

In $A$ the $\gamma K$ vertices of unit weight in the first group give
$d(A)\ge\gamma(1+1/m)>1/2$. In $B$, fix a set $S$ and consider first
the vertices of $S$ in one group $g$. For the part coming from $H$,
the square of the sum of the selected weights is at most $Kf_g$
times the number selected, by Cauchy--Schwarz. For the part from $T$,
let $a_\ell$ count the selected weights equal to $2^{-\ell}$. Since
$0\le a_\ell\le (K/s)4^\ell$, Bilu and Linial~\cite[Lemma~5.2]{BL}
with $N=K/s$, $t=s$ and $a_0=0$ give
\[
 \left(\sum_{\ell=1}^s a_\ell 2^{-\ell}\right)^2
 \le \frac{3K}{s}\sum_{\ell=1}^s a_\ell .
\]
Combining the two estimates by Cauchy--Schwarz, the squared sum in
group $g$ is at most $K(f_g+3/s)$ times the number selected there.
Since $\|C\|_{\op}=2$ and $\max_g f_g=2s/m<2/s$, we obtain
\[
 \frac{\1_S^\top B\1_S}{n}
 \le \frac{2}{K}\|U^\top\1_S\|^2
 \le 2\big(\max_g f_g+3/s\big)|S|\le\frac{10}{s}|S|.
\]
Thus $d(B)\le 10/s$.

\subsection{Comparing the thresholds}

For the purpose of applying Theorems~\ref{thm:C12} and~\ref{thm:C16},
partition the vertices into cells according to \emph{both} group and
weight. Every nonempty cell has a fixed positive proportion and the
precision on each pair of cells is fixed, including on the diagonal.
Thus $d(\Phi)$ is independent of $n$ and $\tau_n$ of~\eqref{C12:threshold}
equals the finite-dimensional threshold $\tau_p(\Phi)$, by averaging
within cells as in Section~\ref{sec:C16}. All the precisions are
strictly positive, so the correction term in Theorem~\ref{thm:C16}
vanishes. In particular, for either of our two fixed profiles, writing
$L=\log(1/p)$, we have
\[
 \tau_p(\Phi)=(1+o(1))\frac{4pL}{d(\Phi)}
 \qquad (p\downarrow0).
\]
We use this limit only to choose a fixed $p$. Indeed,
\[
 \frac{4}{d(A)}<8<64,\qquad
 \frac{4}{d(B)}\ge\frac{2s}{5}>64M.
\]
Thus for sufficiently small fixed $p$, $\tau_p(A)<t_0$ and
$\tau_p(B)>Mt_0$ with positive slack independent of $n$.
Theorem~\ref{thm:C12} proves the statistical assertions throughout
the interval.

In fact, in $A$ it suffices to observe just the $q=\gamma K$
unit-weight vertices in the first group. On these vertices
$w_{ij}=t(1+1/m)/K=t\gamma(1+1/m)/q$, so the profile in dimension
$q$ is constant. The indicator bound in
Section~\ref{sec:C12} puts its threshold at most
$4H(X)/[\gamma(1+1/m)]<t_0$ for small $p$. Thus the same theorem
applies on this cell alone. Extending its estimate by zero multiplies
the normalized gain by $(q/n)^2$, a fixed positive constant.

\paragraph{What polynomials see.}
Take $p$ small enough also to have $2Mt_0<1$. For both profiles,
$\|W\|_{\op}=2t$ and the entries of $W$ are $O(1/n)$. With singleton
clusters the spike coordinates are centered, bounded and of variance
one. Thus $\Sigma=I$ in~\eqref{C01:matrices} and the extra diagonal
in that formula changes the norm by $O(1/n)$. Since the prior
is symmetric, the estimate on p.~39 of~\cite{DK} already rules out
strong separation through degree $cn$ for some $c>0$, as explained
in Section~\ref{sec:C01}.
Decreasing $c$ if needed, Theorem~\ref{thm:C11} gives
\[
 R_D=\frac1{n^2}\sum_{j=0}^D t^j\1^\top(\Phi/n)^j\1+O(n^{-2})
 \le \frac{1}{n(1-2Mt_0)}+O(n^{-2}).
\]
In fact the displayed sum is identical in the two experiments at each
$t$ and each such degree, by the row-sum identities. This completes
the proof of Theorem~\ref{thm:C07}.

%% file: C14.tex
\section{The statistical threshold for rounded observations}\label{sec:C14}

We now let the sparsity decrease with $n$. To compare statistical and
computational limits in Section~\ref{sec:C15}, we need the statistical
threshold for the very same rounded observations given to the algorithm.

Take a fixed number of cells of fixed positive proportions, with fixed
positive precisions on pairs of cells, including the diagonal. Let $n$
range over sizes realizing these proportions. The density $d=d(\Phi)$
of~\eqref{C07:density} is constant in $n$, since a union of cells
attains the maximum by the argument of Section~\ref{sec:C16}. Put
\[
 k=\lfloor n^a\rfloor,\qquad p=k/n,\qquad L=\log(1/p),\qquad t=\gamma pL
\]
for fixed rational $0<a<1$ and fixed $\gamma>0$. In~\eqref{eq:model}
take $x=s/\sqrt p$, where $s$ has independent uniform signs on a
support $J$ and is zero elsewhere. Include each vertex in $J$
independently with probability $p$, or take $J$ uniform of size $k$.
In either case the mean on the upper triangle given $s$ and the
normalized recovery target are
\[
 \mu_{ij}=\sqrt{\gamma L\Phi_{ij}/k}\,s_i s_j,\qquad U=G/n=ss^\top/k.
\]

For comparison, at unit precision Barbier, Macris and
Rush~\cite[Theorem~1 and Corollary~1]{BMR} treat independent
support without the diagonal. Their parameters are $\rho=p$ and
$\lambda=\gamma L/p$. Their information and estimation bounds apply
for $a>5/6$ and $a>12/13$, respectively. For exactly $k$ nonzero
entries, Niles-Weed and Zadik~\cite[Section~2.3 and Theorem~3]{NWZ}
give the recovery transition for the ordered Gaussian tensor of order
two. With their amplitude parameter $\sqrt\gamma/2$, adding the two
orders of each off-diagonal entry and dividing by $\sqrt2$ gives our
observation. The differences are pure noise. We can simulate their
diagonal by adding independent standard Gaussian noise to ours and dividing by
$\sqrt2$. Thus their vanishing risk above threshold applies directly
at unit precision before rounding.

\begin{theorem}\label{thm:C14}
For either support law, clip each observation to $[-n,n]$ and round
to the nearest multiple of $n^{-5}$. If $\gamma d>4$, strong detection
and weak recovery are possible. If $\gamma d<4$, then
$\TV(P,Q)=o(1)$ and $R_\infty=o(1)$. The same conclusions hold for
the original Gaussian observations.
\end{theorem}

\begin{proof}
We work first with the Gaussian observations. A search inside a
densest set ignores every observation with just one endpoint in
the set. Why can't we improve the threshold by using those observations?
In the converse we will have to bound the information from an
arbitrary intersection of two supports. The same density that guides
our search will control every such intersection.

\paragraph{The cost of a search.}
Suppose $\gamma d\ge4(1+\epsilon)$ with $0<\epsilon<1$.
Take a maximizing union of cells $S$ and put $q=|S|$, a fixed
positive fraction of $n$. For the corresponding search in the
homogeneous case see Banks et al.~\cite[Section~4.2.1]{BMV}.
Here even candidates of the same support size may have means of
different lengths, so we normalize each separately.

Enumerate all vectors in $\{0,\pm1\}^S$ having between $(1-b)pq$ and
$(1+b)pq$ nonzeros, for $0<b<\epsilon/8$. The logarithm of the list
size is at most
\[
 \log(2+2bpq)+(1+b)pq\log\frac{2e}{(1-b)p}
 \le (1+\epsilon/4)pqL
\]
for large $n$, by bounding $\binom qj2^j$ at each possible size $j$.
For each candidate use the corresponding mean of $Y$ on the upper
triangle in $S$, normalized to a unit vector. Maximize the inner
product of these directions with the observations on that triangle.

Under planting, the active count in each cell $C$ is
$(1+o_{\Pp}(1))p|C|$. This follows by Chebyshev's inequality since
the indicators have nonpositive pairwise covariances under either law.
Thus the true restriction is on the list with high probability. Its
mean vector has squared length
\[
 \frac{t}{2np^2}\left(
     \1_{J\cap S}^\top\Phi\1_{J\cap S}+\sum_{i\in J\cap S}\Phi_{ii}\right)
  =(1+o_{\Pp}(1))\,\frac{tdq}{2}.
\]
Indeed, in the quadratic form each pair of cells contributes its
precision times the product of the two active counts. The extra
diagonal sum is $O_{\Pp}(pq)$, negligible compared with $(pq)^2$.

By the Gaussian tail bound and a union bound, with high probability
all the noise scores are at most $\sqrt{2(1+\epsilon/2)pqL}$. The
noise score of the true candidate is a single standard normal given
the spike. Since $tdq/2\ge2(1+\epsilon)pqL$, the threshold
$\sqrt{2(1+3\epsilon/4)pqL}$ gives strong detection.

To see what we have learned about the spike, compare the winning
score with the largest noise score, as in Perry, Wein and
Bandeira~\cite[proof of Proposition~4.1]{PWB}. The precision weights
enter once more in converting this comparison to an estimate of $G$.
Let $u$ be the winning direction, extended by zero outside the
searched upper triangle, and put $F_{ij}=\sqrt{\Phi_{ij}}u_{ij}$.
With high probability under planting,
\[
   \sqrt{t/n}\,\langle F,G\rangle_F
       =\langle u,Y\rangle_F-\langle u,Z\rangle_F
       \ge c_\epsilon\sqrt{pqL}.
\]
Hence $\langle F,G\rangle_F/n$ is bounded below by a positive constant
on this event. Since $\|F\|_F^2\le\max_{ij}\Phi_{ij}$ and
$\|G\|_F/n=|J|/k$ has bounded second moment, the exceptional event
costs $o(1)$ in expectation. A sufficiently small constant times $nF$
therefore gives weak recovery.

\paragraph{The cost of a common support.}
Suppose $\gamma d\le4(1-\epsilon)$ with $0<\epsilon<1$,
and set $\alpha=\epsilon/8$.
For two independent spikes the second moment of the likelihood ratio
involves the exponential of the inner product of their means. If they
agree on a large set, this inner product may be nearly twice what
we can afford given the probability of such an agreement. Indeed,
multiplying two likelihood ratios adds their means. On
the set of agreement the resulting observation is typical of a
signal twice as large as the one we planted.

Banks et al.~\cite[Section~4.2.3, (44)--(46)]{BMV} control the
operator norm of the noise on the support. We check a signed sum
on each subset of the support, much as Butucea and
Ingster~\cite[(5.2) and Lemma~5.1]{BI} check sums on sufficiently
large subrectangles of a proposed submatrix.
Write $\mu_I$ for the mean vector set to zero outside
pairs in $I$. Call a support good if each cell $C$ has at most
$(1+\alpha)p|C|$ active vertices. For a good support require
\begin{equation}\label{C14:checks}
 \langle Y-\mu,\mu_I\rangle\le h\|\mu_I\|
       \quad\text{for every } I\subseteq J,\qquad h=3\sqrt k.
\end{equation}
Here and below vector norms are Euclidean. The support is good with
high probability. Given a good support and signs, at most $2^{2k}$
checks are required, each failing with probability at most
$\exp(-9k/2)$ under planting. Checking all subsets of the planted
support costs much less than searching for that support.

Let $\ell_x$ be the Gaussian likelihood ratio for fixed $x$, set
to zero unless the support is good and~\eqref{C14:checks} holds.
Thus $L_*=\E_x\ell_x$ satisfies $0\le L_*\le dP/dQ$ and
$\E_Q L_*=1-o(1)$. Take an independent copy $x'$ with support $J'$
and mean $\nu$. Write
\[
 I=J\cap J',\quad r=|I|,\quad B=\|\mu_I\|^2=\|\nu_I\|^2,\quad
 \rho=\langle\mu,\nu\rangle=\langle\mu_I,\nu_I\rangle\le B .
\]
Before truncation the product of the likelihood ratios is $e^\rho$
times the likelihood ratio for mean $\mu+\nu$, by completing the
square. Under this last law the left side of~\eqref{C14:checks} for
the particular $I$ above has mean $\rho$ and variance $B$. Keeping
just this check gives, for $B>0$,
\begin{equation}\label{C14:half}
 \E_Q[\ell_x\ell_{x'}]\le
 \exp\left(\rho-\frac{(\rho-h\sqrt B)_+^2}{2B}\right)
 \le \exp(B/2+h\sqrt B).
\end{equation}
The exponent is increasing up to $\rho=B$, where the last bound
follows by expansion if $\sqrt B>h$ and from $B\le h\sqrt B$ otherwise.
For $B=0$ the product expectation is at most one. The factor of two
saved in front of $B$ will give us the sharp constant.

\paragraph{Large intersections.}
Take $r\ge kp^\alpha$ and both supports good. Average $\1_I$
within each cell to obtain $w$. This preserves its sum and its
quadratic form. Since $w_i\le(1+\alpha)p$, the level set
bound~\eqref{C16:layer} applied to $w/((1+\alpha)p)$ gives
\begin{equation}\label{C14:layer}
 \1_I^\top\Phi\1_I=w^\top\Phi w\le nd(1+\alpha)p\sum_i w_i
 =(1+\alpha)kdr.
\end{equation}
With $A_0=\max_{ij}\Phi_{ij}$,
\[
 \frac B2
 =\frac{t}{4np^2}
  \left(\1_I^\top\Phi\1_I+\sum_{i\in I}\Phi_{ii}\right)
 \le \frac{\gamma Lr}{4}\big((1+\alpha)d+A_0/k\big).
\]
For the error in~\eqref{C14:half} we use a different bound,
$B\le A_0\gamma Lr^2/k$, giving $h\sqrt B=O(r\sqrt L)$ even near
the lower end of the range. Before truncation,
\[
  \Pp(r=j)\le\binom nj p^{2j}
     \le\exp\big\{-j[(1-\alpha)L-1]\big\},\qquad j\ge kp^\alpha,
\]
since any given $j$ vertices belong to one support with probability
at most $p^j$ under either law. For a uniform support this follows by
sampling without replacement, since $(k-i)/(n-i)\le p$ at each step
$i<k$. Now $(1-\alpha)-(1-\epsilon)(1+\alpha)\ge3\epsilon/4$.
Thus the contribution to $\E_Q L_*^2$ is at most
$\sum_{j\ge kp^\alpha}\exp(-\epsilon Lj/2)=o(1)$.

\paragraph{Small intersections.}
For $r<kp^\alpha$, discard all restrictions and average $e^\rho$
over the signs conditional on the supports. On $I$ let
$z_i=s_i s'_i$, independent uniform signs. Then
\[
 \rho=\tfrac12 z^\top Tz,\qquad
 T=\frac{\gamma L}{k}\big(\Phi_{II}+\diag(\Phi_{II})\big),\qquad
 \max\{\|T\|_F,\tr T\}\le 2A_0\gamma Lp^\alpha.
\]
Here $\diag$ retains only the diagonal. For $b=1,2$ we have
\[
 \E_z e^{b\rho}\le\det(I_r-bT)^{-1/2}\le\exp(O(Lp^\alpha)).
\]
Indeed replace signs individually by independent standard normals.
For fixed remaining coordinates the terms involving the current sign
$u$ have exponential $\exp(au^2/2+cu)$ with $0\le a<1$.
The sign average $e^{a/2}\cosh c\le e^{(a+c^2)/2}$ is at most the
Gaussian average $(1-a)^{-1/2}\exp(c^2/(2(1-a)))$. Since
$b\|T\|_F=o(1)$, Gaussian integration now gives
the determinant, and the trace and squared Frobenius norm bound its
logarithm by expanding $-\log(1-v)$ for $|v|\le1/2$.

Together these estimates give $\E_Q L_*^2\le1+o(1)$. Thus
$L_*\to1$ in $L^2(Q)$, and the discarded mass is $o(1)$, proving
the total variation assertion.

\paragraph{Recovery.}
The same calculation controls the posterior mean, with no further
observations. Set $M(Y)=\E_x[\ell_x(Y)U]$. Then
\[
 \E_Q\|M\|_F^2
 =\E_{x,x'}\left[\E_Q[\ell_x\ell_{x'}]\,
             \frac{(s^\top s')^2}{k^2}\right].
\]
On good supports the extra factor is at most four, so large
intersections still contribute $o(1)$. For small intersections,
Cauchy--Schwarz, the bound for $b=2$ and
$\E_z(\sum_{i\in I}z_i)^4\le3r^2$ bound the conditional contribution
by $O(r/k^2)=o(1)$. Without truncation $M$ would equal
$(dP/dQ)\E[U\mid Y]$. Restoring the discarded mass therefore gives
\[
 \E_P\|\E[U\mid Y]\|_F
 \le \E_Q\|M\|_F+\E[\|U\|_F\1_{\{\text{discarded}\}}]=o(1)
\]
by Cauchy--Schwarz. Since $|J|$ is binomial of mean $k$ or constant
$k$, we have $\E\|U\|_F^4=\E(|J|/k)^4=O(1)$. Jensen's inequality
gives the same bound for $V=\|\E[U\mid Y]\|_F$. Thus
$R_\infty=\E V^2\le(\E V)^{2/3}(\E V^4)^{1/3}=o(1)$.

\paragraph{Clipping and rounding.}
Every procedure on rounded data can be applied to the original data
by clipping and rounding them first. Thus the impossibility results carry over.
In the other direction, add independent uniform noise on
$[-\delta/2,\delta/2]$ to each rounded entry,
where $\delta=n^{-5}$. Without clipping this replaces a Gaussian density
by its average on each rounding cell. Integrating its derivative
bounds the $L^1$ error per entry by $\delta\int|\varphi'|$, where $\varphi$
is the standard normal density. Under either law all conditional
means are $O(\sqrt{L/k})=o(1)$ uniformly in $s$, so clipping costs
at most $O(n^2 e^{-(n-1)^2/2})$ in probability. Summing over entries
gives total variation error $O(n^{-3})$, even jointly with $s$.

This transfers any test. For recovery use the original posterior mean
of $G/n$. Both it and its target have Frobenius norm at most $n/k$,
so the change in squared risk is $O(n^{-3}(n/k)^2)=o(1)$.
We can fix the added noise to attain at most the average sum of
testing errors and average it out for estimation.
\end{proof}

%% file: C15.tex
\section{A conditional lower bound for polynomial time}\label{sec:C15}

We return to the i.i.d.\ spike of Section~\ref{sec:C14}. In a range
of sparsities one can give evidence for a gap even for algorithms
allowed to process the observations arbitrarily in polynomial time.
For this purpose we need a computational assumption, and we need to
say how the observations are given to the algorithm.

Fix a rational $0<a<2/3$ and write
\[
 k=\lfloor n^a\rfloor,\qquad p=k/n,\qquad L=\log(1/p),
 \qquad t=\gamma pL.
\]
Take $\gamma>0$ rational and a fixed positive block profile $\Phi$
with rational entries and rational block proportions. We let $n$
range over the multiples of a fixed common denominator. Write
$x=s/\sqrt p$, where independently $s_i$ is zero with probability
$1-p$ and otherwise a uniform sign. The planted means in the upper
triangle, including the diagonal, are
\[
 \sqrt{t\Phi_{ij}/n}\,x_ix_j
     = b_{ij}s_i s_j,\qquad b_{ij}=\sqrt{\gamma L\Phi_{ij}/k}.
\]
The null means are zero. Under either law we add independent standard
Gaussian noise, clip each entry to $[-n,n]$, and round to the nearest
multiple of $n^{-5}$. We count bit operations and allow random bits.
The parameters are public and the block assignment is computable
in polynomial time from $n$, as when each block occupies a
prescribed interval.

\begin{theorem}\label{thm:C15}
Choose a rational $\eta$ with
\[
          \frac{a}{2-a}<\eta<\min\{a,1/2\}.
\]
Assume that no randomized polynomial-time test has vanishing sum of
errors for distinguishing $G(N,1/2)$ from the same graph with all
edges on a uniform set of $K=\lfloor N^\eta\rfloor$ vertices set to
one. Then the following hold in the rounded experiment.
\begin{enumerate}
\item For every randomized polynomial-time test the absolute
difference of the two acceptance probabilities has limit inferior zero.
\item Weak recovery is impossible in randomized polynomial time.
More precisely, every such algorithm returning a rational matrix $F$
satisfies
\[
  \liminf_{n\to\infty}\frac{1}{n^2}
       \big(\E\|G\|_F^2-\E\|G-F\|_F^2\big)\le 0,
       \qquad G=xx^\top ,
\]
where expectations are under planting.
\end{enumerate}
\end{theorem}
\input{sparse-plane.tex}

In particular, when $\gamma d(\Phi)>4$ with fixed slack,
Theorem~\ref{thm:C14} gives strong detection and weak recovery on
these same data. The hypothesis above only rules out a consistent
test for planted clique. Correspondingly the theorem rules out a
gain bounded below at all sufficiently large admissible sizes.
It leaves open gains on a subsequence.

For instance, take the two profiles constructed in
Theorem~\ref{thm:C07}, with the rational proportions there and
$\gamma=64$. Their densities satisfy $4/d(A)<8<64<4/d(B)$.
For the first profile there is a conditional computational gap for
both tasks. For the second even the unrestricted procedures fail.
The two observations have the same sparsity law, and we use the
same clipping and rounding in both experiments. This comparison
keeps the profiles of Theorem~\ref{thm:C07} but changes the prior
with $n$.

How can we produce the prescribed i.i.d.\ support when we may
need many more active vertices than the clique contains?
Our starting point is the reduction of Brennan, Bresler and
Huleihel~\cite[Appendices~C and~D]{BBH}. We will make several copies
of each vertex. If we copied its measurements as well, the dependence
would be easy to see even under the null. Instead, one edge bit
will generate a whole vector of observations. The cost of doing so
depends on the squared norm of their joint mean.

\begin{proof}
We will simulate several independent repetitions of the experiment
from one graph, up to $o(1)$ in total variation under either hypothesis.
In each repetition we also simulate a second array $Y'$ to check an
estimate. It has fresh independent standard Gaussian noise and the same clipping and
rounding. Its means are zero under the null and $s_i s_j/\sqrt k$
under planting, with the same $s$ as in the first array.

\paragraph{Filling in the diagonal.}
Inject the $N$ vertices uniformly into $M=4N$ positions, keeping
their edge bits and filling all other pairs of distinct positions
with independent fair bits. Independently draw $H\sim\mathrm{Bin}(M,1/2)$.
Mark every injected position and choose $(H-N)_+$ more positions
uniformly among the others to mark.
Use the marks as the diagonal bits.

Let $T$ be the image of the clique, empty under the null. Conditional
on $T$, the off-diagonal bits are independent, forced to one within
$T$ and fair elsewhere, regardless of the remaining injection.
The marks outside $T$ are uniform given their number. Apply
\cite[Lemma~16]{BBH} with their
$(n,N,k,P,Q,\epsilon)=(N,M,K,1,1/2,1)$, permissible since
$M\ge3N$, $K\le N/4$ and $K^2/M=o(1)$. Their two count bounds
compare $\max(H,N)-|T|$ to $\mathrm{Bin}(M-|T|,1/2)$ with total
variation error $O(K/\sqrt M)+e^{-\Omega(N)}=o(1)$. Thus we may
work with independent bits conditional on $T$, including loops,
with exactly the pairs inside $T$ forced to one.

\paragraph{Obtaining independent activations.}
Take $n$ to be the largest admissible size at most $(M/K)^{1/(1-a)}$,
using integer power comparisons. Put $\ell=\lceil\log_2 n\rceil$ and
\[
 R=\ell^2,\qquad m=\left\lceil n\ell^4/M\right\rceil,\qquad D=Mm.
\]
As in step~3 of \cite[Figure~5]{BBH}, give each position $m$ copies
and randomly permute the $D$ labels. Under planting the copies of
$T$ occupy a uniform set of $Km$ labels. We retain just $h=Rn$
labels, in $R$ successive groups of size $n$, one per repetition.

Call a label active if it is a copy of a position in $T$. Under
planting we have sampled without replacement from $D$ labels with
active fraction $q=Km/D=K/M$. Since $h/D\le\ell^{-2}$,
Stam's inequality for two colors~\cite[(1)]{HM} bounds the relative
entropy of the retained activation indicators with respect to
$\mathrm{Bern}(q)^{\otimes h}$ by
\[
 \frac{h(h-1)}{2(D-1)(D-h+1)}=O(\ell^{-4}).
\]
This count bound applies to strings since both laws are uniform
given the count. Our target parameter is $p$. Writing
$z=(M/K)^{1/(1-a)}$, we have $q=z^{a-1}$ and $z-n=O(1)$ by the
fixed spacing of admissible sizes. Thus $|p-q|=O(1/n)$ including
the floor in $k$. Changing the reference product law from parameter
$q$ to $p$ adds the expected log ratio of the two product masses.
Since each marginal has parameter $q$, this is
$h\,\KL(\mathrm{Bern}(q)\|\mathrm{Bern}(p))
\le h(q-p)^2/(p(1-p))=O(R/k)=o(1)$.
By Pinsker's inequality the \emph{joint} error in total variation
tends to zero. Give all retained labels independent uniform signs,
including distinct copies of the same position.

\paragraph{Producing the measurements.}
For each unordered pair of positions, allowing equality, collect all
measurements between its copies within a group, in both arrays and
over all groups. Conditional on the permutation and signs, let $u$
be their vector of prescribed means if the pair is forced, using
the profile at the output indices. There are at most $2m^2$
coordinates, so for some $c>0$,
\[
 \|u\|^2\le C m^2\log n/k\le n^{-c}.
\]
Indeed $n=N^{(1-\eta)/(1-a)+o(1)}$ and
$m=n^{(a-\eta)/(1-\eta)+o(1)}$, and
$2(a-\eta)/(1-\eta)<a$ is precisely our lower bound on $\eta$.
Together with $K=o(\sqrt N)$ this explains the restriction $a<2/3$.
Compare the block size condition in \cite[Theorem~19]{BBH} for
fixed support size.

We use the multivariate rejection kernel of
\cite[Figure~4 and Lemma~11]{BBH} with input probabilities $1,1/2$
and $n$ trials. For earlier kernels see \cite[Figure~7]{BBH18} and
\cite[(19)--(20)]{MW}. To apply the lemma in the bit model we first
approximate the clipped, rounded laws of $\mathcal N(u,I)$ and
$\mathcal N(0,I)$ by product laws $P_*,Q_*$ with positive dyadic
masses. It matters here that some bins have exceedingly small
probability. We will need only absolute error bounds.

\paragraph{Finite precision.}
As in \cite[Section~4.2, Remark~5]{MW}, we use dyadic probabilities
for the auxiliary draws. For each of the $2n^6+1$ bins of a single
coordinate, integrate $e^{-(y-b)^2/2}$ for the prescribed shift $b$
over the bin intersected with $[-n,n]$. The omitted tails are
exponentially small since $b$ is bounded. Use a rectangular sum
of mesh at most $n^{-40}$, with absolute errors at most $n^{-40}$
in the shift and the exponential. Both first derivatives of the
integrand are bounded by one, so the total absolute error over all
bins is $O(n^{-39})$.

These operations take polynomial bit cost. For $L$ reduce the
argument of the logarithm by powers of two to $[1,2]$ and use the
geometrically convergent series for
$2\operatorname{arctanh}((z-1)/(z+1))=\log z$. Use bisection for
square roots, computing their arguments to $n^{-90}$ accuracy.
For nonpositive arguments of magnitude $O(n^2)$ the exponential
series to degree $C n^2$ suffices by the factorial remainder bound
for a large enough constant $C$. All sums involve polynomially many rationals of
polynomial bit length. The normalizers are bounded below.
After clipping negative approximations to zero and
normalizing, reserve one unit of $2^{-50\ell}$ for each bin and
distribute the remaining units by rounding cumulative weights down.
This costs $O(n^6 2^{-50\ell})$ in total variation per coordinate.
Since there are at most $2m^2=O(n^2)$ coordinates, the two
products approximate their respective targets to
$o(n^{-33})$ in total variation.

The exceptional set for the rejection kernel is $E=\{P_*>2Q_*\}$. To control its
probability even after approximation, leave slack in the likelihood
ratio. Pulling the event back through clipping and rounding gives
\begin{align*}
 \tfrac14 P_*(E)&\le P_*(E)-\tfrac32 Q_*(E)\\
 &\le \Pp_{Z\sim\mathcal N(u,I)}
 \left\{u^\top Z-\tfrac12\|u\|^2>\log(3/2)\right\}+o(n^{-33}).
\end{align*}
Indeed the shifted density exceeds $3/2$ times the null density
only on this last event. The log likelihood ratio has mean $\|u\|^2/2$ and
variance $\|u\|^2$, so the Gaussian probability is smaller than
any inverse power of $n$. For $e=P_*(E)+Q_*(E)=o(n^{-33})$,
\cite[Lemma~11]{BBH} gives error at most $2e+(1/2+e)^n$ for either input law.

These dyadic laws satisfy \cite[Definition~2]{BBH}.
A draw from $Q_*$ uses the scalar tables, and the ratio at the
proposed point is a quotient of products of polynomial bit length.
Thus we can reject ratios above two exactly. For a remaining ratio
$r$, the acceptance probabilities in \cite[Figure~4]{BBH} are
$r/2$ on a one bit and $1-r/2$ on a zero bit. Round these
probabilities to $50\ell$ binary places. This costs $o(1)$ over all trials, of which
there are $O(nM^2)$. For uniform integer draws in permutations and
subsets, cap fair-bit rejection at $n$ attempts per draw, at
exponentially small cost.

Consequently a forced bit yields the shifted vector and a fair bit
the null vector, each up to $o(n^{-33})$ before the final rounding
of the acceptance probabilities. With independent randomness for
distinct input bits, the total
variation error is bounded by the sum over $O(M^2)$ pairs. Even if several repetitions
use a single bit we have compared their joint law to a product.
The ideal conditional law depends on the permutation only through
the retained activations, so we can now use the sampling comparison
to obtain the claimed independent repetitions.

\paragraph{Checking an estimate and amplifying.}
For checks of support estimates on a second observation see
\cite[Section~10, pp.~84--86]{BBH18} and \cite[Section~9]{BB}.
Here we check the entire estimate $F$ from the first array in
an ideal repetition. Put $V=F/\|F\|_F$ if $F\ne0$ and $V=0$
otherwise. Completing the square gives
\[
 \|G\|_F^2-\|G-F\|_F^2
 \le \langle V,G\rangle_F^2
 = (n/k)^2\langle V,ss^\top\rangle_F^2 .
\]
Thus normalized gain at least $\delta>0$ implies
$\E\langle V,ss^\top\rangle_F^2\ge\delta k^2$.
The absolute inner product is bounded by $|\supp s|$, whose fourth
moment is $O(k^4)$ by the binomial factorial moments. For the event
$A=\{|\langle V,ss^\top\rangle_F|>\sqrt{\delta/2}\,k\}$ we must
therefore have
$\delta k^2/2\le\E[|\supp s|^2\1_A]\le O(k^2)\Pp(A)^{1/2}$,
so $\Pp(A)$ stays bounded away from zero.

Reflect $Y'$ across the diagonal and reject the null when
$|\langle V,Y'\rangle_F|>k^{1/4}$. Before clipping and rounding,
conditional on $V$ and the signal, the score has mean zero under
the null and $\langle V,ss^\top\rangle_F/\sqrt k$ under planting.
Its variance is at most two since each off-diagonal noise has
coefficient $V_{ij}+V_{ji}$. Clipping occurs with probability $o(1)$
and otherwise rounding changes the score by at most $n^{-4}/2$.
The absolute planted mean on $A$ is at least $\sqrt{\delta k/2}$,
so rejection has probability $1-o(1)$ there and $o(1)$ under the null. For nonzero $F$ we compare fourth powers after
clearing $\|F\|_F$, using rational arithmetic. Total variation
only has to control the test outcome, so no bound on the loss is
needed.

\paragraph{Amplification.}
For either this test or a proposed test on the first array alone,
reject the graph null if the acceptance frequency in the $R$
repetitions differs by more than $R^{-1/4}$ from that in $R$
fresh null trials.
Use independent test coins and the same dyadic simulation for the
null trials. In the ideal experiments the two frequencies have
variance at most $1/(4R)$ each. Their expectations agree under the
null and differ in absolute value by the testing advantage under
planting. If this advantage stays bounded away from zero,
Chebyshev's inequality gives vanishing errors, also after the $o(1)$
simulation error. Such an advantage or a gain bounded away from
zero for all sufficiently large admissible $n$ would
therefore give a consistent clique test for every large $N$, even
though we use only the sizes $n=n(N)$.
\end{proof}

%% file: sparse-plane.tex
\begin{figure}[!htb]
\centering
\begingroup
\definecolor{sparseInk}{HTML}{1C486B}
\definecolor{sparseRust}{HTML}{93421D}
\definecolor{sparseGuide}{HTML}{AAB6BE}
\begin{tikzpicture}[
  x=1pt,y=1pt,
  every node/.style={inner sep=0pt,outer sep=0pt,font=\small},
  axis/.style={draw=black!82,line width=.6pt},
  ruleline/.style={draw=sparseGuide,line width=.45pt},
  divide/.style={line width=.9pt,dash pattern=on 4pt off 2.5pt}
]
  \path[use as bounding box] (0,0) rectangle (6.25in,219);
  \fill[sparseRust!8] (34,116) rectangle (302,199);
  \fill[sparseInk!6] (302,116) rectangle (436,199);
  \draw[ruleline,densely dotted] (302,33) -- (302,116);
  \draw[divide,sparseRust] (302,116) -- (302,199);
  \draw[divide,sparseInk] (34,116) -- (436,116);
  \draw[axis,->] (34,33) -- (34,211);
  \draw[axis] (34,33) -- (436,33);
  \draw[axis] (30,116) -- (34,116);
  \node[anchor=east] at (26,116) {$1$};
  \node[anchor=east] at (27,206) {$\gamma d/4$};
  \foreach \xpos/\val in {34/0,302/{2/3},436/1}{
    \draw[axis] (\xpos,33) -- (\xpos,29);
    \node at (\xpos,20) {$\val$};
  }
  \node at (235,6) {Support exponent $a\in(0,1)$};
  \node[sparseRust] at (168,185) {\textbf{Conditional gap}};
  \node[align=center] at (168,163)
    {Exhaustive search gives strong detection\\
     and weak recovery.};
  \node[align=center] at (168,134)
    {Under the planted clique hypothesis, neither task\\
     is possible in randomized polynomial time.};
  \node[sparseInk] at (369,185) {\textbf{Search succeeds}};
  \node[align=center] at (369,163)
    {Strong detection\\and weak recovery};
  \node[align=center] at (369,134)
    {Polynomial time\\is unresolved here.};
  \node[sparseInk] at (235,85) {\textbf{Statistical impossibility}};
  \node at (235,65) {$\TV(P,Q)\to 0\qquad R_\infty\to 0$};
\end{tikzpicture}
\endgroup
\caption{\textbf{Sparse signals in the rounded experiment.}
We use the same rounded observations throughout, with the i.i.d.\ spike
and rational parameters of Theorem~\ref{thm:C15},
$k=\lfloor n^a\rfloor$, $p=k/n$ and $t=\gamma p\log(1/p)$.
Theorem~\ref{thm:C14} leaves the statistical question at $\gamma d=4$
open. The conditional lower bound of Theorem~\ref{thm:C15} applies for
$a<2/3$, including at $\gamma d=4$. It rules out a testing advantage
or a recovery gain bounded below by a positive constant at all
sufficiently large admissible sizes.}
\label{fig:sparse-plane}
\end{figure}

%% file: C04.tex
\section{Recovering part of a coded signal}\label{sec:C04}

Suppose we are given a list of possible signals. If we are lucky, the observation will tell us which member of the list was planted. There is a fairly natural guess for when this ought to happen. The log likelihood ratio at the true signal should exceed the logarithm of the length of the list, since we have to search over the whole list to find it.

For detection this reasoning overlooks a possibility. We might learn a great deal about one part of the signal, and essentially nothing about another. There is then no reason to pay for the number of possibilities for the second part. But we cannot simply discard all the observations involving this part either. For instance, two noisy products $x_i x_k$ and $x_j x_k$ tell us something about $x_i x_j$ even if we have no interest whatsoever in estimating $x_k$.

We study a family of priors for which we can make this reasoning precise. The answer will involve a competition among subsets of the vertices. Even the \emph{identity} of the maximizing subset can be random. We will show that we can infer this subset from the observation and describe what remains to be estimated once we have done so.

\subsection{A list for each block}

Partition $[n]$ into a fixed number $b$ of blocks $V_a$ with $n_a=|V_a|\ge\alpha n$ for a constant $\alpha>0$. For $S\subseteq[b]$ put $V_S=\bigcup_{a\in S}V_a$, and write $x_S$ for the restriction of $x$ to $V_S$. In each block draw an independent random affine map
\[
 m_a\longmapsto U_a m_a+v_a,\qquad
 m_a\in\mathbb F_2^{k_a},\quad
 U_a\in\mathbb F_2^{n_a\times k_a},\quad v_a\in\mathbb F_2^{n_a},
\]
with all entries independent uniform bits. These maps, collectively denoted by $\mathcal C$, are public. To draw the signal, choose the messages $m_a$ independently and uniformly, and set $x_{\{a\}}=(-1)^{U_a m_a+v_a}$ coordinatewise. Write $x_S(m_S)$ for the resulting partial word and
\[
 M_S=\prod_{a\in S}2^{k_a},\qquad r(S)=\log M_S.
\]
Thus $M_\varnothing=1$. The integers $k_a\ge 0$ may depend on $n$.

We use $G=xx^\top$, $w_{ii}=0$, and $0\le w_{ij}\le C/n$ for a fixed $C$. All parameters, including the partition and $W$, are fixed before the maps are drawn. View the observation as indexed by $i<j$ and put $\mu_{ij}(x)=\sqrt{w_{ij}}x_i x_j$. The likelihood ratio for a given $x$ against $Q$ is
\[
 \ell_x(y)=\exp\big\{\langle \mu(x),y\rangle-\|\mu(x)\|^2/2\big\}.
\]
In the \emph{reference experiment}, take all signs independent and uniform and use the same observation model. Write $\mathbb P_0,\mathbb E_0$ for its joint law and expectation, so in particular $\mathbb P_0$ is a planted law. Define
\begin{equation}
 L_S(y;x_S)=\mathbb E_{0,x_{S^c}}\ell_x(y),\quad
 F_S(x,y)=\log L_S(y;x_S)-r(S),\quad f_S=\mathbb E_0 F_S(x,Y).
 \label{C04:score}
\end{equation}
The average in $L_S$ is over fresh independent signs outside $V_S$. In particular $L_\varnothing$ is the full reference likelihood ratio and $L_{[b]}=\ell_x$. Taking expectations of log density ratios gives
\[
 f_S-f_\varnothing=I_0(x_S;Y)-r(S),\qquad
 f_{[b]}=\frac12\sum_{i<j} w_{ij}-r([b]).
\]
Here $I_0$ denotes mutual information in nats in the reference experiment. In general $I_0(x_S;Y)$ includes information from edges crossing the boundary of $V_S$.

The optimization of the mean scores is familiar from multiuser
information theory. Regard a whole block as one input and measure
rates in nats per observation of the entire matrix. By the chain rule
the function minimized by Motahari and Khandani~\cite[Theorem~1
and (30)--(31)]{MK} at $V$ is $f_{[b]}-f_{V^c}$. In the output entropy
calculation of Bandemer, El Gamal and Kim~\cite[Lemma~2]{BEK}, taking
the time sharing variable constant gives the same maximization of
$f_S$ over supersets of a prescribed set of users. Our question is
which of the \emph{realized} scores is largest, even when two or more
means coincide.

\subsection{A random subset rule}

Put $h=n^{1/4}$ and define the events
\[
 B_S=\{F_S>F_T+h\text{ for all }T\ne S\},\qquad
 p_S=\mathbb P_0(B_S).
\]
These events are evaluated at the true signs and the data. Let $\mathcal E_{\mathcal C}$ be the optimal sum of testing errors against $Q$ for the code prior. All coded risks and success probabilities below condition on the public maps. Errors denoted by $o(1)$ in such quantities tend to zero in probability over the maps.

\begin{theorem}\label{thm:C04}
Suppose each block contains a linear amount of precision, in the sense that for some $\gamma>0$
\begin{equation}\label{C04:internal}
 \sum_{i<j,\ i,j\in V_a}w_{ij}\ge\gamma n
 \qquad\text{for every }a\in[b].
\end{equation}
Then $\sum_S p_S=1-o(1)$. With probability $1-o(1)$ we can identify the set $S$ for which $B_S$ occurs and recover all its messages exactly. One such decoder maximizes
\begin{equation}\label{C04:penalty}
 \log L_U(Y;x_U(m_U))-r(U)-\frac{h}{2b}|U|
\end{equation}
over subsets $U$ and partial message tuples $m_U$.

The optimal testing error and Gram loss are given by
\begin{align}
 \mathcal E_{\mathcal C}
 &=\mathbb E_Q\min\big\{1,\mathbb E_{0,x}[\ell_x(Y)\1_{B_\varnothing(x,Y)}]\big\}
       +o(1),\label{C04:test}\\
 1-R_\infty
 &=\sum_{S\subseteq[b]}\inf_{A_S}
   \frac1{n^2}\mathbb E_0\big[\1_{B_S}
          \|G-A_S(x_S,Y)\|_F^2\big]+o(1).\label{C04:loss}
\end{align}
The inner average in \eqref{C04:test} holds $Y$ fixed. The infima in \eqref{C04:loss} are over measurable matrix estimators. Thus in each term we use the reference experiment with the indicated signs revealed, \emph{taking account of the event that this set won}.
\end{theorem}

In particular the theorem does not require that the scores have a joint limiting distribution. The formulas reduce a question about a typical public code to one about independent signs. They need not give a closed form for the latter problem. Computing \eqref{C04:penalty} by direct enumeration can take exponential time even for $k_a=O(n)$.

\begin{corollary}\label{C04:margin}
The conclusions of Theorem~\ref{thm:C04} also hold without \eqref{C04:internal} if a set $S_*$ satisfies
\[
 f_{S_*}-\max_{T\ne S_*} f_T=\omega(\sqrt n).
\]
Then $p_{S_*}=1-o(1)$, and the loss is the reference loss given $(x_{S_*},Y)$ up to $o(1)$. If $S_*=\varnothing$, the coded output law is $o(1)$ in total variation from the reference output law. If $S_*\ne\varnothing$, strong detection and weak recovery are possible.
\end{corollary}

\begin{corollary}\label{C04:gap}
Under either of the preceding hypotheses suppose $\lambda\le 1-\delta$ for a fixed $\delta>0$. Set $p=1-p_\varnothing$. For some $K<\infty$,
\begin{align*}
 (1-p)^2/K-o(1)&\le\mathcal E_{\mathcal C}\le 1-p+o(1),\\
 \alpha^2 p-o(1)&\le R_\infty\le p+o(1).
\end{align*}
Thus strong detection is possible exactly when $p\to1$, and weak recovery exactly when $\liminf p>0$, with risks understood in probability over the maps.

If in addition $\min_a k_a\ge\kappa n$ for a fixed $\kappa>0$, then with probability tending to one over the maps, all degrees $D\le c n$ for some $c>0$ have $R_D=o(1)$ and admit no strong separation.
\end{corollary}

\subsection{Separating the scores}

We begin the proof by recording a symmetry. For any signs $s$, the simultaneous changes $x_i\mapsto s_i x_i$ and $y_{ij}\mapsto s_i s_j y_{ij}$ preserve every $F_S$. The unrevealed signs in \eqref{C04:score} can simply be changed by the same rule in the average. Consequently the joint law of the scores given the planted signs is the same for every realization of those signs, even if they were chosen deterministically. In particular $p_S$ is the probability of $B_S$ for every fixed code.

For the assertion about a deterministic margin, observe that the gradient of $\log L_S$ with respect to $y$ is an average of vectors $\mu(x')$, each of squared norm $\sum_{i<j}w_{ij}\le Cn/2$. Thus the Gaussian Poincar\'e inequality~\cite[(1)]{Chatt} conditional on $x$ gives $\Var_0(F_S)\le Cn/2$, using the symmetry to remove the conditioning. There are only $2^b$ scores, so the margin in Corollary~\ref{C04:margin} suffices.

For the general case this argument goes in the wrong direction. We need to show that even when two means coincide, the scores are unlikely to be close. The useful noise coordinates are those internal to a block of signs revealed in one likelihood and hidden in the other.

\begin{lemma}\label{C04:anti}
Under \eqref{C04:internal}, for distinct $S,T$ and every interval $J_n$ of length $o(\sqrt n)$,
$\mathbb P_0(F_S-F_T\in J_n)=o(1)$.
\end{lemma}
\begin{proof}
Interchange $S,T$ and reflect the interval if necessary to choose $a\in S\setminus T$. Let $E$ be the edges internal to $V_a$ and $d^2=\sum_{e\in E} w_e$. Conditional on the planted $x$, take the unit vector $v$ equal to $\mu(x)/d$ on $E$ and zero elsewhere. Hold the component of the noise orthogonal to $v$ fixed. Its remaining coordinate, in direction $v$, is standard normal. Differentiating the two log likelihoods in this coordinate gives
\begin{equation}\label{C04:derivative}
 \partial_v(F_S-F_T)=
 \frac1d\sum_{\{i,j\}\in E} w_{ij}
  \big(1-x_i x_j\,\mathbb E_0[x'_i x'_j\mid x_T,Y]\big),
\end{equation}
where $x'$ is a fresh draw from the conditional reference law given $(x_T,Y)$. Every summand is nonnegative. The only way to make this derivative small compared to $d$ is to predict most of the indicated products nearly perfectly without being told $x_{\{a\}}$.

To rule this out, reveal all the other signs of $x'$ except $x'_i$. Its conditional mean is $\tanh H_i$, where
\[
 H_i=\sum_{j\ne i}\sqrt{w_{ij}}\,Y_{ij}x'_j.
\]
Indeed the only terms in the log likelihood that depend on $x'_i$ sum to $x'_iH_i$, and $i\notin V_T$. Orient the edges of $E$ by $i<j$. Since $1-|\tanh u|\ge e^{-2|u|}$, conditioning and Jensen's inequality give
\[
 \partial_v(F_S-F_T)\ge d e^{-2V},\qquad
 V=\frac1{d^2}\sum_{i<j,\ \{i,j\}\in E}w_{ij}
       \mathbb E_0[|H_i|\mid x_T,Y].
\]
In the reference experiment $(x',Y)$ has exactly the law of $(x,Y)$ by conditional sampling. Replacing $x'$ by $x$ in $H_i$ therefore shows that its expected absolute value is at most $C+\sqrt C$, since given $x$ it then has mean $x_i\sum_{j\ne i}w_{ij}$ and variance $\sum_{j\ne i} w_{ij}$. Hence $\mathbb E_0 V\le C+\sqrt C$.

On $V\le M$ the derivative is at least $\sqrt{\gamma n}\,e^{-2M}$. Along every line considered above the score difference is nondecreasing, so the length of the part of the inverse image of $J_n$ where this derivative bound holds is at most $|J_n|e^{2M}/\sqrt{\gamma n}$. This follows by integrating the derivative on the entire inverse image. Using the bounded normal density on the line, and Markov's inequality off this event, gives the bound
\[
 \mathbb P_0(F_S-F_T\in J_n)
 \le \frac{|J_n|e^{2M}}{\sqrt{2\pi\gamma n}}+\frac{C+\sqrt C}{M}.
\]
First send $n$ and then $M$ to infinity.
\end{proof}

A union bound proves $\sum_S p_S=1-o(1)$. From here on, this conclusion is all we use from either hypothesis.

\subsection{Decoding the maximizing set}

When $b=2$, the three comparisons defining $B_{[2]}$ are the tests
at the transmitted pair in~\cite[proof of Theorem~4, (128a)--(128c)]{ML}. Take the auxiliary
output laws to be those induced by the reference inputs and the three log
thresholds to be $r(T)+h$ for nonempty $T\subseteq[2]$, in nats.
Here we also have to decide when to decode only part of the message.

Over the draw of a block's affine map, two distinct messages have
independent uniform words by~\cite[Lemmas~2 and~3]{HN}, with binary
generator $U_a^\top$ and shift $v_a$. The shift matters even for
the marginal law of the word for the zero message. We will need
only pairwise independence within each block.

As in the list size bound of~\cite[Appendix~C, (26)]{BEK}, group
competitors by the messages on which they agree with the transmitted
tuple. Condition on the transmitted messages $m$, their signs $x$
and the observation $Y$. For a candidate on $U$ agreeing exactly
on $T\subsetneq U$, the words on $U\setminus T$ are fresh uniform
signs over the remaining randomness of the maps. Its conditional
expected likelihood is therefore $L_T(Y;x_T)$. There are at most
$M_U/M_T$ such candidates. Writing $\widehat F_U$ for a candidate's
score before the penalty, we obtain
\[
 \mathbb E\left[\left.\sum_{\text{such candidates}}
          \exp(\widehat F_U-F_T)\ \right|\ m,x,Y\right]\le1.
\]
By Markov's inequality and a union bound over $(U,T)$, except with
probability at most $3^b e^{-h/(4b)}$ every incorrect candidate scores
less than $F_T+h/(4b)$.

Here it is important that a candidate might extend a \emph{correct} answer by several extra messages. A bound allowing it to exceed $F_T$ by even a little would not suffice. The penalty in \eqref{C04:penalty} makes every such candidate lose to its restriction to $T$. Among true partial messages the penalty changes a comparison by at most $h/2$, so it preserves the winner on every $B_S$. The error bound averaged over maps implies the asserted conditional error bound by Markov's inequality.

\subsection{What the other messages reveal}

Once we know which messages to decode, how much do we lose by
treating the remaining signs as independent? Approximating just
the output law would tell us little about our ability to estimate
the signal. We adapt Oohama's variance calculation for two lists
\cite[proof of Lemma~2, (45) and (49)--(50)]{Oohama}. There, too,
one restricts the output measure to an event involving both inputs
and output. We keep the event that $S$ won and allow a signed weight
for the cross term in the squared loss.

Fix $S$, its maps and messages, hence $x_S$. Write $dP_s=L_S(y;x_S)dQ(y)$ for the conditional reference output law. For $|g(x)|\le1$ put
\begin{align*}
 H_g(y)&=\frac1{M_{S^c}}\sum_{m_{S^c}}
 g(x)\frac{\ell_x(y)}{L_S(y;x_S)}\1_{B_S(x,y)},\\
 h_g(y)&=\mathbb E_{0,x_{S^c}}\left[
 g(x)\frac{\ell_x(y)}{L_S(y;x_S)}\1_{B_S(x,y)}\right].
\end{align*}
In the first line $x$ is the word completed by the indicated messages. Thus $H_1\,dP_s$ is the coded output measure restricted to $B_S$ given these messages on $S$. The deterministic function $h_g$ is the mean of $H_g$ over the remaining maps. We claim that, uniformly in the fixed signs and in the choice of the bounded function $g$ independent of the remaining maps,
\begin{equation}\label{C04:variance}
 \mathbb E_{\mathcal C_{S^c}}\int |H_g-h_g|\,dP_s
 \le 2^{b/2} e^{-h/2}.
\end{equation}

At fixed $y$, group pairs of tuples by the set $T\subseteq S^c$
on which their messages agree. Conditional on the shared words,
the other words in the two tuples are independent by pairwise
independence in each list. The covariance is thus the variance of
the common conditional mean, zero for $T=\varnothing$.
For $T\ne\varnothing$ this mean has absolute value at most
\[
 A\1_{\{A<M_T e^{-h}\}},\qquad
 A=\frac{L_{S\cup T}(y;x_{S\cup T})}{L_S(y;x_S)}.
\]
Indeed the cutoff follows from $F_{S\cup T}<F_S-h$ on $B_S$,
and dropping all other restrictions and the weight leaves $A$
after averaging over the unshared words. This includes identical
tuples. Since $\mathbb E_{0,x_T} A=1$, the variance is at most
$M_Te^{-h}$. At most a fraction $1/M_T$ of the pairs agree exactly
on $T$. Summing over $T$ gives variance at most $2^b e^{-h}$ and
hence \eqref{C04:variance} by Cauchy--Schwarz.

For estimation, first supply the winning set and its true messages as extra data, using a separate symbol if no $B_S$ holds. This changes the optimum normalized loss by $o(1)$, since we can simulate this information by the decoder and clip estimates entrywise to $[-1,1]$, giving loss at most four. The event of no winner also costs $o(1)$. On $B_S$ and given the messages on $S$, consider estimating a single $g(x)=x_i x_j$ by $t(y)\in[-1,1]$. Its contribution to the squared loss, with the probability of the event included, is
\[
 \int\big[(1+t^2)H_1-2tH_g\big]\,dP_s .
\]
Replacing both $H$'s by their $h$ counterparts changes this by at most twice the sum of the two $L^1(P_s)$ discrepancies, uniformly in the estimator. Thus we can take the infimum, average over entries and revealed messages and sum over sets, using \eqref{C04:variance} and Markov's inequality. The reference optimum for fixed $x_S$ is independent of its value by the sign symmetry, since the estimate can be subjected to the same sign changes as the target. Averaging over the actual messages on $S$ therefore gives the same reference optimum as averaging over uniform signs on $V_S$. This proves \eqref{C04:loss}.

For testing, let $\mathcal A$ be the event that some partial message tuple on a nonempty $U$ scores above $h/2$ before the penalty. For every fixed code, $Q(\mathcal A)\le 2^b e^{-h/2}$ by Markov's inequality, since each candidate likelihood integrates to one. Under the planted law,
\[
 \mathbb P(F_\varnothing<-h/2)
 =\int_{\{L_\varnothing<e^{-h/2}\}}L_\varnothing\,dQ
 \le e^{-h/2}
\]
by sign symmetry. Thus the planted mass from nonempty winners lies on $\mathcal A$ up to $o(1)$. In the integral of the minimum of the null and coded densities we can discard this mass at cost at most $Q(\mathcal A)+o(1)$. We can also discard the event of no winner. For the remaining set $S=\varnothing$, \eqref{C04:variance} with $g=1$ replaces the restricted output measure by its reference counterpart in $L^1$, proving \eqref{C04:test}. This finishes Theorem~\ref{thm:C04}. When $p_\varnothing\to1$, the discarded planted mass and the reference mass outside $B_\varnothing$ both vanish, giving the total variation assertion of Corollary~\ref{C04:margin}. When a nonempty set wins with probability tending to one, the test $\mathcal A$ succeeds and filling in the recovered principal submatrix of $G$ already explains a positive fraction of its squared norm. The loss formula in that corollary follows by boundedness of the clipped loss.

\subsection{Detection, estimation and the degree restriction}

We prove Corollary~\ref{C04:gap}. Under the spectral assumption the reference likelihood satisfies $\mathbb E_Q L_\varnothing^2\le K_0$ for a fixed $K_0$ by~\cite[Proposition~3.1]{BM}, since the diagonal vanishes and the replica products are independent uniform signs. Write $D_0$ for the inner average in \eqref{C04:test}. Since $0\le D_0\le L_\varnothing$ and $\mathbb E_Q D_0=1-p$, Cauchy--Schwarz gives
\[
 (1-p)^2\le\mathbb E_Q\min(1,D_0)\cdot\mathbb E_Q\max(D_0,D_0^2)
 \le (1+K_0)\mathbb E_Q\min(1,D_0).
\]
The reverse bound $\mathbb E_Q\min(1,D_0)\le 1-p$ is immediate.

For recovery, output the decoded principal submatrix and zero elsewhere. On correct nonempty decisions this saves at least $\alpha^2$ in normalized loss compared with estimating zero. The converse requires a little care. The event $B_\varnothing$ itself contains information about $x$. Nevertheless, in the reference experiment
\[
 0\preceq N(Y):=\mathbb E_0[G\1_{B_\varnothing}\mid Y]
 \preceq \mathbb E_0[G\mid Y].
\]
The Frobenius norm respects this order by eigenvalue monotonicity.
Write $q=n^{-2}\mathbb E_0\|\mathbb E_0[G\mid Y]\|_F^2$. For any
entrywise clipped estimate $A(Y)$,
\[
 \frac1{n^2}\left|\mathbb E_0[\1_{B_\varnothing}\langle G,A(Y)\rangle_F]\right|
 \le \frac1n\mathbb E_0\|N(Y)\|_F\le\sqrt q.
\]
Thus the empty-set term of \eqref{C04:loss} is at least
$p_\varnothing-2\sqrt q$ and at most $p_\varnothing$ by estimating
zero. This comparison needs no spectral assumption. Here
$q=o(1)$ by Theorem~\ref{thm:C03}, which proves the recovery bounds.

For the polynomial assertions, apply the moment comparison preceding
the proof in Section~\ref{sec:C10} to the independent blocks. Since
$k_a\ge\kappa n$, the total exceptional probability is at most
$b\,2^{n(H_2(\eta)-\kappa)}=o(1)$ for $0<\eta<1/2$
with $H_2(\eta)<\kappa$. Now the maps are fixed and the messages
are random. The moment identities hold simultaneously for all
polynomials of degree at most $\eta n/5$. The reference likelihood
second moment bound rules out strong separation, and the reference
gain $q=o(1)$ bounds the polynomial gain. Neither conclusion
rules out arbitrary polynomial-time algorithms.

%% file: C05.tex
\section{Permuting the variances}\label{sec:C05}

Suppose we give every vertex exactly the same list of measurement
precisions. We may still choose which pairs to measure most accurately.
For independent uniform signs, permuting
the rows and columns of the precision matrix together just relabels the
experiment. We will see a rather different answer for signs which are
independent on every set of up to a small constant fraction of the
vertices.

In the example below, we keep the prior fixed, including the assignment
of coordinates to the two public codes of Section~\ref{sec:C04}. We
only permute the precision profile. We can prescribe in advance any
closed interval strictly inside the subcritical region and make this
permutation change the answer to both statistical questions on the
whole interval.

\begin{theorem}\label{thm:C05}
Fix $0<a<b<1$. Along a sequence $n\to\infty$, there exist a prior on
$x\in\{-1,1\}^n$, a set $A\subseteq[n]$ of size $pn$, and two
precision matrices $\Phi^{\mathrm{al}}$ and $\Phi^{\mathrm{mix}}$ with
the following properties. The constants $p,c,\delta>0$ may depend on
$a,b$ but are independent of $n$.
\begin{enumerate}
\item Every set of at most $\lfloor\delta n\rfloor$ coordinates of
$x$ consists of independent uniform signs. The two precision matrices
are related by a simultaneous permutation of their rows and columns.
Their entries are bounded above and bounded away from zero, every row
has the same multiset of entries, and every row sums to $n$.
\item With $W=t\Phi^{\mathrm{al}}/n$, strong detection and exact
recovery of $x_A$ with probability $1-o(1)$ are possible by exhaustive
search. In particular, $R_\infty\ge p^2-o(1)$.
\item With $W=t\Phi^{\mathrm{mix}}/n$, strong detection is impossible
and $R_\infty=o(1)$.
\item For either profile, no polynomial of degree at most
$D=\lfloor cn\rfloor$ strongly separates, and $R_D=o(1)$.
\end{enumerate}
The same prior and profiles work for every sequence $t=t_n\in[a,b]$.
In both cases $\lambda=\|W\|_{\op}=t$.
\end{theorem}

Thus the first experiment gives a gap for both tasks in the polynomial
model. For testing, the restricted conclusion concerns the means and
variances of polynomial statistics. It leaves open the power of
arbitrary decision rules applied to those statistics. For estimation,
the loss is measured under the planted law. Neither conclusion is a
lower bound against all polynomial-time algorithms.

\subsection{The construction}

The signs in $A$ will be described by relatively few bits. To see why
this helps, suppose for the moment that we measure only pairs in $A$.
If they are among our most precise measurements, their total precision
can be of order $pn$. If $A$ is spread evenly across the groups of
precisely measured pairs, the same sum can be of order $p^2n$. We will
choose the number of bits describing $x_A$ between these two scales.
The issue with this argument is that we also observe the pairs from $A$
to its complement. There are many more of these than there are pairs in
$A$. We will have to bound how much information they provide when the
signs at their other endpoints are unknown.

Choose an integer $K$ and put $p=1/K$ so that
\begin{equation}\label{C05:p}
 p<\min\left\{\frac{1}{10},\frac{a(1-b)}{8b}\right\}.
\end{equation}
Take $n$ divisible by $K^2$. Fix $A$ of size $pn$ and put $B=A^c$.
Independently on the two blocks use the random affine maps of
Section~\ref{sec:C04}, with numbers of message bits
\[
 k_A=\left\lfloor\frac{apn}{16\log 2}\right\rfloor,
 \qquad
 k_B=\left\lfloor\frac{3n}{10\log 2}\right\rfloor.
\]
Both bit counts are linear in $n$ and smaller than the respective
block sizes by a linear amount. For $B$ this follows from
$(1-p)\log 2>3/10$. We will fix a single realization of the maps at
the end of the proof.

Separately, divide the vertices into $K$ groups of size $pn$, and
write $g_i$ for the group of vertex $i$. Set
\begin{equation}\label{C05:profile}
 \Phi_{ij}=\frac12+\frac{1}{2p}\mathbf{1}\{g_i=g_j\},
 \qquad 1\le i,j\le n .
\end{equation}
In the aligned profile, $A$ is one whole group. In the mixed profile,
every group contains exactly $p^2n$ vertices of $A$. Thus the
\emph{blocks} $A,B$ determining the prior stay put, while the
\emph{groups} determining the noise change. For instance, with the
same code on $A$ we can move most of its precise measurements from
pairs within $A$ to pairs with one endpoint in $B$.

Both profiles have $pn$ copies of $d=(1+1/p)/2$ and $(1-p)n$ copies
of $1/2$ in every row. Hence the row sum is $n$. The partitions have
the same group sizes, so the two matrices are permutation conjugate.
In particular, $W$ is nonnegative with constant row sum $t$, so
$\|W\|_{\op}=t$.

\subsection{Comparing the four subsets}

\begin{proof}[Proof of Theorem~\ref{thm:C05}]
First retain only the observations with $i<j$. Write $V$ for $W$ with
its diagonal set to zero. We have $\|V\|_{\op}\le t\le b$ by the
row sums, and $\|V\|_F=O(1)$ since $p$ is fixed. We return to the
diagonal at the end.

Use the independent-sign reference experiment and the notation
of~\eqref{C04:score}. Denote the three nonempty subsets of blocks by
$A,B,AB$, and write $d_S=\E_0\log L_S(Y;x_S)$, so $f_S=d_S-r(S)$.
By the sign symmetry of Section~\ref{sec:C04}, $d_S$ is the divergence
to $Q$ for any fixed assignment of the signs on $S$. Our aim is to
apply Corollary~\ref{C04:margin} by finding which of the four mean
scores exceeds all the others by a positive multiple of $n$.

Two of the four comparisons require very little information about the
profile. First, fixing all signs leaves a Gaussian shift, and conditioning
on fewer signs can only decrease the average divergence. Thus
\[
 d_B\le d_{AB}=\frac12\sum_{i<j}w_{ij}
     =\frac{t}{4}(n-d).
\]
Since $r(AB)\ge r(B)=3n/10+O(1)$, both $f_B$ and $f_{AB}$ are at
most $-n/20+O(1)$ for $t\le b$. Even all the observations together
cannot bring either of these scores up to zero.

Second, $0\le f_\varnothing=d_\varnothing\le
\log\E_Q L_\varnothing^2$ by Jensen's inequality. The coordinatewise
products $z_i$ of two independent reference sign vectors are again
independent uniform signs. The overlap formula and the Gaussian
comparison of Deb and Mukherjee~\cite[proof of Lemma~4.1, (6.1)]{DM}
with zero field give
\begin{equation}\label{C05:comparison}
 \E_Q L_\varnothing^2
 =\E_z\exp\left(\tfrac12 z^\top V z\right)
 \le\det(I-V)^{-1/2}=O(1).
\end{equation}
Indeed, the comparison replaces $z$ by a standard Gaussian vector,
so the exponent including its density is $-\tfrac12 z^\top(I-V)z$. The determinant bound follows from
$\tr V=0$, $\|V\|_F=O(1)$ and $|\log(1-s)+s|\le C_b s^2$ for
$|s|\le b$. The same bounds hold for every principal submatrix.

\paragraph{The aligned profile at $t=a$.}
The remaining score, $f_A$, is the one we can change by moving the
groups. Given $x_A$, the observations inside $A$ alone form a Gaussian
shift. Projecting onto those observations gives
\[
 d_A\ge\frac12\sum_{\substack{i,j\in A\\ i<j}}w_{ij}
   =\frac{ad}{4n}(pn)(pn-1)
   =\frac{ap(1+p)}{8}n+O(1).
\]
This exceeds $r(A)=apn/16+O(1)$ by a positive multiple of $n$.
Hence $A$ wins by a linear margin. Corollary~\ref{C04:margin} gives
strong detection and exact decoding of the message on $A$ with
vanishing error for typical maps. We can evaluate the rule
in~\eqref{C04:penalty} by enumerating the messages on each candidate
subset and averaging over all signs on its complement. Filling in
the decoded principal submatrix and setting the remaining entries
to zero gives $R_\infty\ge p^2-o(1)$ as in the proof of
Corollary~\ref{C04:gap}.

\paragraph{The mixed profile at $t=b$.}
Here an upper bound on $d_A$ is needed. We cannot simply repeat the
calculation for the edges inside $A$, since that gave a lower bound.
To account for the observations touching $B$, take two replicas with
the same prescribed signs in $A$ and independent uniform signs in $B$.
Their coordinatewise products are identically one on $A$ and independent
uniform signs $z$ on $B$. With $\mathbf{1}_A$ the all-ones vector of
length $|A|$, put $u=V_{BA}\mathbf{1}_A$. Gaussian integration gives
\begin{align}
 d_A &\le\log\E_Q L_A^2 \notag\\
     &=\tfrac12\mathbf{1}_A^\top V_{AA}\mathbf{1}_A
       +\log\E_z\exp\left(\tfrac12 z^\top V_{BB}z+u^\top z\right).
       \label{C05:forced}
\end{align}
The linear term is precisely the contribution of the edges from $A$
to $B$. It survives because the signs in $A$ agree in the two replicas.

Every vertex has total raw precision $pn$ to $A$ before deleting the
diagonal. Indeed, the constant term in \eqref{C05:profile} contributes
$pn/2$, and the $p^2n$ vertices of $A$ in its own group contribute
another $pn/2$ from the second term. Consequently
\[
 \mathbf{1}_A^\top V_{AA}\mathbf{1}_A\le bp^2 n,
 \qquad u_i=bp \quad(i\in B).
\]
In particular, the sum of the entries of $u$ is of order $pn$, but
its squared norm is at most $b^2p^2n$. It is this latter quantity that
enters the estimate. Apply~\cite[(6.1)]{DM} again, now with
interaction $V_{BB}$ and linear term $u^\top z$. Put
$H=I-V_{BB}\succeq(1-b)I$. Including the standard Gaussian density,
the exponent becomes
\[
 -\tfrac12 z^\top H z+u^\top z
 =-\tfrac12(z-H^{-1}u)^\top H(z-H^{-1}u)
   +\tfrac12 u^\top H^{-1}u.
\]
Thus the translation leaves the determinant factor unchanged and gives
\begin{align*}
 \log\E_z\exp\left(\tfrac12 z^\top V_{BB}z+u^\top z\right)
 &\le -\tfrac12\log\det(I-V_{BB})
       +\tfrac12 u^\top(I-V_{BB})^{-1}u\\
 &\le O(1)+\frac{b^2p^2n}{2(1-b)} .
\end{align*}
Substituting into \eqref{C05:forced} yields
\[
 f_A\le \left(\frac{bp^2}{2(1-b)}-\frac{ap}{16}\right)n+O(1).
\]
The coefficient is strictly negative by~\eqref{C05:p}. Thus the
empty set wins by a linear margin. By Corollaries~\ref{C04:margin}
and~\ref{C04:gap}, the output law is within $o(1)$ in total variation
of the independent-sign output law and $R_\infty=o(1)$.

\paragraph{Restoring the diagonal.}
For either profile the diagonal is independent of the signs and
the other observations. It leaves the estimation risk unchanged.
Under planting it supplies a Gaussian shift of squared norm
$\sum_i w_{ii}=td$. Thus for the independent-sign prior the full
likelihood second moment is $e^{td}\E_Q L_\varnothing^2=O(1)$
by~\eqref{C05:comparison}, uniformly in $t\in[a,b]$. At the mixed
endpoint the total variation comparison survives adjoining the same
independent planted diagonal to both output laws. Strong detection
therefore remains impossible.

\paragraph{One prior for the whole interval.}
Since $k_A$ and $k_B$ are both bounded below by a positive multiple
of $n$, the dual distance argument in the proof of
Corollary~\ref{C04:gap} gives independence and uniformity of every set of at most
$\lfloor\delta n\rfloor$ signs for some fixed $\delta>0$, with
probability tending to one over the maps. We may therefore fix one
sequence of maps with this property for which the two endpoint
conclusions hold. The Gaussian simulation in the proof of
Theorem~\ref{thm:C10} extends the positive conclusions at $a$ upwards
and the impossibilities at $b$ downwards. In the exhaustive search
one can fix the auxiliary noise at a value attaining at most the
average sum of the testing and decoding errors.

Finally, take $c=\delta/5$. For each fixed pair of maps just chosen,
the polynomial moment comparison preceding the proof in
Section~\ref{sec:C10} applies simultaneously to both profiles and all
$t\in[a,b]$. The diagonal introduces no additional signs. For the
independent-sign prior, the uniform second moment bound above rules
out strong separation, and Theorem~\ref{thm:C03} gives vanishing
unrestricted gain since $\|V\|_{\op}\le b<1$. Transferring the
two moments of each statistic and the planted squared error of
each estimator proves the last assertion.
\end{proof}

The constants in the construction depend on the interval. In
particular, taking $a$ close to zero or $b$ close to one may make the
recoverable fraction $p$ small. The point is that it stays positive
as $n$ tends to infinity. The example uses a specific dependence among
the signs. Permuting the profile matters because it changes how the
most accurate measurements are placed relative to that dependence.

%% file: C06.tex
\section{A Gaussian window for recovery}\label{sec:C06}

Let us return to the case of a single block of coded signs. We now have
two candidates for a critical point. One occurs when the largest
eigenvalue of the precision matrix reaches one. The other occurs when
the information that the observations would carry about independent
signs reaches the number of nats needed to specify a codeword. They may occur at precisely the same strength.

There is a reason to be careful here. In comparing the two scores from
Section~\ref{sec:C04}, one might hope to neglect the log likelihood
ratio of the independent sign model against pure noise. But at the
spectral transition we can already distinguish these two distributions
with vanishing error. We will see that we can neglect the
\emph{fluctuations} of this log likelihood ratio on the scale relevant
for decoding. In fact, the bound that will allow us to do so is precisely
a bound on how well we can estimate a Gram matrix.

Take $w_{ii}=0$ and write $s=\sum_{i<j}w_{ij}$. Thus the vector of
conditional means
\[
 \mu(x)=(\sqrt{w_{ij}}x_ix_j)_{i<j}
\]
has squared norm $s$ for every sign vector $x$. We use the one-block
model of Section~\ref{sec:C04}, with $M=2^k$ messages. The public map is
a uniformly random binary affine map from $k$ to $n$ bits, followed by
conversion to signs, and the message is uniform. Write $P_{\rm iid}$ for
the output law if the input signs were independent and uniform, and
$I_0$ for the mutual information in nats between these independent
signs and their observations. In particular, $I_0$ is a
deterministic function of $W$. Let $\Phi_{\mathrm G}$ denote the standard
normal distribution function. As in Section~\ref{sec:C04},
$\mathbb P_0$ and $\mathbb E_0$ refer to the joint law of the independent
signs and their observations.

\begin{theorem}\label{thm:C06}
Suppose $0\le w_{ij}\le C/n$, $s\asymp n$,
$\lambda=\|W\|_{\op}\le 1+o(1)$, and
$\varepsilon\le k/n\le 1-\varepsilon$ for some fixed
$\varepsilon>0$ and all sufficiently large $n$. Put
\begin{equation}\label{C06:window}
 p_n=\Phi_{\mathrm G}\left(\frac{\log M-I_0}{\sqrt{s}}\right).
\end{equation}
The following assertions about the coded model hold with errors tending
to zero in probability over the public map. All risks and probabilities
of success are conditional on this map.
\begin{enumerate}
\item The maximum probability of correctly identifying the message, the
maximum probability of recovering the entire Gram matrix exactly, and
$R_\infty$ are each $1-p_n+o(1)$.
\item For some constant $c>0$, $R_{\lfloor cn\rfloor}=o(1)$.
If $\limsup\lambda<1$, polynomials of degree at most $cn$ cannot
strongly separate. In this case unrestricted strong detection is possible
if and only if $p_n\to0$.
If $\lambda\to1$, polynomials can strongly separate within \emph{every}
diverging degree budget, regardless of $p_n$.
\end{enumerate}
In the whole range of the theorem,
\begin{equation}\label{C06:center}
 0\le \frac{s}{2}-I_0
    \le C'\bigl(\log n+n(\lambda-1)_+^3\bigr),
\end{equation}
where $C'$ depends only on $C$. Thus we may replace $I_0$
by $s/2$ in~\eqref{C06:window} with error $o(1)$ in $p_n$ whenever
$(\lambda-1)_+=o(n^{-1/6})$, in particular at and below one.
\end{theorem}
\input{window.tex}

For example, if $\lambda=1$ and $\log M=s/2+o(\sqrt n)$, the optimal
decoder succeeds about half the time. For the Gram matrix we can achieve
asymptotic normalized squared error $1/2$ by using the rule
in~\eqref{C04:penalty}, returning the decoded matrix when it chooses
the full set and returning zero otherwise. The statement about $R_\infty$ says
that even the best estimator cannot make a substantial improvement by
trying to guess some of the entries in the remaining cases.

Away from this window we can apply a theorem of
Niles-Weed and Zadik~\cite[Definition~1 and Theorem~2]{NWZ}. To see this,
take $s=2\log M$ and $\limsup\lambda<1$, and consider the unit directions
$\mu_u/\sqrt{s}$, where $\mu_u$ is the mean vector for message $u$.
By pairwise independence of the words over the map and the
independent-sign second moment bound of~\cite[Proposition~3.1]{BM},
\[
 \mathbb E_{\mathcal C}\frac1{M^2}\sum_{u\ne v}
 e^{\langle\mu_u,\mu_v\rangle}
 =(1-M^{-1})\mathbb E_Q L_\varnothing^2=O(1),
 \qquad L_\varnothing=\frac{dP_{\rm iid}}{dQ}.
\]
Thus almost surely the average inside the expectation is eventually
at most $e^{\sqrt n}$, by Markov's inequality and summability.
Each nonzero message difference occurs $M$ times with the same inner
product by affinity. Hence distinct messages have normalized overlap
at most $(\log M+\sqrt n)/s=1/2+o(1)$ and in particular give distinct
directions. The probability that two independent uniform messages have
overlap at least $z\in[0,1]$ is at most
$M^{-1}+\exp(\sqrt n-2z\log M)$. This gives the required rate
$\min(1,2z)\ge 2z/(1+z)$ in units of $\log M$.

Consequently, multiplying $W$ by a fixed factor below or above one
gives limiting mean squared error one or zero, respectively, for
estimating the unit direction. In the latter case even the message
can be recovered by rounding to the nearest direction. What happens
when the factor approaches one? We must then account for both the
fluctuations in the decoding criterion and what we can estimate of the
Gram matrix when decoding fails.

\begin{proof}[Proof of Theorem~\ref{thm:C06}]
We first compute the winning probabilities in the independent-sign
experiment. The two competing scores are
\[
 F_{\{1\}}=\langle\mu(x),Y\rangle-s/2-\log M,\qquad
 F_\varnothing=\log L_\varnothing(Y).
\]
In the spherical codebook calculation of Merhav, Guo and
Shamai~\cite[Section~5.2, (28)]{MSG}, the term for the transmitted word
competes with a sum over the other words. Here the second score uses
the output law for independent signs, which we can study without
reference to a particular code.
Since $Y=\mu(x)+Z$, the difference of the two scores is
\begin{equation}\label{C06:gap}
\begin{aligned}
 F_{\{1\}}-F_\varnothing
  &= I_0-\log M+\langle\mu(x),Z\rangle\\
  &\quad -\bigl(\log L_\varnothing(Y)
       -\mathbb E_0\log L_\varnothing(Y)\bigr).
\end{aligned}
\end{equation}
Here $Y$ depends on $x$ only through $\mu(x)$, of squared norm $s$,
so the Gaussian channel identity~\cite[(65)]{GSV} gives
\[
 I_0=s/2-\mathrm{KL}(P_{\rm iid}\|Q).
\]
The scalar product in~\eqref{C06:gap} is exactly Gaussian of variance
$s$, even conditional on $x$.

\paragraph{Fluctuations of the reference likelihood.}
Write $\widehat G=\mathbb E_0[xx^\top\mid Y]$ and
$q=n^{-2}\mathbb E_0\|\widehat G\|_F^2$. The upper bound of
Theorem~\ref{thm:C03} gives
\begin{equation}\label{C06:q}
 q\le C_1\bigl(n^{-2/3}+(\lambda-1)_+^2\bigr)=o(1).
\end{equation}
By the Gaussian likelihood identity attributed to Esposito
in~\cite[Lemma~2, (68)]{GSV}, applied to the input $\mu(x)$,
\[
 \frac{\partial}{\partial Y_{ij}}\log L_\varnothing(Y)
       =\sqrt{w_{ij}}\,\widehat G_{ij}.
\]
The sign symmetry of Section~\ref{sec:C04} makes the conditional law
of the two scores the same for every input word. Thus the Gaussian
Poincar\'e inequality~\cite[(1)]{Chatt} conditional on $x$, followed by averaging, gives
\[
 \operatorname{Var}_0(\log L_\varnothing)
 \le \sum_{i<j}w_{ij}\mathbb E_0\widehat G_{ij}^2
 \le C n q=o(n).
\]
In particular, the last term of~\eqref{C06:gap}, divided by $\sqrt s$,
tends to zero in probability. No independence between the two random
terms is needed. The distribution functions of the centered score
difference divided by $\sqrt s$ converge uniformly to $\Phi_{\mathrm G}$,
by continuity of the limit. Consequently, for $h=n^{1/4}$ the events
\[
 B_\varnothing=\{F_\varnothing>F_{\{1\}}+h\},\qquad
 B_{\{1\}}=\{F_{\{1\}}>F_\varnothing+h\}
\]
have probabilities $p_n+o(1)$ and $1-p_n+o(1)$, respectively, since
$h/\sqrt s\to 0$. This includes sequences on which the argument
in~\eqref{C06:window} has no finite limit.

\paragraph{Decoding.}
Write $e(\mathcal C)$ for the minimum probability of message error
given the map. The information density relative to $P_{\rm iid}$ is
$j(x,Y)=F_{\{1\}}-F_\varnothing+\log M$. The converse
of~\cite[proof of (65), pp.~18--19]{Hayashi}, with this auxiliary
output law and threshold $\log M-h$, gives for every map
\[
 e(\mathcal C)\ge \mathbb P_0(j<\log M-h)-e^{-h}=:e_-.
\]
Here the sign symmetry lets us use $\mathbb P_0$ even for a fixed map.
In the other direction the random coding union bound
\cite[Theorem~16, (62), and Appendix~A]{PPV} gives
\[
 \mathbb E_{\mathcal C}e(\mathcal C)
 \le \mathbb P_0(j\le\log M+h)+e^{-h}.
\]
Indeed the affine words are pairwise independent with the same
uniform marginal, and for an independent rival word $x'$ we have
$\mathbb E_{x'}e^{j(x',Y)}=1$ at each $Y$.
Both bounds equal $p_n+o(1)$. Applying Markov's inequality to the
nonnegative difference $e(\mathcal C)-e_-$ gives the assertion for
the message in probability over the map.

Two sign vectors give the same Gram matrix precisely when they agree
up to global sign. The probability
over the map that a nonzero binary message difference maps under its
linear part to either constant bit vector is at most $2M2^{-n}=o(1)$.
This proves the assertion about exact Gram recovery as well.

\paragraph{The loss when the empty set wins.}
Here $s\asymp n$ verifies~\eqref{C04:internal} for the single block.
By~\eqref{C04:loss}, the full winner incurs zero loss, and the
remaining contribution to the normalized loss is, up to $o(1)$,
\begin{equation}\label{C06:oracle}
 \inf_T\mathbb E_0\bigl[
   \1_{B_\varnothing}\|xx^\top/n-T(Y)\|_F^2\bigr].
\end{equation}
The event in this expression itself tells us something about the
signs. The argument for the empty winner in the proof of
Corollary~\ref{C04:gap} requires only $q=o(1)$ for this estimate,
which holds here by~\eqref{C06:q} even at the spectral transition.
In particular, the posterior mean of $\1_{B_\varnothing}xx^\top/n$
lies between zero and $\widehat G/n$ in positive semidefinite order.
Thus~\eqref{C06:oracle} is at least
$\mathbb P_0(B_\varnothing)-2\sqrt q$ and at most
$\mathbb P_0(B_\varnothing)$ by taking $T=0$.
This gives $1-R_\infty=p_n+o(1)$.

\paragraph{Detection and the polynomial restrictions.}
For some $c>0$ the moment comparison for public affine maps in
Section~\ref{sec:C04} transfers the planted squared errors of all
degree-$\lfloor cn\rfloor$ estimators from the independent signs.
Thus~\eqref{C06:q} gives the polynomial estimation bound. The same
comparison transfers both planted moments of scalar polynomials.
When $\lambda\to1$, use the separating polynomials of
Theorem~\ref{thm:C02} for independent signs, capping the diverging
degree budget at $\lfloor cn\rfloor$. Indeed, deleting any bounded
number of vertices changes the matrix by $O(n^{-1/2})$ in Frobenius
norm after padding with zeros. When $\limsup\lambda<1$,
Corollary~\ref{C04:gap} gives both the polynomial nonseparation bound
and the criterion for unrestricted strong detection, since
$p_\varnothing=p_n+o(1)$.

\paragraph{Locating the center.}
It remains to bound the deterministic correction
$\mathrm{KL}(P_{\rm iid}\|Q)$. Scale the precisions by $u\in[0,1]$,
write $Y_u=\sqrt u\,\mu(x)+Z$, and let $L_u$ be the likelihood ratio
of the resulting independent-sign mixture relative to $Q$.
Put $K(u)=\mathbb E_0\log L_u(Y_u)$ and let $q(u)$ denote the analog
of $q$ at this scale. The vector I--MMSE identity in relative entropy
form~\cite[Theorem~5, (66)]{GSV}, with input $\mu(x)$, gives for $u>0$
\[
 K'(u)=\frac12\sum_{i<j}w_{ij}\,
    \mathbb E_0\bigl[\mathbb E_0[x_ix_j\mid Y_u]^2\bigr]
 \le \frac{Cn}{2}q(u).
\]
We have $K(0)=0$ and $0\le K(u)\le us/2$ by the same mutual
information identity as before.

Below $u\lambda=1$, the walk bound~\eqref{C03:walkupper} gives
$n q(u)\le(1-u\lambda)^{-1}$. Up to $u\lambda=1-1/n$ this integrates
to $O(\log n)$, taking $u\le1$ throughout. For $\lambda\le1/2$
it even integrates to $O(1)$. In the remaining strip
$1-1/n\le u\lambda\le1$ the trivial bound $q(u)\le1$ costs $O(1)$.
For $\lambda>1$ we finally use~\eqref{C06:q} at the scaled precision,
which gives
\[
 n\int_{1/\lambda}^1 q(u)\,du
 \le C_1\left(n^{1/3}(\lambda-1)
             +\frac{n}{3}(\lambda-1)^3\right)
 =O\bigl(1+n(\lambda-1)^3\bigr).
\]
This proves~\eqref{C06:center}. The conclusion about replacing the
center follows because $\sqrt s$ has order $\sqrt n$ and the normal
density is bounded.
\end{proof}

\subsection{Moving through the window at fixed spectrum}

Here is a way of making the two critical points coincide, and then
moving through the entire recovery window while staying at the
spectral transition. For even $n$ take two equal groups and let
\[
 v_i=\cos\theta\pm\sin\theta,\qquad
 W=\frac{vv^\top}{n},\qquad
 \theta=\theta_0+\frac{a}{\sqrt n},
\]
where the signs specify the two groups, $0<\theta_0<\pi/4$ is fixed,
and $a\in\mathbb R$ is fixed. We include the diagonal here so that
the spectrum is exactly $(1,0,\ldots,0)$ for every $a$.
All entries are eventually positive. The diagonal observations are
independent of the signs and of the off-diagonal observations, since
$x_i^2=1$. They can be averaged out of a squared-error estimator
without increasing either the degree or the risk. They supply no
information for decoding. For separation we simply ignore them.
Deleting the diagonal changes the operator norm by at most $2/n$,
so Theorem~\ref{thm:C06} applies to the remaining observations with
\[
 s=\frac{n\cos^2\theta-1}{2},\qquad
 k=\left\lfloor\frac{n\cos^2\theta_0}{4\log 2}\right\rfloor .
\]
Indeed $\sum_i v_i=n\cos\theta$ and $\sum_i v_i^2=n$.
The rate $k/n$ stays bounded away from both zero and one.
Expanding $\cos^2\theta$ gives
\[
 \frac{\log M-s/2}{\sqrt s}
 =\frac{a\sqrt n\sin(2\theta_0)/4+O(1)}
        {\sqrt{n/2}\cos\theta_0+O(1)}
 \longrightarrow \frac{a\sin\theta_0}{\sqrt 2}.
\]
Thus the limiting normalized Gram error is
$\Phi_{\mathrm G}(a\sin\theta_0/\sqrt 2)$. Any prescribed value in
$(0,1)$ can be obtained in this way. For any fixed finite list of
values of $a$ the same draw of the public map works with probability
tending to one, by a union bound. Throughout this family slowly growing
degrees suffice for strong separation, while no polynomial estimator
of degree at most $cn$ achieves weak recovery. The latter restriction
is on squared error for polynomial estimators. It leaves open the
running time needed to decode these public maps.

%% file: window.tex
\begin{figure}[!htbp]
\centering
\begingroup
\definecolor{rust}{HTML}{93421D}
\begin{tikzpicture}[x=30pt,y=104pt,every node/.style={font=\small,inner sep=1pt}]
\draw[note!70,->] (-3.55,0)--(3.65,0) node[below=3pt] {$z$};
\draw[note!70] (-3.5,0)--(-3.5,1.04);
\foreach \x in {-3,-2,-1,0,1,2,3}
   \draw[note] (\x,0)--++(0,-.03)node[below]{$\x$};
\node[left] at (-3.55,0) {$0$};
\node[left] at (-3.55,1) {$1$};
\node[left] at (-3.55,.5) {$1/2$};
\draw[note!60,densely dashed] (-3.5,1)--(3.5,1) (-3.5,.5)--(0,.5)--(0,0);
\draw[ink,line width=1.4pt] plot coordinates {(-3.5,0.0002326)
(-3.45,0.0002803)
(-3.4,0.0003369)
(-3.35,0.0004041)
(-3.3,0.0004834)
(-3.25,0.0005770)
(-3.2,0.0006871)
(-3.15,0.0008164)
(-3.1,0.0009676)
(-3.05,0.0011442)
(-3,0.0013499)
(-2.95,0.0015889)
(-2.9,0.0018658)
(-2.85,0.0021860)
(-2.8,0.0025551)
(-2.75,0.0029798)
(-2.7,0.0034670)
(-2.65,0.0040246)
(-2.6,0.0046612)
(-2.55,0.0053861)
(-2.5,0.0062097)
(-2.45,0.0071428)
(-2.4,0.0081975)
(-2.35,0.0093867)
(-2.3,0.0107241)
(-2.25,0.0122245)
(-2.2,0.0139034)
(-2.15,0.0157776)
(-2.1,0.0178644)
(-2.05,0.0201822)
(-2,0.0227501)
(-1.95,0.0255881)
(-1.9,0.0287166)
(-1.85,0.0321568)
(-1.8,0.0359303)
(-1.75,0.0400592)
(-1.7,0.0445655)
(-1.65,0.0494715)
(-1.6,0.0547993)
(-1.55,0.0605708)
(-1.5,0.0668072)
(-1.45,0.0735293)
(-1.4,0.0807567)
(-1.35,0.0885080)
(-1.3,0.0968005)
(-1.25,0.1056498)
(-1.2,0.1150697)
(-1.15,0.1250719)
(-1.1,0.1356661)
(-1.05,0.1468591)
(-1,0.1586553)
(-0.95,0.1710561)
(-0.9,0.1840601)
(-0.85,0.1976625)
(-0.8,0.2118554)
(-0.75,0.2266274)
(-0.7,0.2419637)
(-0.65,0.2578461)
(-0.6,0.2742531)
(-0.55,0.2911597)
(-0.5,0.3085375)
(-0.45,0.3263552)
(-0.4,0.3445783)
(-0.35,0.3631693)
(-0.3,0.3820886)
(-0.25,0.4012937)
(-0.2,0.4207403)
(-0.15,0.4403823)
(-0.1,0.4601722)
(-0.05,0.4800612)
(0,0.5000000)
(0.05,0.5199388)
(0.1,0.5398278)
(0.15,0.5596177)
(0.2,0.5792597)
(0.25,0.5987063)
(0.3,0.6179114)
(0.35,0.6368307)
(0.4,0.6554217)
(0.45,0.6736448)
(0.5,0.6914625)
(0.55,0.7088403)
(0.6,0.7257469)
(0.65,0.7421539)
(0.7,0.7580363)
(0.75,0.7733726)
(0.8,0.7881446)
(0.85,0.8023375)
(0.9,0.8159399)
(0.95,0.8289439)
(1,0.8413447)
(1.05,0.8531409)
(1.1,0.8643339)
(1.15,0.8749281)
(1.2,0.8849303)
(1.25,0.8943502)
(1.3,0.9031995)
(1.35,0.9114920)
(1.4,0.9192433)
(1.45,0.9264707)
(1.5,0.9331928)
(1.55,0.9394292)
(1.6,0.9452007)
(1.65,0.9505285)
(1.7,0.9554345)
(1.75,0.9599408)
(1.8,0.9640697)
(1.85,0.9678432)
(1.9,0.9712834)
(1.95,0.9744119)
(2,0.9772499)
(2.05,0.9798178)
(2.1,0.9821356)
(2.15,0.9842224)
(2.2,0.9860966)
(2.25,0.9877755)
(2.3,0.9892759)
(2.35,0.9906133)
(2.4,0.9918025)
(2.45,0.9928572)
(2.5,0.9937903)
(2.55,0.9946139)
(2.6,0.9953388)
(2.65,0.9959754)
(2.7,0.9965330)
(2.75,0.9970202)
(2.8,0.9974449)
(2.85,0.9978140)
(2.9,0.9981342)
(2.95,0.9984111)
(3,0.9986501)
(3.05,0.9988558)
(3.1,0.9990324)
(3.15,0.9991836)
(3.2,0.9993129)
(3.25,0.9994230)
(3.3,0.9995166)
(3.35,0.9995959)
(3.4,0.9996631)
(3.45,0.9997197)
(3.5,0.9997674)};
\fill[rust] (0,.5) circle[radius=2.4pt];
\node[ink] at (-1.72,.75) {$\Phi_{\mathrm G}(z)$};
\node[align=left,anchor=west,text width=184pt] at (4.2,.5)
{The three quantities\\[5pt]
$\bullet$ \, optimal Gram gain,\\[3pt]
$\bullet$ \, exact Gram success,\\[3pt]
$\bullet$ \, message success\\[6pt]
have the same limiting curve.};
\end{tikzpicture}
\endgroup
\caption{\textbf{The decoding window.} The horizontal coordinate is
$z=(I_0-\log M)/\sqrt s$ in Theorem~\ref{thm:C06}. For the fixed codes
of Theorem~\ref{thm:C10} with $t_0\le1$, we may instead take
$z=(t-t_0)\sqrt{na/(8t_0)}$. The plot gives the limiting probabilities
and normalized gain. It does not describe testing error.}
\label{fig:window}
\end{figure}

%% file: C13.tex
\section{A cubic correction to the decoding threshold}\label{sec:C13}

In the last example of Section~\ref{sec:C06}, we moved the center of
the window by changing the total precision $s$. We can go a step further
and keep $s$ fixed as well. To see the effect we will need to work
slightly above the spectral transition. Recall that the center is
$I_0=s/2-\KL(P_{\rm iid}\|Q)$. It is the second term that will
distinguish two experiments in which even the energy of every possible
signal is the same.

\begin{theorem}\label{thm:C13}
Let $0\le v_i\le B$, let $m_j=n^{-1}\sum_i v_i^j$, and suppose $m_2=1$.
Take $w_{ij}=t v_i v_j/n$ for $i<j$ and omit diagonal observations.
For independent uniform signs, as $t\to1$, writing $\delta=(t-1)_+$,
\begin{equation}\label{C13:cubic}
 K:=\KL(P_{\rm iid}\|Q)
 =\frac{n\delta^3}{12m_3^2}
   +O_B\bigl(n\delta^4+\sqrt{n\delta^3\log n}+\log n\bigr).
\end{equation}
\end{theorem}

Here $s=t(nm_1^2-1)/2\asymp_B n$ since $1=m_2\le Bm_1$.
The correction to $s/2$ first reaches the width $\sqrt s$ of the
decoding window when $t-1$ is of order $n^{-1/6}$. This shows why
the restriction in Theorem~\ref{thm:C06} on replacing $I_0$ by
$s/2$ is needed, even for $v=\1$.

\paragraph{Exact recovery versus no weak recovery.}
Take $10\mid n$ and set $v_i=(3+z_i)/\sqrt{10}$. In experiment $A$,
let half the $z_i$ be $1$ and half $-1$. In $B$, let a fifth be $2$
and the rest $-1/2$. In both, $m_1=3/\sqrt{10}$ and $m_2=1$, but
\[
 m_{3,A}=\frac{36}{10\sqrt{10}},\qquad
 m_{3,B}=\frac{36+3/2}{10\sqrt{10}} .
\]
With the diagonal included, both strictly positive profiles $t vv^\top/n$
have spectrum $(t,0,\ldots,0)$, the same sum of entries and the same
$s$. As in Section~\ref{sec:C06}, diagonal observations can be averaged
out for estimation and ignored for separation. Deleting the diagonal
changes the operator norm by $O(1/n)$.

Write $d_j=1/(12m_{3,j}^2)$ for $j=A,B$, fix $d_B<a<d_A$, and
use the same public affine map in both experiments with
\[
 t=1+n^{-1/7},\qquad k\log 2=s/2-a n\delta^3+O(1),
\]
rounding $k$ to an integer. Then $k/n\to9/(40\log 2)$ and
$(k\log 2-I_0)/\sqrt s=(d_j-a+o(1))n\delta^3/\sqrt s$ tends to
$+\infty$ in $A$ and $-\infty$ in $B$. Thus by
Theorem~\ref{thm:C06}, in probability over the common map, $R_\infty\to0$
in $A$, whereas in $B$ we can recover the entire Gram matrix and
the message with probability tending to one. In both experiments
strong separation is possible within every diverging degree budget
and $R_{\lfloor cn\rfloor}=o(1)$ for some common $c>0$.
The latter statement concerns polynomial estimators in squared error.

We can also see the shift within the window. Taking $t=1+h n^{-1/6}$
for fixed $h>0$ and $k\log 2=s/2-a\sqrt n+O(1)$ instead gives the two
different limiting normalized Gram errors
$\Phi_{\rm G}(\sqrt2(d_jh^3-a)/m_1)$.

\begin{proof}[Proof of Theorem~\ref{thm:C13}]
Temporarily give the matrix experiment independent diagonal
observations of weights $tv_i^2/(2n)$. Their means are deterministic,
so this increases $K$ by $t/4$. We will compare this experiment with
independent observations of the signs in standard Gaussian noise
with means $\sqrt{tqv_i}\,x_i$, for a choice of $0\le q\le1$.

For $Z\sim\mathcal N(0,1)$ and $0<\alpha<1$ put
\[
 L_r=\log\cosh(r+\sqrt r Z)-r/2,\qquad
 \psi_\alpha(r)=\alpha^{-1}\log\E e^{\alpha L_r},\qquad
 \psi_0(r)=\E L_r .
\]
By symmetry $L_r$ is the log likelihood ratio in the scalar sign
experiment under planting. Thus $\psi_0$ is precisely $\psi$ of
\eqref{C12:scalar} for a uniform sign. Define
\[
 V_\alpha(q)=\frac1n\sum_i\psi_\alpha(tqv_i)
                   -\frac{(1+\alpha)tq^2}4,\qquad 0\le\alpha<1 .
\]

\paragraph{How accurate a comparison do we need?}
The maximum in~\eqref{C12:free}, including the factor $1/4$, is
$\sup_q V_0(q)$ for $\Phi=vv^\top$. Indeed for $z\in[0,1]^n$ put
$y=v^\top z/n\le m_1\le1$. Write $y^2=\max_{0\le q\le1}(2qy-q^2)$
and maximize separately over the $z_i$. By convexity of $\psi_0$ in~\eqref{C12:scalar}
we may take $z_i=2\psi_0'(tqv_i)\in[0,1]$. The full diagonal
in~\eqref{C12:free} adds $t/2$ to $K$, immaterial for its $o(n)$
error. For fixed weight classes and proportions see also
\cite[Theorem~6, (46)--(47)]{ACCM}, with interactions $t v_a v_b$
between classes and zero field.

Even for varying weights, Reeves~\cite[Theorem~1 and Proposition~6]{Reeves}
gives $K+t/4=n\sup_q V_0(q)+O_B(n^{4/5})$. Take his $X_i=\sqrt{v_i}x_i$,
$R=0$, $S=t/2$ and combine the two orders of each pair, giving
our augmented experiment up to pure noise. His range $q\le m_1$
suffices since $V_0$ is nonincreasing beyond $m_1$ by $2\psi_0'\le1$.
The fixed-strength expansion in
\cite[Theorem~2]{EKJ} excludes symmetric priors above reconstruction.
For $t-1$ of order $n^{-1/6}$ we need an error smaller than
$\sqrt n$. The difficulty is in adding
the contributions from different overlaps. We will take a small
power of each contribution and see a cancellation in the cost of
doing so precisely at $t=1$.

\paragraph{Comparing the likelihoods.}
Under pure noise each experiment gives a centered Gaussian vector
indexed by candidate signs $\sigma$, by taking inner products with
their conditional mean vectors. Write $G_M,G_S$ for these vectors
in the matrix and scalar experiments, respectively. Their covariances are
\[
 C_M(\sigma,\tau)=ntR^2/2,\qquad C_S(\sigma,\tau)=ntqR,\qquad
 R=R(\sigma,\tau)=\frac1n\sum_i v_i\sigma_i\tau_i.
\]
Write $\ell_j(\sigma)=\exp(G_j(\sigma)-C_j(\sigma,\sigma)/2)$
and $\Lambda_j=2^{-n}\sum_\sigma\ell_j(\sigma)$ for $j=M,S$.
Thus $\Lambda_j$ is the likelihood ratio evaluated under pure noise.
The two covariance matrices need not be ordered entrywise. But
adding a \emph{single} independent Gaussian of variance $b=ntq^2/2$
to every coordinate of $G_M$ gives
\begin{equation}\label{C13:compare}
 C_M(\sigma,\tau)+b-C_S(\sigma,\tau)=nt(R-q)^2/2\ge0 .
\end{equation}
This multiplies every $\ell_M(\sigma)$ by the same random variable
$U=\exp(\sqrt b Z-b/2)$, with $Z$ independent.

By Kahane's convexity inequality~\cite[Theorem~2.1, (2.3)]{RV},
for any fixed nonnegative weights the expected value of a convex
function of the weighted sum of the $U\ell_M(\sigma)$ is at least
as large as for the same sum of the $\ell_S(\sigma)$, provided the
function has at most polynomial growth. With uniform weights and
$x\log x$ (taken to be zero at zero) we obtain
\[
 \sum_i\psi_0(tqv_i)=\E[\Lambda_S\log\Lambda_S]
 \le \E[U\Lambda_M\log(U\Lambda_M)]=K+t/4+b/2 .
\]
Here $\E U=\E\Lambda_M=1$ and $\E[U\log U]=b/2$. Thus
$K+t/4\ge n\sup_q V_0(q)$. This lower bound also follows
from the sum rule in \cite[Section~5.1, (57)--(58)]{Reeves}
with path $\phi(u)=utq$, by completing a square. For $v=\1$ see
\cite[(30)--(31)]{EKJ} and, with full diagonal,
\cite[Lemma~IV.1]{KXZ}.

\paragraph{Summing the restricted likelihoods.}
The concave function $x^\alpha$ gives the reverse inequality.
To use this under planting, fix the true input at $\1$ by sign
symmetry. The contribution of a set $D$ of candidates is now
\[
 Z_j(D)=2^{-n}\sum_{\sigma\in D}
            e^{C_j(\sigma,\1)}\ell_j(\sigma).
\]
Write $*$ for the full cube. Following the fixed-overlap argument
of El Alaoui and Krzakala~\cite[Proposition~3, (11)]{EK}, take
$D_q=\{\sigma:q\le R(\sigma,\1)<q+1/n\}$ for $q=0,1/n,\ldots,1$.
Kahane's inequality requires the same weights in both sums, whereas the two
deterministic shifts in $Z_j$ differ. On $D_q$, however,
\eqref{C13:compare} gives
$C_M(\sigma,\1)-C_S(\sigma,\1)\le-b+t/(2n)$.
Hence with the common weights
$2^{-n}e^{C_S(\sigma,\1)}\1_{\sigma\in D_q}$ the comparison gives
\[
 e^{\alpha(b-t/(2n))}\E[U^\alpha]\,\E[Z_M(D_q)^\alpha]
 \le \E[Z_S(D_q)^\alpha]\le
 \exp\Big(\alpha\sum_i\psi_\alpha(tqv_i)\Big).
\]
The second inequality drops the restriction so that the scalar
likelihood factors. Since $\E U^\alpha=e^{-\alpha(1-\alpha)b/2}$, the cost of the
common Gaussian leaves precisely the coefficient $1+\alpha$ in
$V_\alpha$. For a related interpolation of powers at fixed weights see
\cite[Proposition~3.5, (24)]{BGM}. For $v=\1$ the bin bound also
follows from~\cite[Theorem~6.1, (6.3)]{Tal}. Indeed on the bin
$R=R(\sigma,\1)$ satisfies $R^2\le2qR-q^2+n^{-2}$, giving a
field $tq$ after removing the restriction. Take $a=\alpha$,
$\xi(r)=tr^2/2$, $k=1$, $q_1=q$ and let $m_1\uparrow1$ in
that paper's notation, with endpoints by continuity.

Since $|R(\sigma,\1)|\le m_1\le1$ and negating a candidate leaves
the matrix likelihood unchanged, $Z_M(*)\le2\sum_q Z_M(D_q)$.
By Jensen's inequality and subadditivity of $x^\alpha$,
\begin{align*}
 K+t/4=\E\log Z_M(*)
 &\le\log2+\alpha^{-1}\log\sum_q\E[Z_M(D_q)^\alpha]\\
 &\le\log2+\frac{\log(n+1)}\alpha
                         +\frac{t}{2n}+n\sup_{0\le q\le1} V_\alpha(q).
\end{align*}
At our bin width the bound from concentration in
\cite[Proposition~2]{EK} would cost $O(\sqrt n\log n)$ in total.
It remains to see how much we have lost in replacing $V_0$ by
$V_\alpha$.

\paragraph{The cost of the power.}
Uniformly for $0\le r\le2B$ and sufficiently small $\alpha\ge0$,
\[
 \psi_0(r)=r^2/4-r^3/6+O_B(r^4),\qquad
 \psi_\alpha(r)-\psi_0(r)=\alpha r^2/4+O_B(\alpha r^3).
\]
Indeed \cite[Theorem~5, (66)]{GSV} and \cite[(60)--(61)]{GWSV}
give $2\psi_0'(r)=\E\tanh(r+\sqrt r Z)=r-r^2+O(r^3)$ for a
uniform sign, and the first expansion follows by integration.
For the second, $L_r=r(Z^2-1)/2+r^{3/2}Z+O_B(r^2(1+Z^4))$.
The two displayed random terms are uncorrelated, so
$\Var L_r=r^2/2+O_B(r^3)$. The third derivative of $\log\E e^{\alpha L_r}$
is a third centered moment under the tilt, uniformly $O_B(r^3)$ since
$|L_r|\le C_B r(1+Z^2)$ and $\alpha$ is sufficiently small.

Moreover $\psi_0(r)\le r^2/4-c_B r^3$ throughout this interval.
For $r>0$, $\E\tanh(r+\sqrt r Z)<r$ by oddness and
$\tanh'(y)<1$ for $y\ne0$. Now use compactness and the
expansion at zero.

Since $m_2=1$ and $m_3\ge1$, for $1/2\le t\le2$ we obtain
\[
 V_0(q)\le C\delta q^2-c'_B q^3,\qquad
 V_\alpha(q)-V_0(q)=\alpha t(t-1)q^2/4+O_B(\alpha q^3).
\]
The factor $t-1$ comes from the extra $-\alpha tq^2/4$ in $V_\alpha$.
For $0\le\alpha\le\alpha_0(B)$ small enough, any maximizer has
$q=O_B(\delta)$ since $V_\alpha(0)=0$. Thus
$\sup V_\alpha\le\sup V_0+O_B(\alpha\delta^3)$.
Taking $\alpha=\min\{\alpha_0,\sqrt{\log(n+1)/(n\delta^3)}\}$,
with $\alpha=\alpha_0$ if $\delta=0$, gives
\[
 0\le K+t/4-n\sup V_0
 \le C_B\bigl(\sqrt{n\delta^3\log n}+\log n\bigr).
\]
For $t\le1$ the supremum is zero. For $t>1$ we may replace $V_0$
on the indicated range by $t\delta q^2/4-t^3m_3q^3/6$ at a cost
$O_B(\delta^4)$. The cubic is maximized at the admissible trial
$q=\delta/(t^2m_3)$ with value $\delta^3/(12t^3m_3^2)$.
For $v=\1$, the trial $q$ agrees to leading order with the
maximizer in \cite[Appendix~B, (B.5)]{ACCM}.
This proves \eqref{C13:cubic}.
\end{proof}

%% file: conclusion.tex
\section{Further questions}

The examples leave several distinctions to be understood. For the
public code of Theorem~\ref{thm:C10}, matching moments gives very exact
answers for polynomials. A faster decoder could exploit the binary
linear constraints in ways that moment matching does not address.
Even for the sparse i.i.d.\ prior, our evidence against general
algorithms requires a decreasing sparsity and the restriction $a<2/3$.

For bounded i.i.d.\ entries, equality at the statistical threshold
below the spectral one is left open. The example of the code suggests
that knowing the leading order of the relative entropy may miss the
answer precisely at equality. It would be interesting to understand
the fluctuations when zero and a nonzero vector both maximize the
variational formula.

Finally, the path expansion for dependent rows gives an accurate
answer with a fixed spectral margin. Close to the transition, the
error from graphs with repeated clusters can compete with the path
contribution itself. Determining when the $n^{-2/3}$ law survives in
this setting would require understanding how those graphs depend on
the distribution within a cluster.

%% file: disclosure.tex
\appendix
\section{Human guidance, AI contributions and verification}\label{sec:disclosure}

Following the example of Kunisky~\cite{Hex}, we describe how this draft
was produced. Dmitriy Kunisky is a coauthor of~\cite{DK}.
No participation by him in this manuscript is implied.

\paragraph{Human guidance.}
Debsurya De supplied his paper with Dmitriy Kunisky, working material
for this article and questions about asymmetry, rank, dependence,
strong separation and statistical-computational gaps. He requested
proofs of both sides of a gap in the same model, explanations accessible
to readers with probability and linear algebra, and partial formalization
in Lean. After the first AI draft he requested a second investigation.
He singled out the diagram for a fixed prior as strength varies, the
scope of the sign recovery theorem, induced density, and reductions for
general polynomial time. He also supplied the direction for the title.
He later requested a proof-by-proof attribution audit,
identified specific papers and passages for comparison, and directed
the removal of previously established arguments. He requested the author line and the AI disclosure.
The agents chose and wrote the mathematical arguments. We have
no record of human verification of the new proofs.

\paragraph{Development of this manuscript.}
The successive drafts of this article developed the cycle and
quadratic form arguments, the order of the sign gain, the affine
subset and decoding rules, and the idea of matching spectral data.
The second investigation added the deterministic walk algorithm and
its fixed-rank extension, the covariance formula, the comparison in
total variation for a fixed prior, the small sparsity refinement,
the fixed-code diagram and the centering calculation.
The subsequent audit led us to replace several proofs by applications
of published results and public preprints, and to distinguish
known special cases from the conclusions requiring further argument.
These comparisons cannot establish priority over all other work.

\paragraph{Research and review.}
An OpenAI Codex lead agent and other AI agents carried out the
derivations, literature comparisons, examples, attempts at refutation,
writing, figures, Lean development and review. Among the approaches
discarded were using small normalized relative entropy alone for
testing, counting repeated traversals of an edge as independent
observations, and transferring a low-degree bound directly to general
algorithms. The present audit and revision involved a lead and 112
other agents, including 24 assigned to review, with separate checks
of the applicability of cited results. The accompanying records give
the verdicts for each version of the proofs and identify the checks
of the rendered text. These agents share a model and much of their
source material. Errors can be correlated across reports. External
mathematical review remains necessary.

\paragraph{Formal verification.}
The 25 accompanying files use Lean's standard library. They passed separate checks with Lean 4.19.0 in earlier rounds and Lean 4.24.0 during this audit.
Examples include the passage from odd boundary to a simple path, a
recurrence for summing nonbacktracking walks, inequalities for the
suppressed graph of a walk, cancellation on splitting a marked graph
and a finite sampling identity for an earlier version of the clique reduction. Other files verify deterministic steps conditional
on the analytic inequalities used in the text. Some files concern superseded proofs. The accompanying guide records the
scope of each check. The axiom reports for selected declarations
contain only standard Lean principles or no axioms. No proofs in these
files are admitted. The checks do not establish the correspondence
between the formal statements and the intended probability models,
the analytic or asymptotic arguments, the complexity bounds, or any
of the main theorems in full.